\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[top=26mm,bottom=25mm,left=27mm,right=27mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{xcolor,booktabs,microtype}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .5ex minus .2ex}{.55ex}{\normalfont\bfseries}}
\makeatother
\usepackage[unicode,bookmarksopen=false]{hyperref}
\definecolor{link}{HTML}{154E61}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,pdfauthor={Zhennuo Xiang},
pdftitle={Critical norm attainment, word separation and spectral gaps for rotations},
pdfsubject={Local rank-one perturbations of rotation averages}}
\newcommand{\HH}{\mathcal H}
\newcommand{\A}{\mathcal A}
\newcommand{\K}{\mathcal K}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\one}{\mathbf 1}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\HS}{\mathrm{HS}}

\newcommand{\fr}{\mathrm{fr}}
\newcommand{\sph}{\mathbb S}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Sep}{\mathrm{Sep}}

\newcommand{\Ree}{\operatorname{Re}}
\newcommand{\Imm}{\operatorname{Im}}
\newcommand{\bbal}{\begin{aligned}}
\newcommand{\eeal}{\end{aligned}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\quad}
\newcommand{\pfref}[1]{Theorem~\ref{#1}}
\numberwithin{equation}{section}
\newtheorem{result}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\title[Critical norm attainment for rotations]{Critical norm attainment, word separation and spectral gaps for rotations}
\author{Zhennuo Xiang}
\address{Central University of Finance and Economics}
\email{zhennuoxiang@gmail.com}
\date{}
\begin{document}
\begin{abstract}
Let $P$ be the lazy average of a dense pair in $\SU$ on mean-zero $L^2$. We study the largest positive rank-one perturbation of $P$ along a prescribed direction that is still contractive. Norm attainment at every positive threshold arising from nonnegative observations in one ball characterizes a spectral gap. With radius $r$ and gradient bound $K$, the maximal inverse moment of order $j$ is comparable to $1+r^3\delta(K)^{-j}$, where $\delta(K)$ is the gap through degree $K$. A highest weight argument gives a relative logarithmic estimate for arbitrary probability measures on compact connected semisimple Lie groups. For one shrinking observation, the rate of approach to the free threshold detects word separation, while exponential decay of a Green remainder detects the gap. Arithmetic intersection yields almost-sure separation exponents $7/4$ for the original pair and $5/3$ for two specified pairs of conjugates. The remainder is $O(\exp(-cn^{3/5}))$ almost surely. We characterize the number of simultaneous directions and determine the exact three-site cost of approximating their correlations under an integral congruence constraint. A determinant and winding-number argument gives a rounded lower bound on slice rank with all three directions allowed. We extend it to higher orders using a geometric slope inequality. The almost-sure spectral gap conjecture remains open.
\end{abstract}
\maketitle
\tableofcontents
\section{Local observations and main results}\label{sec:main}

A bounded operator can have an optimal gain without any input that realizes it. How much does one have to lower the cost of a single direction to reach a prescribed gain? At that cost, does an optimizer exist? We study these questions for a rotation average. They lead to two tests with different quantifiers. One tests all nonnegative observations in a single ball. The other follows one fixed shape through a sequence of shrinking balls. The first detects a spectral gap. The second, with a rate, detects the separation of individual words.

The question of Gamburd, Jakobson and Sarnak \cite{GJS} asks, in the two-generator case, whether a Haar-random pair in $\SU$ has a spectral gap almost surely. Bourgain and Gamburd \cite{BG} established the algebraic case for dense generators. Pikhurko and Sakamoto \cite[Theorems~1.1 and~1.2]{PS} established the measure and category zero--one laws for pairs. A zero--one law still leaves the choice of alternative. Our results identify the observations that would be needed to witness the zero-gap alternative and quantify the regularity they must lose.

\subsection{The averaging operator and the cost}
Identify $G=\SU$ with the unit quaternions. Use the round geodesic distance $d$, identity $e$ and Haar probability $m$. Let $B_r=B_r(e)$, $0<r<1/4$. Fix an ordered pair $(A,B)$ generating a dense subgroup $\Gamma$. On the real space $\HH=L^2_0(G,m)$ of functions with mean zero put
\begin{equation}\label{eq:defP}
 L_su(x)=u(s^{-1}x),\qquad
 P=\tfrac12 I+\tfrac18\sum_{s=A,B}(L_s+L_{s^{-1}}),\qquad D=I-P .
\end{equation}
We also use the same operators on all of $L^2$. The spectral gap on $\HH$ is $\gamma=\inf_{\norm{u}=1}\ip{Du}{u}$. For a unit vector $h$ set $R_hu=\ip{u}{h}h$ and
\begin{equation}\label{eq:threshold}
 F_h(t)=\norm{P+tR_h},\qquad
 \tau(h)=\max\{t\ge0:F_h(t)\le1\}.
\end{equation}
At $t=\tau(h)$ the norm is one. We call $h$ \emph{attaining} if $P+\tau(h)R_h$ attains this norm. When it does, let $u_h$ be a unit maximizing vector and write $\omega(h)=|\ip{u_h}{h}|^2$. Section~\ref{sec:endpoint} gives the equivalent problem with input cost $\norm{u}^2-t|\ip{u}{h}|^2$ and fixed output $P^{1/2}u$.

Let $Cf=f-\int f\,dm$ and $h_f=Cf/\norm{Cf}_2$. We use $h_f$ only for nonconstant $f$. A function supported in $B_r$ vanishes almost everywhere off $B_r$. Define
\begin{equation}\label{eq:classes}
\begin{aligned}
 \A_r&=\{f\in H^1(G): f\ge0,\ \norm{f}_2=1,\ f=0\ \text{on }G\setminus B_r\},\\
 \A_r(K)&=\{f\in\A_r:\norm{\nabla f}_2\le K\},\\
 \Theta_r(K)&=\inf_{f\in\A_r(K)}\tau(h_f),\qquad
 \Theta(r)=\inf_{f\in\A_r}\tau(h_f).
\end{aligned}
\end{equation}
The infimum over an empty set is $+\infty$. We now state the five operator results. In the statements concerning $r\downarrow0$ write $L=\log(1/r)$.

\begin{result}[One fixed ball]\label{A}
For every $r$ the following are equivalent.
\begin{enumerate}
\item $\gamma>0$.
\item $\Theta(r)>0$.
\item For every nonzero $f\in L^2$ supported in $B_r$ with $f\ge0$ and $\tau(h_f)>0$, the direction $h_f$ is attaining.
\end{enumerate}
In fact $m(B_r)\Theta(r)/2\le\gamma\le\Theta(r)$. Every nonconstant $H^1$ observation is attaining, even without a gap. Whenever $\A_r(K)$ is nonempty for finite $K$, the infimum defining $\Theta_r(K)$ is a positive minimum.
\end{result}

In particular the $L^2$ quantifier in (3) matters. The proof in Section~\ref{sec:cone} also gives two residual sets in different topologies when $\gamma=0$.

\subsection{Word separation and moving observations}
For $a\ge1$ say that $\Sep(a)$ holds if there is $C_{\rm sep}>0$ such that every nonempty reduced word in two abstract letters satisfies
\begin{equation}\label{eq:sep}
              d(w(A,B),e)\ge \exp(-C_{\rm sep}|w|^a),
\end{equation}
where $|w|$ is reduced length. This implies freeness. Let $p_n$ denote the probability of return to the root at time $n$ on the four-regular tree, with holding probability $1/2$ and jump probability $1/8$ along each edge. Put $a_n(h)=\ip{P^n h}{h}$.

\begin{result}[Uniform estimates under a gradient bound]\label{B}
Suppose $\Sep(a)$ holds and put $\theta=1/a$. There are $\eta,c,C>0$ such that, for all sufficiently small $r$ and every $f\in\A_r(\exp(\exp(\eta L^\theta)))$, with $h=h_f$,
\begin{equation}\label{eq:B}
 \sum_{n\ge0}(n+1)|a_n(h)-p_n|
 +\left|\tau(h)-\frac13\right|+\left|\omega(h)-\frac35\right|
 \le C e^{-cL^\theta}.
\end{equation}
\end{result}

\begin{result}[One-sided converse]\label{C}
Let $f_r$ be the $L^2$ normalization of $(1-d(x,e)/r)_+$. Then $\Sep(a)$ is equivalent to the existence of $c,C>0$ such that for every sufficiently small $r$,
\begin{equation}\label{eq:C}
               \tau(h_{f_r})\ge \frac13-Ce^{-cL^{1/a}} .
\end{equation}
\end{result}

\begin{result}[Removing the gradient bound]\label{D}
If the pair is free, then
\begin{equation}\label{eq:D}
 \lim_{r\downarrow0}\Theta(r)=
 \begin{cases}
  1/3,&\gamma>0,\\
  0,&\gamma=0 .
 \end{cases}
\end{equation}
With a gap the convergence of $\tau(h_f)$ to $1/3$ is uniform over $\A_r$. Without a gap, every sequence of attaining directions with $\tau\to0$ has unit maximizers converging weakly to zero.
\end{result}

\subsection{Radius and resolution}
Let $\HH_m$ be the degree-$m$ spherical harmonics on $\sph^3$, with Laplacian eigenvalue $m(m+2)$ for $-\Delta$. We use real spaces or their complexifications interchangeably for spectral bounds. For $K\ge1$ put
\[
 \delta(K)=\min_{1\le m\le\lfloor K\rfloor}\min\operatorname{spec}(D|_{\HH_m}),\qquad
 M_j(h)=\norm{D^{-j/2}h}_2^2,\qquad
 S_j(r,K)=\sup_{f\in\A_r(K)}M_j(h_f).
\]
An inverse moment is infinite outside its form domain. Denote the lazy return probability on the abstract countable group $\Gamma$ with the given four letters by $p_n^\Gamma$. Put
\[
 c_j(n)=\binom{n+j-1}{j-1},\qquad G_j^\Gamma=\sum_{n\ge0}c_j(n)p_n^\Gamma
 \qquad(j=1,2,\ldots).
\]

\begin{result}[A two-parameter estimate]\label{E}
For every dense pair and every integer $j\ge1$, for $0<r<1/4$ and $K\ge C_{\rm loc}/r$,
\begin{equation}\label{eq:E}
 S_j(r,K)\asymp 1+\frac{r^3}{\delta(K)^j},\qquad
 \Theta_r(K)\asymp\min\left\{1,\frac{\delta(K)}{r^3}\right\}.
\end{equation}
The constant $C_{\rm loc}$ is absolute and sufficiently large. The comparison constants may depend on the pair and $j$, uniformly in both $r$ and $K$. In particular $\Theta_r(K)\asymp_r\delta(K)$ for fixed $r$. For any $K=K(r)\ge C_{\rm loc}/r$ as $r\downarrow0$,
\begin{equation}\label{eq:transition}
 \sup_{f\in\A_r(K)} |M_j(h_f)-G_j^\Gamma|\longrightarrow0
 \quad\Longleftrightarrow\quad r^3/\delta(K)^j\longrightarrow0.
\end{equation}
Also $\Theta_r(K)\to0$ if and only if $\delta(K)/r^3\to0$. For a free pair the simultaneous uniform limits $\tau\to1/3$ and $\omega\to3/5$ hold precisely when $r^3/\delta(K)^2\to0$.
\end{result}

The proof uses a comparison of spectral gaps at different cutoffs. In Section~\ref{sec:frequency} a window of highest weights gives
\[
 \delta(N)\gtrsim (1+\log N)^{-1},\qquad
 \delta(N^3)\gtrsim \delta(N).
\]
For type $A_1$, Varj\'u's general bound \cite[Theorem~6 and Table~1]{V} gives exponent $2$ in the first estimate. Theorem~\ref{thm:semisimple} gives exponent $1$ with a variable starting frequency for all compact connected semisimple Lie groups and all probability measures. The second comparison keeps the actual truncated gap in \eqref{eq:E}. The proof of \pfref{E} appears in Sections~\ref{sec:budget} and~\ref{sec:sep}.

\subsection{Three applications and the remaining gap}
For a real unit observation $h$ along the stationary walk $(X_i)$ with transition $P$ let $V_n=n^{-1}\Var(\sum_{i=0}^{n-1}h(X_i))$.
\begin{result}[Variance and realization]\label{F}
If $\tau(h)>0$, then $V_n\uparrow V_\infty=2/\tau(h)-1$. Critical norm attainment is equivalent to $V_\infty-V_n=O(n^{-1})$. In that case $n(V_\infty-V_n)\uparrow2(M_2(h)-M_1(h))$.
\end{result}

The finite-sample formula also quantifies the error in using a finite horizon for a long-run quadratic criterion. A different use of the same inverse operator gives the following statement, made precise in Section~\ref{sec:tensor}.

\begin{result}[Three distinct times]\label{G}
For every dense pair and fixed $\epsilon>0$ there are $d=2^m$ translated tents of radius $d^{-(1+\epsilon)/3}$ with centres of word length $O_\epsilon(m^2)$. Their normalized correlation tensor $\mathcal T$ in \eqref{eq:tensor}, summed over strictly positive time lags, satisfies $\norm{\mathcal T-\mathcal D_d}_F=o(\sqrt d)$ for $\mathcal D_d=\sum_{i=1}^d e_i^{\otimes3}$. Under $\Sep(a)$ one can instead take centres of word length $2m$ and radius $\exp(-C m^a)$, with exponentially small relative error.

More generally there exist $d$ centres giving this relative convergence at radii $r\downarrow0$ precisely when $dr^3\to0$. For disjoint translated $r$-balls the existence of a family whose entire centred span has uniform convergence of the moments of order $j$ on its unit sphere to $G_j^\Gamma$ is equivalent to $d r^3/\delta(1/r)^j\to0$.

On a unit equilateral triangle let $Z$ be a sum of $s\ge1$ restrictions of wire products between the three vertices. If $Z\in2^{-b_0}\Z$, $G_0\in2^{q_0}\Z$ entrywise, $b_0\ge0,q_0\ge1$ are integers, $b_0/q_0\to0$ and $\norm{\mathcal T-Z-G_0}_F=o(\sqrt d)$, then some summand has cost at least $\tfrac32\log_2(d/s)-o(1)$. For integral $Z$ and the families we construct, at tolerance $\norm{\mathcal T-\mathcal D_d}_F$ the optimal maximum cost is given exactly by \eqref{eq:sharpwire}. As $d/s\to\infty$ it equals
\[
           \tfrac32\log_2(d/s)+\tfrac32\log_2(4/3)+O(\sqrt{s/d}).
\]
\end{result}

For comparison we apply the two-error inequality in the preprint \cite{ATG} under its stated hypotheses. The claims in \pfref{G} are proved independently of it. One ingredient is a bound for unrestricted complex slice rank \eqref{eq:arank} valid for arbitrary common denominator and modulus.

\begin{result}[Random pairs]\label{H}
For Haar-almost every $(A,B)$ the original pair satisfies $\Sep(7/4)$ and both $(A^j,BA^jB^{-1})$, $j=1,2$, satisfy $\Sep(5/3)$. These statements hold also in $\SO$ after projection. For the \emph{nonlazy} walk $W_n$ on the four original letters, for $0<r<1/2$ and $n\ge1$,
\begin{equation}\label{eq:H}
 \sup_{g,H}\Pr\{d(W_n,gH)\le r\}
 \le C\exp[-c\min\{n,(\log(1/r))^{3/5}\}],
\end{equation}
where $g\in G$ and $H$ ranges over all proper closed subgroups of $G$. Constants may depend on $(A,B)$.
\end{result}

Kaloshin and Rodnianski \cite[Theorem~1]{KR} give a quadratic exponent for rotations. Our arithmetic input is a bound for prescribed finite families of integer polynomials, proved in Sections~\ref{sec:distance}--\ref{sec:chow}. It uses the projective distance to the full complex zero set. The global transcendence estimate and the dimension descent behind it have close precedents in Amoroso \cite{Am}, Nesterenko \cite{Nes} and Mikhailov \cite{Mik}. We spell out the dependence on the distance because the family size in the rotation problem is exponentially smaller than the number of all polynomials of comparable complexity.

Two exponents must be kept separate. The rate in \eqref{eq:B} for the original random pair is $4/7$. The exponent $3/5$ in \eqref{eq:H} is transferred from a subgroup by averaging. At $r=e^{-Dn}$ it gives $Ce^{-c_D n^{3/5}}$. The criterion of Benoist and de Saxc\'e \cite[Theorem~2.3]{BdS} calls for exponential escape at an exponential radius. Section~\ref{sec:scope} identifies precisely what this loses for a single critical value. An exponential rate in \eqref{eq:stretched} is equivalent to a spectral gap by \pfref{thm:remainder}. We do not obtain that rate.

\subsection{Finite precision in the tensor model}
A sum of slices can single out a different site in each term, writing it as a vector at that site times a tensor on the others. Write $\operatorname{sr}_{\C}(Z)$ for the least number of such terms over $\C$ and $\mathcal D_{d,h}=\sum_i e_i^{\otimes h}$. The following result concerns this unrestricted choice of sites.

\begin{result}[Finite precision]\label{I}
Let $h\ge3$, $d\ge2$ and $b,q\ge1$ be integers. Suppose $2^b Z\in(\Z^d)^{\otimes h}$ and $G_0\in 2^q(\Z^d)^{\otimes h}$. Put $u_{d,h}=\max\{d^{-(h-1)/2},(\sqrt2-1)/\sqrt{hd}\}$. Then
\[
  \frac{\norm{\mathcal D_{d,h}-Z-G_0}_F}{\sqrt d}
    \le\min\{u_{d,h},\,2^{\gcd(b,q)/d}-1\}
       \quad\Longrightarrow\quad
      \operatorname{sr}_{\C}(Z)\ge\left\lceil\frac{dq}{b+q}\right\rceil.
\]
For each dense pair and fixed integer $h_0\ge3$, a common family of observations at $d=2^m$ centres of word length $O(m^2)$ gives the same conclusion for $3\le h\le h_0$ at relative tolerance $(\log 2)/d$ about the normalized arrays in \eqref{eq:htensor}, for all sufficiently large $m$.
\end{result}

At three sites this answers the mixed-direction question in \cite[Section~5]{Pull}. Theorems~\ref{thm:balanced} and~\ref{cor:round} give a proof by minors and winding numbers. For higher orders we also use the geometric slope inequality of Chen and Yuan \cite[Theorem~6.2]{CY}. The height comparison for integral tensors follows also from Yan and Gan \cite[Theorem~5.1]{YG}. The second term in the maximum defining $u_{d,h}$ comes from Proposition~\ref{prop:allradius}. Section~\ref{sec:higher} explains the normalization and the use of strictly positive time gaps. These conclusions concern the precision needed to represent correlations. They yield no uniform bound on the gap of the underlying walk.

\lead{Organization}
Sections~\ref{sec:endpoint}--\ref{sec:sep} prove Theorems~\ref{A}--\ref{E}. Section~\ref{sec:weights} gives the exact regularity criteria, computes the essential norm and proves existence of an optimal observation. Sections~\ref{sec:variance} and~\ref{sec:tensor} derive the variance formula and the simultaneous observations in Theorems~\ref{F} and~\ref{G}. Sections~\ref{sec:distance}--\ref{sec:escape} prove \pfref{H}, and Section~\ref{sec:scope} returns to the spectral gap conjecture. Sections~\ref{sec:price}--\ref{sec:higher} complete the cost calculation and prove \pfref{I}. The appendix proves stability estimates independent of the side length.

\section{The critical rank-one problem}\label{sec:endpoint}

\subsection{Normalization of the gap}
Unitarity gives both identities
\begin{equation}\label{eq:energy}
 \ip{Du}{u}=\tfrac18\sum_{s=A,B}\norm{L_su-u}^2,\qquad
 \ip{Pu}{u}=\tfrac18\sum_{s=A,B}\norm{L_su+u}^2 .
\end{equation}
Thus $0\le P\le I$. A vector in $\ker D$ is invariant under $\Gamma$ and hence under $G$ by strong continuity. In $\HH$ it is zero. For $Pu=0$ the two generators send $u$ to $-u$. Its $G$-orbit lies in $\{u,-u\}$ by density, and connectedness makes this orbit a singleton. This too gives $u=0$.

Let $T=2P-I$ denote the nonlazy average. On $\HH$ the absolute gap of $T$ satisfies
\begin{equation}\label{eq:absolute}
                   \tfrac12\gamma\le 1-\norm T\le 2\gamma .
\end{equation}
Here is the lower-edge argument. In any nontrivial irreducible unitary representation $\rho$ of $G$ of dimension $d\ge2$ take a unit vector $v$ and $W=vv^*$. Under conjugation on the Hilbert--Schmidt space the invariant projection of $W$ is $I/d$ by Schur's lemma. The squared norm of the remaining part is $1-1/d$. By Peter--Weyl this part has gap at least $\gamma$. For $c_s=\ip{\rho(s)v}v$,
\[
  \norm{\rho(s)W\rho(s)^*-W}_{\HS}^2
      =2(1-|c_s|^2)\le4(1+\Ree c_s)=2\norm{\rho(s)v+v}^2 .
\]
Summing over $A,B$ and dividing by eight gives $\gamma(1-1/d)\le2\ip{P_\rho v}v$ by \eqref{eq:energy}, where $P_\rho$ is \eqref{eq:defP} in the representation $\rho$. All nontrivial irreducibles have dimension at least two. Thus $\gamma I/4\le P\le(1-\gamma)I$ on $\HH$. This and $\sup\operatorname{spec}T=1-2\gamma$ give \eqref{eq:absolute}. The representation conventions are recalled in Section~\ref{sec:frequency}. We write $R(g)u(x)=u(xg)$ for right translation.

\subsection{Inverse moments and the endpoint}
The following elementary form of the rank-one eigenvalue criterion fixes the conventions at the edge. For the classical criterion see Aizenman and Warzel \cite[Proposition~2.1]{AW}. Write $\mu_h$ for the scalar spectral measure of $P$ at $h$. Nonnegative summation gives
\begin{equation}\label{eq:moments}
 M_j(h)=\int_{[0,1)}\frac{d\mu_h(z)}{(1-z)^j}
       =\sum_{n\ge0}c_j(n)a_n(h),\qquad 0\le a_{n+1}(h)\le a_n(h).
\end{equation}
There is no atom at one since $\ker D=0$.

\begin{proposition}\label{prop:edge}
For every unit $h$ one has $F_h(\tau)=1$ and
\begin{equation}\label{eq:edge}
 0\le\tau=M_1(h)^{-1}<1,\qquad
 h\ \text{is attaining}\ \Longleftrightarrow\
 h\in\Ran D\ \Longleftrightarrow\ M_2(h)<\infty .
\end{equation}
We take $1/\infty=0$. In the attaining case the only real unit maximizers are $\pm u_h$ where
\begin{equation}\label{eq:overlap}
 u_h=\frac{D^{-1}h}{\sqrt{M_2(h)}},\qquad
 \omega(h)=\frac{M_1(h)^2}{M_2(h)},\qquad
 \ip{Du_h}{u_h}=\frac{M_1(h)}{M_2(h)} .
\end{equation}
The right derivative $F_h'(\tau+)$ is $\omega(h)$ in this case and zero otherwise.
\end{proposition}

\begin{proof}
Since $P+tR_h$ is positive for $t\ge0$, the condition $F_h(t)\le1$ means that
\begin{equation}\label{eq:form}
               t|\ip{u}{h}|^2\le\ip{Du}{u}\qquad(u\in\HH).
\end{equation}
If $M_1$ is finite, Cauchy--Schwarz applied to $D^{1/2}u,D^{-1/2}h$ proves the bound at $t=1/M_1$. Testing with $D^{-1}\one_{[\varepsilon,1]}(D)h$ and sending $\varepsilon\downarrow0$ proves optimality, also for infinite $M_1$. The positive form $\ip{Ph}{h}>0$ implies $M_1>1$. Continuity forces $F_h(\tau)=1$.

For a positive contraction $S$, the equality $\norm{Su}=\norm{u}$ is equivalent to $Su=u$, since $S^2\le S\le I$. Here the norm is exactly one, so a nonzero norming vector must satisfy
\[
                        Du=\tau\ip{u}{h}h.
\]
The scalar on the right cannot vanish. Conversely, if $v=D^{-1}h$ exists, then $\ip{v}{h}=M_1$ and $v$ solves this equation. Injectivity gives uniqueness up to scale, and the spectral formula gives \eqref{eq:overlap}.

For $s>0$ put $J(s)=\ip{(D+sI)^{-1}h}{h}$. This function decreases strictly from $M_1$ to zero. For $t>\tau$ the unique solution of $tJ(s)=1$ is $s=F_h(t)-1$. Indeed the same form argument with $D+sI$ tests $F_h(t)\le1+s$, and equality is realized by $(D+sI)^{-1}h$. For $\tau>0$,
\[
 \frac{s}{t-\tau}=\frac{M_1J(s)}{(M_1-J(s))/s},\qquad
 \frac{M_1-J(s)}s=\int\frac{d\mu_h(z)}{(1-z)(1-z+s)}
       \uparrow M_2 .
\]
For $\tau=0$, $s/t=sJ(s)\to0$ by dominated convergence. This avoids an indeterminate ratio.
\end{proof}

\subsection{An input norm and a fixed output map}
For $0\le t<1$ let $B_t=I-tR_h$. Its quadratic form lies between $(1-t)\norm{u}^2$ and $\norm{u}^2$. The best squared gain with this cost is
\begin{equation}\label{eq:cost}
 \sup_{u\ne0}\frac{\norm{P^{1/2}u}^2}{\norm{u}^2-t|\ip{u}{h}|^2}
       =\norm{P^{1/2}B_t^{-1/2}}^2 .
\end{equation}
It is at most one precisely when \eqref{eq:form} holds. At $t=\tau$ a unit sequence with $\ip{(P+\tau R_h)u}{u}\to1$ gives ratios tending to one because the denominators are bounded below. Equality for a single vector is exactly the fixed-vector condition above. Moreover
\[
 P^{1/2}B_t^{-1/2}=P^{1/2}+\big((1-t)^{-1/2}-1\big)P^{1/2}R_h .
\]
The problem thus concerns one equivalent input norm, with a rank-at-most-one change after isometric transport. No common change of the domain and range norms is involved.

\subsection{Reading the gap from a second perturbation}\label{sub:excess}

Fix an attaining $h$. Write $A_h=P+\tau(h)R_h$ and $u=u_h$. The vector $u$ supplies a supporting functional $K\mapsto\ip{Ku}{u}$ for the norm at $A_h$. It need not be unique. For a general first derivative formula see \cite[Theorem~2.2]{GGS}. We compute the largest error of this particular functional for every perturbation size.

For positive integers $N$ let $E_N=u^\perp\cap\bigoplus_{m=1}^N\HH_m$. Set $E_\infty=u^\perp$ in $\HH$ and $\delta(\infty)=\gamma$. For $s\ge0$ put
\[
 \mathcal E_{h,N}(s)=
 \sup_{\substack{v\in\R u+E_N\\\norm v=1}}
   \left(\norm{A_h+sR_v}-1-s|\ip vu|^2\right).
\]
\begin{theorem}\label{thm:excess}
For every such $N$, including infinity, with $g=\delta(N)$,
\begin{equation}\label{eq:excess}
 \mathcal E_{h,N}(s)
 =\max_{0\le d\le1}(sd-gd^2)
 =\begin{cases}
 s^2/(4g),&0\le s<2g,\\
 s-g,&s\ge2g .
 \end{cases}
\end{equation}
A finite window admits a maximizing $v$. For $N=\infty$ and $s>0$ such a $v$ exists exactly when $\gamma$ is an eigenvalue of $D$ on $\HH$.
\end{theorem}
\begin{proof}
Since $Du$ is a nonzero multiple of $h$ and $\tau=1/M_1$, completing the square and projecting onto the frequency window give, for every unit $y\in E_N$,
\[
 \ip{(I-A_h)x}{x}
 =\min_{z\in\R}\ip{D(x-zu)}{x-zu}\ \ge\ g|\ip yx|^2 .
\]
Write $v=au+by$, $a^2+b^2=1$. For unit $x$ put $c=\ip ux$ and $d=\ip yx$. Then
\[
 |\ip vx|^2-a^2=(ac+bd)^2-a^2
 \le d\big((b^2-a^2)d+2abc\big)\le |d|.
\]
Here $c^2+d^2\le1$ and $(b^2-a^2)^2+4a^2b^2=1$. Taking Rayleigh quotients proves the upper bound without compressing the operator.

Each eigenvalue on degree $m\ge1$ has multiplicity at least $m+1$ by the right factor in Peter--Weyl, also over the reals by complexification. Thus for finite $N$ take $Dy=gy$ with $y\perp u$. Then $\ip yh=0$ since $h$ is proportional to $Du$. For each $0\le d\le1$ use
\[
  x=\sqrt{1-d^2}\,u+dy,\qquad
  v=\sqrt{(1-d)/2}\,u+\sqrt{(1+d)/2}\,y .
\]
Both bounds are equalities. Maximization in $d$ gives the formula. Passing to the limit of finite windows gives the lower bound for $N=\infty$. The same construction works if $\gamma$ is an eigenvalue, since one nonzero harmonic component of an eigenvector suffices.

Conversely, a maximizing $v$ at $s>0$ gives $\norm{A_h+sR_v}>1$. Its top spectral point is an eigenvalue by the rank-one resolvent equation since $\norm{A_h}=1$. A unit top eigenvector $x$ must give equality in the energy bound with $|d|>0$. At the minimizing $z$ this forces $\ip{(D-\gamma I)(x-zu)}{x-zu}=0$ and $x-zu\ne0$. Positivity proves necessity.
\end{proof}

In particular $\delta(N)=2-\mathcal E_{h,N}(2)$. At infinite resolution the error is quadratic near zero exactly in the gap case. Without a gap it equals $s$ and is never realized for $s>0$, although $A_h$ itself attains its norm. A single smooth nonconstant observation suffices to define $A_h$, but the supremum still ranges over a family of second directions.

\section{The cone of local observations}\label{sec:cone}

We first prove the equivalences in \pfref{A}. The last two assertions, about $H^1$ and finite budgets, follow from Proposition~\ref{prop:compact}. Our localization restricts the observation in a global quadratic form. In the local spectral gap property of Boutonnet, Ioana and Salehi Golsefidy \cite[Definition~1.2]{BIS} one restricts the norms of the function and of its translation differences and imposes a local mean condition. We keep the original translations and the global mean condition.

\subsection{A local test for a global gap}
Put $U=B_r$ and let $\K$ be the closed cone of nonnegative $L^2$ functions supported in $U$. For $f\in\K$,
\begin{equation}\label{eq:center}
 (1-m(U))\norm{f}_2^2\le\norm{Cf}_2^2
   =\norm{f}_2^2-\left(\int f\,dm\right)^2\le\norm{f}_2^2 .
\end{equation}
A gap gives $\tau(h)\ge\gamma$ for every unit vector by \eqref{eq:form}. It also gives $\Ran D=\HH$. Conversely, if $\Theta=\Theta(r)>0$, then for $u\in\HH$ and $f\in\K\cap H^1$,
\[
       \Theta|\ip{u}{f}|^2\le \norm{Cf}_2^2\ip{Du}{u}
                                 \le\norm{f}_2^2\ip{Du}{u}.
\]
The same holds for all $f\in\K$. Indeed, approximate on the open ball in $L^2$ by real smooth compactly supported functions and take positive parts, which stay in $H^1$. Testing separately against $\one_Uu_+$ and $\one_Uu_-$ gives
\[
                    \Theta\int_U|u|^2\,dm\le2\ip{Du}{u}.
\]
Apply this to $R(g)u$ and integrate in $g$. Right translations commute with $D$, so $\Theta m(U)\norm{u}^2\le2\ip{Du}{u}$. This proves the claimed quantitative comparison, which also holds for $\Theta=0$. For complex $u$ add the estimates for the real and imaginary parts.

\subsection{From individual attainment to a uniform estimate}
Give $\K_*=\{f\in\K:Cf\in\Dom D^{-1/2}\}$ the metric induced by
\[
                     \norm{f}_*=\norm{f}_2+\norm{D^{-1/2}Cf}_2 .
\]
This cone is complete by closedness of $D^{-1/2}$ and boundedness of $C$. In either of the two metrics, sets defined by $\norm{D^{-s}Cf}\le n$ are closed for $s>0$. They are intersections of the closed sublevel sets of $\norm{D^{-s}\one_{[1/k,1]}(D)Cf}$ over positive integers $k$. A finite bound includes membership in the domain.

On either cone, suppose a set $\{\norm{Tf}\le n\}$ contains a relative ball of radius $\rho$ about $f_0$, with $T$ linear on its domain. For each nonzero cone element $f$ the vector $f_0+\rho f/(2\norm{f})$ is in that ball, using the relevant norm. Subtracting $Tf_0$ shows that $f$ belongs to the domain and $\norm{Tf}\le4n\norm{f}/\rho$. No interior in a vector space is required.

Under assertion (3) of \pfref{A}, \eqref{eq:edge} covers $\K_*$ by the closed sets $\{\norm{D^{-1}Cf}\le n\}$. Baire's theorem and the preceding argument give a constant $b$ with
\[
 \norm{D^{-1}Cf}\le b(\norm{f}_2+\norm{D^{-1/2}Cf}).
\]
Writing $x=\norm{D^{-1/2}Cf}$ and $y=\norm{f}_2$ gives $x^2=\ip{D^{-1}Cf}{Cf}\le by(y+x)$. Hence $x\le b' y$ uniformly. By \eqref{eq:center} this bounds $M_1(h_f)$ on the nonzero part of $\K_*$. All of $\A_r$ belongs to this cone by Proposition~\ref{prop:compact}, whose proof uses only density of the pair. Thus $\Theta(r)>0$.

\begin{corollary}\label{cor:residual}
If $\gamma=0$, the nonzero elements with $\tau=0$ form a dense $G_\delta$ in $\K$ for the $L^2$ topology. The nonzero elements with $\tau>0$ and no critical attainment form a dense $G_\delta$ in $\K_*$ for its graph topology.
\end{corollary}
\begin{proof}
A sublevel of $\norm{D^{-1/2}Cf}$ with interior in $\K$ would give the uniform bound just obtained. A sublevel of $\norm{D^{-1}Cf}$ with interior in $\K_*$ would do so by the quadratic inequality. Both contradict the absence of a gap. Take complements of the two countable unions of closed nowhere dense sets and use \eqref{eq:edge}. The zero element belongs to every sublevel.
\end{proof}

\section{A comparison across frequencies}\label{sec:frequency}

We need an estimate that preserves the actual low-frequency gap. A lower bound in terms of $\log K$ alone would lose the dependence on the pair in \eqref{eq:E}. The following argument uses only the top few weight coordinates of an irreducible representation.

We recall the conventions. For $V_m=\operatorname{Sym}^m\C^2$ with its induced Hilbert norm write $\rho_m$ for the unitary action. The matrix coefficients form the complexification of $\HH_m$. Indeed, the irreducibles of $\SU$ are the $\rho_m$, and each contributes $(m+1)^2$ coefficients by Peter--Weyl. The Casimir computation below gives the eigenvalue $m(m+2)$, with precisely that multiplicity on the round three-sphere. We use Schur orthogonality in probability normalization, as in the standard compact-group theory \cite{Hall,Fol}. Set
\[
 e_m=\min_{\norm v=1}\frac18\sum_{s=A,B}\norm{\rho_m(s)v-v}^2 ,
 \qquad \delta(N)=\min_{1\le m\le N}e_m .
\]
The second identity follows by decomposing the left action on matrix coefficients, using self-duality of $\rho_m$. Each $e_m$ is positive for $m\ge1$ by density.

\begin{lemma}[A highest weight window]\label{lem:window}
For integers $m,N\ge1$ and $1\le l\le m+1$ one has
\begin{equation}\label{eq:window}
     2e_m\ge \left(1-\frac1l-\frac{4ml}{(N+1)(N+3)}\right)\delta(N).
\end{equation}
\end{lemma}
\begin{proof}
Let $u_j$ be the normalized symmetric monomial with $j$ occurrences of the second basis vector, $0\le j\le m$. Let $Q$ take the first $l$ coordinates and let $v$ be a minimizer for $e_m$. Define
\[
 X(g)=X_v(g)=\sqrt{\frac{m+1}l}\, Q\rho_m(g)^{-1}v,\qquad
 Y(g)=\Phi(X(g)),\qquad \Phi(x)=\frac{xx^*}{\norm x},\quad\Phi(0)=0 .
\]
The quotient is used for $x\ne0$. Schur orthogonality gives $\int XX^*\,dm=I_l/l$ and $v\mapsto X_v$ is an isometry intertwining $\rho_m$ and left translation. The map $\Phi$ preserves norms for the Hilbert--Schmidt target norm and removes a common phase. For unit $u,w$ and positive $a,b$,
\[
 \norm{\Phi(au)-\Phi(bw)}_{\HS}^2
       =(a-b)^2+2ab(1-|\ip uw|^2)\le2\norm{au-bw}^2 .
\]
The bound follows from $1-|z|^2\le2(1-\Ree z)$ and also holds at zero. Thus $\norm Y_2^2=1$ and $\ip{DY}Y\le2e_m$, with the operator acting entrywise. For $T=\int Y\,dm$,
\[
 \norm T_{\HS}^2=\int_{\{X\ne0\}}\frac{X^*TX}{\norm X}\,dm
 \le\int\norm{TX}\,dm\le
 \left(\tr\left(T^*T\int XX^*\,dm\right)\right)^{1/2}
 =\frac{\norm T_{\HS}}{\sqrt l}.
\]
Hence the constant coefficient has squared norm at most $1/l$.

Use the orthonormal Lie algebra basis
\[
 Z=\begin{pmatrix}i&0\\0&-i\end{pmatrix},\qquad
 X_1=\begin{pmatrix}0&i\\i&0\end{pmatrix},\qquad
 X_2=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
For $U$ in this basis let $T_U=d\rho_m(U)$, $a_Z=m$ and $a_{X_1}=a_{X_2}=0$. Then $T_Zu_j=i(m-2j)u_j$ and $\sum_U T_U^*T_U=m(m+2)I$. For the latter identity the two off-diagonal generators have adjacent coefficients of moduli $\sqrt{j(m-j+1)}$ and $\sqrt{(j+1)(m-j)}$, by differentiating each tensor factor. The terms moving by two cancel between the two squares, and the diagonal adds up to $(m-2j)^2+2j(m-j+1)+2(j+1)(m-j)$.

In the difference quotient of $Y(g\exp(tU))$ we may replace $X(g\exp(tU))$ by $e^{ita_U}X(g\exp(tU))$. Its derivative at zero is $W_U(g)=\sqrt{(m+1)/l}\,Q(ia_UI-T_U)\rho_m(g)^{-1}v$. Schur orthogonality and skew-adjointness give
\[
 \sum_U\norm{W_U}_2^2
  =\frac1l\sum_{j=0}^{l-1}\big[m(m+2)+m^2-2m(m-2j)\big]=2ml .
\]
The sum of the squared $L^2$ difference quotients for $Y$ therefore has upper limit at most $4ml$. This step differentiates only the smooth phase-corrected maps. Project first onto degrees $0$ through $R$. The projection commutes with right translation and is contractive. Differentiating this finite sum, using the Casimir identity and letting $R\to\infty$ gives
\[
 \sum_{k\ge0}k(k+2)\norm{Y_k}_2^2\le4ml,\qquad
 \sum_{k>N}\norm{Y_k}_2^2\le\frac{4ml}{(N+1)(N+3)} .
\]
Since $\ip{DY}Y\ge\delta(N)\sum_{k=1}^N\norm{Y_k}_2^2$, subtracting the constant and tail bounds proves \eqref{eq:window}. In fact $Y(-g)=Y(g)$, so only even degrees occur.
\end{proof}

\begin{proposition}[Relative cutoff estimate]\label{prop:relative}
Let $M_0=\lceil e^{64}\rceil$. For integers $N\ge M\ge M_0$,
\begin{equation}\label{eq:relative}
                  \delta(N)\ge \tfrac1{12}\delta(M)\frac{\log M}{\log N}.
\end{equation}
In particular $\delta(K)\gtrsim_{A,B}(1+\log K)^{-1}$ and $\delta(K^b)\gtrsim b^{-1}\delta(K)$ for $K\ge M_0$ and $b\ge1$.
\end{proposition}
\begin{proof}
Taking $l=4$ and cutoff $M$ in \eqref{eq:window} gives
\begin{equation}\label{eq:coarse}
       \delta(\lfloor M^2/64\rfloor)\ge\tfrac14\delta(M)
       \qquad(M\ge128).
\end{equation}
Indeed the tail loss is at most $1/4$ whenever $M<m\le M^2/64$. To avoid a loss at each further step set $\phi(x)=x-8\log x$. For $x\ge64$, $\phi$ is increasing and $x/3\le\phi(x)\le x$. We prove by induction on $m\ge M$ that
\begin{equation}\label{eq:phi}
          \delta(m)\phi(\log m)\ge\tfrac14\delta(M)\phi(\log M).
\end{equation}
The initial interval through $\lfloor M^2/64\rfloor$ is covered by \eqref{eq:coarse}. Thereafter put $x=\log m$, $l=\lceil x\rceil$ and $N'=\lfloor4\sqrt m\,x\rfloor$. Then $M\le N'<m$, and
\[
  \frac1l+\frac{4ml}{(N'+1)(N'+3)}\le \frac2x,\qquad
  \frac x2\le\log N'\le\frac x2+\log(4x).
\]
In particular
\[
 \phi(\log N')\le\frac x2+\log(4x)-8\log(x/2)
          \le\tfrac12(1-2/x)\phi(x).
\]
The last inequality follows from $3\log x\ge 1+\log4+8\log2$ for $x\ge64$. By \eqref{eq:window}, $e_m\phi(x)\ge\delta(N')\phi(\log N')$. Apply the induction hypothesis to $N'$ and to $m-1$, then use $\delta(m)=\min\{\delta(m-1),e_m\}$. This proves \eqref{eq:phi} and hence \eqref{eq:relative}. Integer parts alter the final constants only.
\end{proof}

\subsection{Arbitrary measures and semisimple groups}

The window argument does not require the measure to be supported on a generating pair. More generally, fix a nontrivial compact connected semisimple Lie group $G_0$ with a bi-invariant Riemannian metric. Use a maximal torus and positive roots. Let $\varpi_i$ be the fundamental weights for the Lie algebra, $\rho$ the half-sum of positive roots and $B$ a constant with
\[
 B\ge\max\left\{\sum_i\norm{\varpi_i},\ 2\norm\rho,\ 
                                  \max_{\alpha\ {\rm root}}\norm\alpha\right\}.
\]
Use real weights, so a torus derivative on a weight vector is $i$ times the weight. Let $\pi_\lambda$ run through the irreducible unitary representations of $G_0$ with nonzero highest weight $\lambda$. Set $m(\lambda)=\lceil\norm\lambda/B\rceil$. For a Borel probability measure $\mu$ put
\[
        g_\mu(K)=1-\max_{m(\lambda)\le K}
                     \left\|\int_{G_0}\pi_\lambda(s)\,d\mu(s)\right\| .
\]
There are finitely many weights in the maximum. A nontrivial constituent of the adjoint representation has a root as highest weight, so the set is nonempty for $K\ge1$.

\begin{theorem}[A relative estimate for Fourier norms]\label{thm:semisimple}
For every $\mu$ as above and integers $N\ge M\ge M_0$,
\begin{equation}\label{eq:semi}
           g_\mu(N)\ge \frac1{12}\,g_\mu(M)\frac{\log M}{\log N}.
\end{equation}
The same estimate holds in $\SU$ with the original degree cutoff. The estimate makes no assertion of positivity when $g_\mu(M)=0$.
\end{theorem}
\begin{proof}
Write $\pi_\lambda(\mu)=\int\pi_\lambda(s)\,d\mu(s)$ and $e_\lambda=1-\norm{\pi_\lambda(\mu)}$. Choose unit vectors $v,w$ with $\Ree\ip{\pi_\lambda(\mu)v}w=1-e_\lambda$. The use of two vectors lets us keep the original measure. Define
\[
  \mathscr E_\mu(F,H)=\tfrac12\int_{G_0}\norm{L_sF-H}_2^2\,d\mu(s).
\]
Construct $X_v,X_w$ by the same orthonormal coordinates in the two copies and apply $\Phi$ to obtain $Y_v,Y_w$. Then $\mathscr E_\mu(Y_v,Y_w)\le2\mathscr E_\mu(X_v,X_w)=2e_\lambda$. On an isotypic component $\omega$, put $a=\norm{F_\omega}_2,b=\norm{H_\omega}_2,z=\norm{\pi_\omega(\mu)}$. Its energy contribution is at least
\[
          \tfrac12(a^2+b^2)-zab\ \ge\ \tfrac12(1-z)(a^2+b^2).
\]
A dual block has the same norm and the same highest weight length. We may thus keep just the nonconstant components through shell $N$ and multiply their average mass in the two functions by $g_\mu(N)$.

Write $\lambda=\sum_i n_i\varpi_i$ and put $m=m(\lambda)$. Since $\norm\lambda\le B\max_i n_i$, some $n_i\ge m$. In the $\mathfrak{sl}_2$ subalgebra of the corresponding simple root $\alpha$, the highest weight vector generates the string of weights $\lambda-j\alpha$ for $0\le j\le n_i$. Choose orthonormal vectors $u_j$ from this string. We recall the normalization behind the highest weight calculation \cite{Hall}. It gives
\[
 \sum_U T_U^*T_U=(\norm\lambda^2+2\ip\lambda\rho)I,
 \qquad T_U=d\pi_\lambda(U),
\]
where $U$ runs through a real orthonormal basis adapted to the torus. These Lie algebra formulas apply also to a group that is not simply connected, using only the weights occurring for that group.

Indeed, extend the invariant inner product complex bilinearly. For a positive root $\beta$ choose $E_\beta$ with $[H,E_\beta]=i\beta(H)E_\beta$ on the torus and $(E_\beta,\overline{E_\beta})=1$, where the bar denotes conjugation relative to the compact real form. Invariance gives $[E_\beta,\overline{E_\beta}]=iH_\beta$, with $H_\beta$ dual to $\beta$. For $\beta=\alpha$, take $E=E_\alpha$, $F=-2\overline{E_\alpha}/\norm\alpha^2$, $H=-2iH_\alpha/\norm\alpha^2$. They satisfy the $\mathfrak{sl}_2$ relations. On a highest weight vector $v_+$, $EF^jv_+=j(n_i-j+1)F^{j-1}v_+$ in the derived representation, so the first vanishing power of $F$ is $n_i+1$. For the Casimir, the contribution of the real root plane on $v_+$ is
\[
  -(T_{E_\beta}T_{\overline{E_\beta}}
       +T_{\overline{E_\beta}}T_{E_\beta})v_+
                  =-T_{iH_\beta}v_+=\ip\lambda\beta v_+ .
\]
The torus contributes $\norm\lambda^2v_+$. The sum is scalar by invariance and irreducibility.

Use $u_0,\dots,u_{l-1}$ in the definition of $X$ for $1\le l\le m+1$, replacing $m+1$ in the normalization by $\dim\pi_\lambda$. Correct the phase by $a_U=\lambda(U)$ on torus directions and by zero on their orthogonal complement. All mean and translation estimates remain unchanged. The mean derivative energy before applying the squared Lipschitz constant is
\[
 \frac1l\sum_{j=0}^{l-1}
 \big(2\ip\lambda\rho+2j\ip\lambda\alpha\big)
       \le \norm\lambda\big(2\norm\rho+(l-1)\norm\alpha\big)
       \le B^2 m l .
\]
For $m(\omega)>N$ the Casimir eigenvalue is at least $\norm\omega^2>B^2N^2$, by dominance. The discarded mass is therefore at most $2ml/N^2\le4ml/((N+1)(N+3))$ for $N\ge5$. Thus \eqref{eq:window} holds with $e_\lambda,g_\mu$ in the required range. For $\SU$ with the original degrees apply the tail and constant-term estimates of Lemma~\ref{lem:window} to both vectors.

Apply the induction of Proposition~\ref{prop:relative} to all representations in the same shell at once. An empty shell leaves the minimum unchanged. This proves \eqref{eq:semi}.
\end{proof}

An alternative is to apply the single-vector calculation to $\check\mu*\mu$, where $\check\mu$ is the image under inversion. Its gap is $g_\mu(K)(2-g_\mu(K))$, resulting in the weaker constant $1/24$. In the convention of \cite[Section~1.5 and Lemma~20]{V}, using the same inner product and characters $e^{2\pi i\ip vH}$, the radius corresponding to integer $K$ here is $BK/(2\pi)$. Fixing $M$ in \eqref{eq:semi} gives a single logarithm. Allowing $M$ to vary gives the comparison needed in Section~\ref{sec:budget}.

\begin{proposition}[Finite budgets]\label{prop:compact}
On bounded subsets of $H^1\cap\HH$ every $M_j$ is finite and continuous for the $L^2$ topology. If $\A_r(K)$ is nonempty for finite $K$, each $S_j(r,K)$ is a maximum, $\Theta_r(K)>0$ is a minimum, and every $h_f$ in this class is attaining.
\end{proposition}
\begin{proof}
Let $h_m$ denote the orthogonal projection of $h$ onto $\HH_m$. Since $P$ preserves each block, Proposition~\ref{prop:relative} gives
\begin{equation}\label{eq:sobtail}
 \sum_{m>N}\norm{D^{-j/2}h_m}^2\le
 C_j\norm{\nabla h}_2^2\sup_{m>N}\frac{(1+\log m)^j}{m(m+2)} .
\end{equation}
Here $\sum_m m(m+2)\norm{h_m}^2=\norm{\nabla h}_2^2$ by the Laplacian form identity. Finite sums are continuous and this tail tends to zero uniformly on bounded sets. The same projection argument without the inverse power makes $\A_r(K)$ relatively compact in $L^2$. The support, sign and norm constraints are closed, and the gradient bound is closed by the finite partial sums. By \eqref{eq:center}, $f\mapsto h_f$ is continuous there with bounded $H^1$ image. Now apply \eqref{eq:edge}. This completes the proof of \pfref{A}.
\end{proof}

The factor $2$ in \eqref{eq:window} cannot be removed by improving the pointwise Lipschitz bound alone. For orthogonal unit vectors $u,w$ the ratio of squared distances under $\Phi$ between $u$ and $u\cos t+w\sin t$ is $1+\cos t$. It tends to $2$. This observation leaves open improvements that use the distribution of the whole orbit.

\subsection{Initial degrees and detection of a coset}

\begin{proposition}\label{prop:start}
In \eqref{eq:semi} one may replace $1/12$ by $2^{-51}$ and start at $M=9$ for the semisimple shells. In the original degrees for $\SU$ one may take $2^{-49}$ and start at $M=12$. The latter starting degree is the smallest possible for any positive universal constant.
\end{proposition}
\begin{proof}
For original degrees replace $a_Z$ in the proof of Lemma~\ref{lem:window} by $m-(l-1)$, the average of the selected weights. Completing the square reduces the derivative energy from $2ml$ to $2ml-(l-1)^2$. Take $l=2$. For any even cutoff $p$ the output is even, so the first discarded degree is at least $p+2$. Thus for $q>p$,
\[
  g_\mu(q)\ge
      \left(\frac14-\frac{4q-1}{(p+2)(p+4)}\right)g_\mu(p).
\]
For semisimple shells, using $2ml/p^2$ for the discarded mass gives the factor $1/4-2q/p^2$. The following arrays list successive cutoffs and lower bounds $1/b_i$ for the corresponding factors, with $b_i$ on the second line of each pair. The bounds follow by substitution.
\[
 \begin{array}{c|rrrrrrrrr}
   \SU &12&14&16&20&26&40&80&256&\\
   b_i & &224&32&33&19&17&13&10&\\[2pt]
   G_0 &9&10&11&13&16&24&48&128&256\\
   b_i & &324&34&29&17&16&12&8&5
 \end{array}
\]
Starting at $256$, six applications of \eqref{eq:coarse} reach $2^{134}>M_0$. Multiplying the denominators in each row by $12\cdot4^6$ gives numbers at most $2^{49}$ and $2^{51}$ respectively. If $M<M_0\le N$, use $g_\mu(M)\le g_\mu(M_{\rm start})$ and $\log M\le\log M_0$. If $N<M_0$, use monotonicity at $M_0$.

To see the obstruction, take the uniform probability on the binary icosahedral group. Each Fourier average projects onto invariants. The first nonconstant binary invariant has degree $12$ \cite[Section~10]{Weeks}. Indeed, the zeros of a homogeneous invariant of positive degree on $\C^2$ include a full orbit on the projective line. The rotation group $A_5$ has cyclic point stabilizers of order at most five, so each orbit has at least twelve points. Conversely take the product of linear factors vanishing at the twelve vertices. Its line is stable and its character descends to $A_5$ by evenness. Since $A_5$ is perfect the character is trivial. By self-duality this proves $g_\mu(11)=1$ and $g_\mu(12)=0$.
\end{proof}

At either starting cutoff $M_*$ we obtain
\begin{equation}\label{eq:coset}
 g_\mu(M_*)>0
   \quad\Longleftrightarrow\quad
 \supp\mu\ \text{is contained in no coset of a proper closed subgroup}.
\end{equation}
Indeed, norm one on a nontrivial block forces $\pi(s)v=w$ on the support for unit $v,w$, by equality in the energy bound. This puts the support in a coset of a proper stabilizer. Conversely a proper closed subgroup $H$ fixes a nonzero vector in some nontrivial representation by Peter--Weyl on $G_0/H$. Concentration on one coset then forces norm one in that block, hence zero gap at $M_*$ by Proposition~\ref{prop:start}. For finite gate sets containing the identity there is a closely related qualitative criterion at projective moment order six in dimension two, corresponding to even degrees through twelve \cite[Theorem~1 and (22)]{SMZ}. See also \cite{SlS} for computable gate-set estimates. Here the quantitative comparison keeps the measured gap at every starting cutoff. Density of the group generated by the support alone need not make a one-step average strictly contractive on every block. For instance two points in $\SU$ lie in a coset of a torus.

\subsection{Mixing at a prescribed spatial resolution}
Let $m_0$ denote Haar probability on $G_0$, $D_0=\dim G_0$ and $d_0$ the bi-invariant distance. For probabilities $\nu,\nu'$ write $W_\infty(\nu,\nu')$ for the infimum, over all couplings, of the essential supremum of the distance. Put
\[
  t_\mu(r)=\inf\{n\in\N:n\ge1,\ W_\infty(\mu^{*n},m_0)\le r\},
     \qquad L=\log(1/r).
\]
Convolution by another probability cannot increase this distance to Haar, by using the same increment in both coordinates.

\begin{theorem}\label{thm:transport}
If $g_\mu(M_*)>0$, then for all sufficiently small $r$
\begin{equation}\label{eq:mixupper}
          t_\mu(r)\le C_{G_0}\,\frac{L}{g_\mu(1/r)} .
\end{equation}
If in addition $\mu\ne m_0$ and all Fourier blocks are normal, then
\begin{equation}\label{eq:mixlower}
          t_\mu(r)\asymp_{G_0,\mu}\frac{L}{g_\mu(1/r)} .
\end{equation}
More generally weak convergence of $\mu^{*n}$ to Haar implies $W_\infty(\mu^{*n},m_0)\le C e^{-c\sqrt n}$.
\end{theorem}

\begin{proof}
Let $\psi$ be a nonnegative Lipschitz tent supported in the ball of radius $r/8$, normalized to integral one. Then $\norm\psi_2^2\le C r^{-D_0}$ and $\norm{\nabla\psi}_2^2\le C r^{-D_0-2}$ by volume comparison in normal coordinates. For $\nu=\mu^{*n}$ the probability $\nu*\psi*\check\psi$ has density $f(x)=\ip{L_\nu\psi}{L_x\psi}$. The smoothing moves each point by at most $r/4$. For an integer $K\ge1$ we have
\[
           \norm{f-1}_\infty\le C r^{-D_0} e^{-n g_\mu(K)}
                                           +C r^{-D_0-2}K^{-2}.
\]
Indeed the first term uses the norm of the convolution power on the low nonconstant blocks. The second bounds the squared $L^2$ mass above $K$ by the Casimir estimate. Choose $K=\lceil r^{-(D_0+3)}\rceil$. Then $g_\mu(K)\ge c_{G_0}g_\mu(1/r)$ by \eqref{eq:semi}, so the right side is at most $r^{D_0+1}$ for $n\ge C_{G_0}L/g_\mu(1/r)$, with the fixed frequency normalization understood.

For a nonempty Borel set $A$, write $A^u$ for its open $u$-neighbourhood. Then $\nu(A)\le m_0(A^{r/3})+r^{D_0+1}$. Unless $A^{2r/3}=G_0$, the distance to $A$ assumes the value $r/2$ by connectedness. A ball of radius $r/8$ at such a point lies in $A^{2r/3}\setminus A^{r/3}$ and has volume at least $c r^{D_0}$. Hence $\nu(A)\le m_0(A^{2r/3})$ in all cases. To obtain the coupling, partition the space into finitely many Borel cells of diameter below $r/7$. Connect two cells if their distance is below $2r/3$. For every collection of source cells the total target mass of its neighbours is at least its source mass. The finite transport problem is feasible by the max-flow min-cut theorem. For each positive flow use that amount of the product of the normalized restrictions to the two cells. The resulting coupling moves points by less than $2r/3+2r/7<r$. This proves \eqref{eq:mixupper}.

Conversely take $K=\lfloor r^{-1/2}\rfloor$. On every nonconstant block up to $K$ each matrix coefficient between unit vectors has Lipschitz constant at most $C K$ by the Casimir identity. A coupling of cost at most $r$ therefore gives $\norm{\pi_\lambda(\nu)}\le CKr$ by the vanishing Haar mean, also by passage to the infimum. For normal blocks we get
\[
           (1-g_\mu(K))^n\le CKr .
\]
Since $\mu\ne m_0$, some nonconstant Fourier block is nonzero, so $1-g_\mu(K)$ is bounded below for all large $K$. Thus $-\log(1-g_\mu(K))\le C_\mu g_\mu(K)$. By \eqref{eq:semi}, $g_\mu(K)\le C g_\mu(1/r)$, proving the lower bound. Finally, weak convergence makes the finitely many norms at $M_*$ strictly below one for some common power $\mu^{*k}$. Apply \eqref{eq:mixupper} and Proposition~\ref{prop:start} to this power and use contraction for the remaining steps.
\end{proof}

Compare the finite Wasserstein estimates in \cite[Corollary~2]{Borda} and \cite[Theorem~4]{BordaTwo}. For the lazy walk \eqref{eq:defP}, positivity gives $g_\mu=\delta$ in the original degrees. Thus $t_\mu(r)=O(L)$ is equivalent to a spectral gap. In the full range of \eqref{eq:E}, for large $K$, we obtain
\[
                  S_j(r,K)\asymp 1+r^3
                     \left(\frac{t_\mu(1/K)}{\log K}\right)^j .
\]
Here $r$ is the support radius of the input, whereas $1/K$ is the spatial resolution of the coupling. This relates the inverse moment to an independent measurement on the unperturbed walk.

For any finite $S\subset G_0$ generating a dense subgroup take the uniform probability on $S\cup\{e\}$. By \eqref{eq:coset} the initial gap is positive. Consequently for all sufficiently small $r>0$ and $n\ge C_{G_0,S}(1+L)^2$ an $r/2$-coupling exists, so all radius-$r$ balls have probability comparable to $r^{D_0}$ by comparison with Haar balls of radii $r/2$ and $3r/2$. In particular words of length at most $n$ using only $S$ form an $r$-net, after deleting the padding identities. In the projective unitary setting, compare the nonconstructive cubic bound in \cite[Theorems~5--6]{OSH}. The conclusion here is about existence. The efficient inverse-free qubit compiler of \cite[Theorem~1.2]{BSZ} addresses the separate problem of finding the words.

\section{Sharp estimates with two parameters}\label{sec:budget}

In this section constants may depend on the pair and on the fixed integer $j$. For small $r$ we prove the more precise bounds
\begin{align}
 M_j(h_f)&\ge G_j^\Gamma-C_jr^3 L^{2j}\qquad(f\in\A_r),\label{eq:alllow}\\
 c_j' r^3\delta(K)^{-j}-C_jr^3 L^{2j}
 &\le S_j(r,K)-G_j^\Gamma
 \le C_jr^3\delta(K)^{-j}+\varepsilon_j(r),\label{eq:precise}
\end{align}
where $K\ge C_{\rm loc}/r$ and $\varepsilon_j(r)\to0$ independently of $K$. With $\Sep(a)$ one can take $\varepsilon_j(r)=C_j e^{-c_j' L^{1/a}}$ after changing constants. The order $r^3$ is the volume scale of a ball. It enters the upper and lower bounds by different arguments.

\subsection{A return estimate up to the volume scale}
Let $Z_n$ be the lazy walk from $e$. Its increment law is the measure in \eqref{eq:defP}. For $f\in\A_r$ write $b=\int f\,dm$ and $a_n=a_n(h_f)$. Since displacements greater than $2r$ give disjoint supports,
\begin{equation}\label{eq:ball}
 0\le a_n=\frac{\E\ip{L_{Z_n}f}f-b^2}{1-b^2}
       \le\frac{\Pr\{d(Z_n,e)\le2r\}}{1-b^2},
 \qquad b^2\le m(B_r)\asymp r^3 .
\end{equation}
The last comparison follows by integrating the polar density $2\sin^2 t/\pi$. Let $\chi_m$ be the character of $\rho_m$. For $t=d(g,e)$ one has $\chi_m(g)=\sin((m+1)t)/\sin t$ with its continuous extension. If $2r(m+1)\le1$, the nonnegative function
\[
                        k_m(g)=\left(\frac{\chi_m(g)}{m+1}\right)^4
\]
is bounded below on $B_{2r}$ by an absolute positive constant. Its expansion is a convex combination of normalized characters up to degree $4m$, by the tensor product decomposition and evaluation at $e$. The identity $\chi_m^2=\sum_{l=0}^m\chi_{2l}$ follows by summing sines. Orthogonality therefore makes the constant coefficient $(m+1)^{-3}$. For every nontrivial constituent the expectation of the normalized character at $Z_n$ is the normalized trace of a positive matrix power, at most $(1-\delta(4m))^n$. Thus, for $m\ge1$ in this range,
\begin{equation}\label{eq:char}
 \Pr\{d(Z_n,e)\le2r\}\le
 C\left((m+1)^{-3}+\exp\left[-\frac{cn}{1+\log(m+1)}\right]\right).
\end{equation}

First take $m=\lfloor\exp(\kappa\min(L,\sqrt n))\rfloor$ with small fixed $\kappa>0$. Next take $m=\lfloor1/(10r)\rfloor$ and let $N=2\lceil A_0 L^2\rceil$ with $A_0$ sufficiently large. Equations \eqref{eq:ball} and \eqref{eq:char} yield, uniformly for small $r$,
\begin{equation}\label{eq:env}
             a_n\le Ce^{-c\min(L,\sqrt n)},\qquad a_{N/2}\le Cr^3 .
\end{equation}
In the second estimate, $A_0$ is chosen so that the exponential term in \eqref{eq:char} is at most $e^{-3L}$. For fixed $n$, the finitely many distinct nonidentity values in the support of $Z_n$ eventually miss $B_{2r}$. Hence, for all sufficiently small $r$ depending on $n$, even in the presence of exact relations,
\begin{equation}\label{eq:exact}
                a_n=\frac{p_n^\Gamma-b^2}{1-b^2}.
\end{equation}
In particular $p_n^\Gamma\le Ce^{-c\sqrt n}$ and all the $G_j^\Gamma$ are finite. On $0\le n<N$, the first bound of \eqref{eq:env} is at most $C'e^{-c'\sqrt n}$. Dominated convergence for series, with the supremum over $f$ taken termwise, gives
\begin{equation}\label{eq:err}
 \varepsilon_j(r):=\sup_{f\in\A_r}\sum_{n<N}c_j(n)|a_n-p_n^\Gamma|
                      +\sum_{n\ge N}c_j(n)p_n^\Gamma\longrightarrow0.
\end{equation}
Enlarging $A_0$ if necessary, the second sum is $O_j(r^3)$ since the stretched exponential bound on $p_n^\Gamma$ was obtained independently of $A_0$. Positivity of $f$ gives $a_n\ge p_n^\Gamma-Cr^3$ for all $n$, by keeping the returns alone in the uncentred expression. Summing to $N-1$ proves \eqref{eq:alllow}.

\subsection{The long-time contribution}
For even $N$ and $0\le z<1$ comparison of binomial coefficients gives
\begin{equation}\label{eq:binom}
 \frac{z^N}{(1-z)^j}\le\sum_{n\ge N}c_j(n)z^n
       \le 2^{j-1}\frac{z^{N/2}}{(1-z)^j}.
\end{equation}
For the lower bound use $c_j(n+N)\ge c_j(n)$. For the upper bound each ratio $(n+i)/(n-N/2+i)$ with $1\le i<j$ is at most two for $n\ge N$. In the spectral integral split at degree $\lfloor K^3\rfloor$. On the lower degrees the right side of \eqref{eq:binom} contributes at most $2^{j-1}\delta(K^3)^{-j}a_{N/2}\le C_jr^3\delta(K)^{-j}$. For $K\ge M_0$ the comparison of cutoffs follows from \eqref{eq:relative}. On the bounded remaining interval use $\delta(K^3)\ge\delta(M_0^3)>0$ and $\delta(K)\le1$. On higher degrees apply \eqref{eq:sobtail}, using $\norm{\nabla h_f}_2\le C K$. This gives at most $C_j K^{-4}(1+\log K)^j\le C_j' r^3$ since $K\ge C_{\rm loc}/r$. We have proved
\begin{equation}\label{eq:l1}
 \sup_{f\in\A_r(K)}\sum_{n\ge0}c_j(n)|a_n(h_f)-p_n^\Gamma|
                  \le\varepsilon_j(r)+C_jr^3\delta(K)^{-j}.
\end{equation}
This proves the upper bound of \eqref{eq:precise}. For $r$ bounded away from zero the upper estimate in \eqref{eq:E} follows from the same frequency split without a time cutoff, using $a_0=1$.

\subsection{Selecting a nonnegative observation}
Put $M=\lfloor K/C_1\rfloor$ with $C_1$ a sufficiently large absolute constant. Choose $C_{\rm loc}$ large enough that $K\ge C_{\rm loc}/r$ ensures $M\ge128$ and $K\le M^2/64$. Then $\delta(M)\le4\delta(K)$ by \eqref{eq:coarse}. Take a real unit eigenfunction $v$ of $D$ with eigenvalue $\delta(M)$ in the first $M$ nonconstant blocks. This is possible since the restriction is a real symmetric operator. Also $\norm{\nabla v}_2^2\le M(M+2)$.

Choose $0\le\chi\le1$ supported in $B_r$, equal to one on $B_{r/2}$ and with $\norm{\nabla\chi}_\infty\le C/r$. Let $\chi_g(x)=\chi(xg^{-1})$ and $u_{g,\pm}=\chi_g v_\pm$. Translation invariance and Fubini give
\begin{align*}
 \int_G\sum_\pm\norm{u_{g,\pm}}_2^2\,dm(g)&=\norm{\chi}_2^2\ge c r^3,\\
 \int_G\sum_\pm\norm{\nabla u_{g,\pm}}_2^2\,dm(g)
 &\le2\norm{\nabla\chi}_2^2+2\norm\chi_2^2\norm{\nabla v}_2^2
 \le C r^3(M^2+r^{-2}).
\end{align*}
The second line uses the weak chain rule for positive and negative parts. Subtract a small fixed multiple $\varepsilon/(M^2+r^{-2})$ of the second integrand from the first. One centre and one sign give a function $u$ with
\[
           \norm u_2^2-\frac{\varepsilon\norm{\nabla u}_2^2}{M^2+r^{-2}}\ge c' r^3 .
\]
Thus $\norm{\nabla u}_2/\norm u_2\le\varepsilon^{-1/2}(M^2+r^{-2})^{1/2}\le K$ by our choices of $C_1,C_{\rm loc}$. Since $\chi_g\le1$, we have $|\ip uv|\ge\norm u_2^2$. Right translate the centre back to $e$ and normalize $u$ to obtain $f\in\A_r(K)$. Apply the same translation to $v$. It remains a unit eigenfunction $v'$ of mean zero. Subtracting the mean and normalizing cannot decrease the absolute overlap, so
\begin{equation}\label{eq:mass}
 \mu_{h_f}(\{1-\delta(M)\})\ge|\ip{h_f}{v'}|^2\ge c' r^3 .
\end{equation}
This and $M_j\ge1$ prove the lower estimate of \eqref{eq:E}. The identity $\Theta_r(K)=1/S_1(r,K)$ gives its second assertion.

To retain the additive term $G_j^\Gamma$, use \eqref{eq:mass} only for times $n\ge N$. By \eqref{eq:binom} this adds at least
\[
             c'r^3 (1-\delta(M))^N\,\delta(M)^{-j}.
\]
If $\delta(M)\le1/(2N)$, Bernoulli's inequality bounds the power below by $1/2$. Otherwise $\delta(K)>1/(8N)$ and the desired positive term in \eqref{eq:precise} is absorbed by $C_jr^3 L^{2j}$. Combining this with the estimate up to $N-1$ in the proof of \eqref{eq:alllow} proves \eqref{eq:precise}.

Equation \eqref{eq:transition} follows from \eqref{eq:l1} and the lower bound in \eqref{eq:precise}. The criterion for $\Theta_r(K)\to0$ follows from \eqref{eq:E}. Since $\delta(K)\le1$, the condition of \eqref{eq:transition} for $j=2$ implies the one for $j=1$. Conversely, simultaneous convergence of $\tau$ and $\omega$ to positive limits recovers both moments by $M_1=1/\tau$ and $M_2=M_1^2/\omega$. The free constants are evaluated next.

\section{Word separation from one observation}\label{sec:sep}

\subsection{The two Green kernels on the tree}
Write $p_n(k)$ for the probability of one specified vertex at distance $k$ in the four-regular tree. Thus $p_n=p_n(0)$. For the radial transition $T$,
\[
 (Tv)_0=\tfrac12(v_0+v_1),\qquad
 (Tv)_k=\tfrac12 v_k+\tfrac18 v_{k-1}+\tfrac38 v_{k+1}\quad(k\ge1).
\]
Since $T(3^{-k/2})\le q3^{-k/2}$ with $q=(2+\sqrt3)/4<15/16$, positivity gives $p_n(k)\le q^n3^{-k/2}$. The first two Green sums $U(k)=\sum_{n\ge0}p_n(k)$ and $V(k)=\sum_{n\ge0}(n+1)p_n(k)$ vanish at infinity. They solve $(I-T)U=\one_{\{0\}}$ and $(I-T)V=U$. A radial $T$-harmonic function has its first two values equal and then all values equal by the recurrence. The decaying solutions are therefore unique. Direct substitution yields
\begin{equation}\label{eq:tree}
            U(k)=3\cdot3^{-k},\qquad V(k)=(15+12k)3^{-k}.
\end{equation}
Denote the tree moments by $G_j^{\fr}=\sum_{n\ge0}c_j(n)p_n$. Then $G_1^{\fr}=3$, $G_2^{\fr}=15$. Together with \eqref{eq:overlap} and Section~\ref{sec:budget}, this proves the remaining part of \pfref{E}. The energy of the corresponding maximizers tends to $3/15=1/5$ whenever both moments converge to these constants.

\subsection{Forward estimates}
Suppose \eqref{eq:sep} holds. Put $\theta=1/a$ and $N_0=\lfloor(L/(2C_{\rm sep}))^\theta\rfloor$, using the separation constant. For $n\le N_0$ all nonempty reduced words of length at most $n$ have displacement at least $\sqrt r>2r$ for small $r$. Thus \eqref{eq:exact} holds with $p_n$ in place of $p_n^\Gamma$. In particular $0\le a_{N_0}\le p_{N_0}\le q^{N_0}$ and $|a_n-p_n|\le Cr^3$ for $n\le N_0$. By monotonicity $a_n\le q^{N_0}$ until $N$ of Section~\ref{sec:budget}. Consequently
\begin{equation}\label{eq:seperr}
 \varepsilon_j(r)\le C_j\big((1+N)^j(r^3+q^{N_0})+(1+N)^jq^N\big)
           \le C_j'e^{-c_j' L^\theta}.
\end{equation}
For $K=\exp(\exp(\eta L^\theta))$ the other error in \eqref{eq:l1} is at most $C_j\exp(-3L+j\eta L^\theta)$ by \eqref{eq:relative}. Take $\eta>0$ small for $j=2$. This gives the weighted sum in \eqref{eq:B}. The other terms follow since $(x,y)\mapsto(1/x,x^2/y)$ is Lipschitz near $(3,15)$. This proves \pfref{B}. More generally $K\le\exp(r^{-\beta})$ with $0<\beta<3/j$ gives $r^3\delta(K)^{-j}=O(r^{3-j\beta})$.

\subsection{Detecting a single word}
For the normalized tent $f_r$ of \pfref{C}, polar integration gives $\norm{\nabla f_r}_2\le C/r$ and $\norm{f_r}_\infty\le C r^{-3/2}$. Integrating along a shortest geodesic of translations yields
\[
      \norm{L_gf_r-f_r}_2\le d(g,e)\norm{\nabla f_r}_2 .
\]
The estimate follows first for smooth functions by Minkowski's inequality and then by $H^1$ approximation. Hence for some fixed $\kappa>0$, $d(g,e)\le\kappa r$ implies $\ip{L_g f_r}{f_r}\ge1/2$.

No freeness is assumed in the following test. A nonempty reduced word $w$ of length $n$ with $d(w(A,B),e)\le\kappa r$ gives a path of probability $8^{-n}$ at time $n$, disjoint from the paths that return in the abstract free group. Other uncentred correlations are nonnegative. For $b=\int f_r\,dm$ and $a_k=a_k(h_{f_r})$ we obtain
\begin{equation}\label{eq:hit}
                p_k+\tfrac12\,8^{-n}\one_{\{k=n\}}\le(1-b^2)a_k+b^2
                         \qquad(k\ge0).
\end{equation}
Because $a_k\ge0$, summing after subtracting $b^2$ gives, for any integer $J>n$,
\begin{equation}\label{eq:near}
 M_j(h_{f_r})\ge G_j^{\fr}+\tfrac12\,8^{-n}
                         -C_j J^{j-1}q^J-C_jJ^jr^3 .
\end{equation}
In particular for $j=1$ the cutoff $J=128n$ suffices for the explicit implication
\begin{equation}\label{eq:explicit}
 b^2\le 65536^{-n},\quad
 \tau(h_{f_r})\ge\tfrac13-8^{-n}/64
       \quad\Longrightarrow\quad d(w(A,B),e)>\kappa r .
\end{equation}
Indeed $16(15/16)^{128n}\le8^{-n}/8$ and $128n\,65536^{-n}\le8^{-n}/8$. Thus \eqref{eq:hit} would give $M_1\ge3+8^{-n}/4$, whose product with $1/3-8^{-n}/64$ is greater than one.

Assuming \eqref{eq:C}, choose $r=\exp(-K_0 n^a)$ with $K_0$ large enough that $r$ is in the stated range and both hypotheses of \eqref{eq:explicit} hold for every $n\ge1$. This is possible since $b^2\le Cr^3$ and $L^{1/a}=K_0^{1/a}n$. Absorb $\kappa$ into the exponent. The converse follows from \pfref{B} since $C/r\le\exp(\exp(\eta L^{1/a}))$ eventually. This proves \pfref{C}.

\begin{theorem}[A joint rate criterion]\label{thm:joint}
Fix a dense pair, an integer $j\ge1$, $a\ge1$ and a finite budget $K=K(r)\ge C_{\rm loc}/r$, taking $C_{\rm loc}$ large enough to include the tents. The three conditions are equivalent, with bounds required for every sufficiently small $r$. Positive constants $c,C$ are independent of $r$ and may change from line to line.
\begin{align*}
 \text{(i)}\quad& S_j(r,K)\le G_j^{\fr}+Ce^{-c L^{1/a}},\\
 \text{(ii)}\quad& \sup_{f\in\A_r(K)}|M_j(h_f)-G_j^{\fr}|\le Ce^{-c L^{1/a}},\\
 \text{(iii)}\quad& \Sep(a)\quad\text{and}\quad r^3\delta(K)^{-j}\le Ce^{-c L^{1/a}}.
\end{align*}
\end{theorem}
\begin{proof}
Clearly (ii) implies (i), and (iii) implies (ii) by \eqref{eq:l1} and \eqref{eq:seperr}. All paths returning in the free group return in $\Gamma$, so $G_j^\Gamma\ge G_j^{\fr}$. The lower bound in \eqref{eq:precise} and (i) imply the budget condition in (iii), since $r^3 L^{2j}\le C e^{-L}$. If a word as in \eqref{eq:hit} exists with $n<N$, use \eqref{eq:near} with $J=N$ and (i). It follows that $8^{-n}\le C'e^{-c' L^{1/a}}$. Hence $n\ge c'' L^{1/a}$ for small $r$. This inequality also holds for $n\ge N$. Taking $r=\exp(-K_0 n^a)$ with $K_0$ large again excludes all such words, including exact relations. This proves (iii).
\end{proof}

\subsection{What happens without a budget}
If $\gamma>0$, then $a_n(h)\le(1-\gamma)^n$ for every unit vector $h$. Uniformity in \eqref{eq:exact} for fixed $n$, followed by summation, gives $M_j(h_f)\to G_j^\Gamma$ uniformly over all local nonnegative unit $L^2$ observations. For a free pair this gives the first line of \eqref{eq:D}. If $\gamma=0$, \pfref{A} gives $\Theta(r)=0$ for every $r$. For any attaining sequence $h_i$ with $\tau_i\to0$, its maximizers $u_i$ satisfy
\[
           \norm{D^{1/2}u_i}^2=\tau_i|\ip{u_i}{h_i}|^2\le\tau_i .
\]
The range of $D^{1/2}$ is dense, so $u_i\rightharpoonup0$. The attaining operators $P+\tau_iR_{h_i}$ converge in norm to the nonattaining operator $P$ of norm one. This proves \pfref{D}.

For example, fix $0<b<1/3$ and put $K_b(r)=\inf\{K:\Theta_r(K)\le b\}$. For a free pair with a gap it is infinite for all small $r$. For a free pair without a gap it is finite for every $r$, and \eqref{eq:precise} with $j=1$ implies $\delta(K)\le C_b r^3$ whenever $\Theta_r(K)\le b$ and $K\ge C_{\rm loc}/r$, for small $r$. Together with \eqref{eq:relative} and monotonicity this yields
\begin{equation}\label{eq:costlower}
                         K_b(r)\ge\exp(c_b r^{-3}).
\end{equation}
A smaller budget below $C_{\rm loc}/r$ would also give $\Theta_r(C_{\rm loc}/r)\le b$, contradicting the same bound there. No quantitative separation hypothesis enters \eqref{eq:costlower}.

\begin{proposition}[Where low-threshold optimizers live]\label{prop:escape}
For any dense pair fix $0<b<1/G_1^\Gamma$. For small $r$, every $f\in\A_r$ with $\tau(h_f)\le b$ has unit maximizers $u$ satisfying
\begin{equation}\label{eq:omegaescape}
    |\ip{u}{h_f}|^2+\ip{Du}u\le C_b r^3,\qquad
    \sum_{1\le k\le M}\norm{u_k}^2\le C_b r^3(1+\log M)\quad(M\ge1).
\end{equation}
Hence on every scale $\log M=o(r^{-3})$ their mass below $M$ tends uniformly to zero. This applies even to a fixed downward deviation of $\tau$ from the limiting value.
\end{proposition}
\begin{proof}
Let $h=h_f$ and $S_N=\sum_{n<N}a_n(h)$. Multiply $Du=\tau\ip uh h$ by $\sum_{n<N}P^n$ and pair with $h$. Then
\[
  (1-\tau S_N)\ip uh=\ip{u}{P^Nh},\qquad
  (1-\tau S_N)^2|\ip uh|^2\le a_{2N}(h).
\]
Use $N$ from \eqref{eq:env}. By \eqref{eq:err}, $S_N\to G_1^\Gamma$ uniformly. Thus $1-\tau S_N\ge(1-bG_1^\Gamma)/2>0$ eventually. Now $a_{2N}\le a_{N/2}\le Cr^3$ and $\ip{Du}u=\tau|\ip uh|^2$. The remaining bound follows from $\delta(M)\sum_{k\le M}\norm{u_k}^2\le\ip{Du}u$ and \eqref{eq:relative}. In particular these optimizers converge weakly to zero whenever $r\to0$.
\end{proof}

\section{Regularity and attainment on a fixed ball}\label{sec:weights}

In \pfref{A} the two extreme choices of regularity were $L^2$ and $H^1$. We now locate the boundary for an entire scale of Hilbert norms. This also distinguishes compactness from the existence of an optimal observation.

Let $w(0)=w(1)\ge1$ and let $w$ be nondecreasing on the nonnegative integers with $w(2m)\le D_w w(m)$ for $m\ge1$. With $f_m$ the projection on $\HH_m$, set
\[
 \norm{f}_w^2=\sum_{m\ge0}w(m)^2\norm{f_m}_2^2,\quad
 H_w=\{f:\norm{f}_w<\infty\},\quad
 H_w(U)=\{f\in H_w:f=0\ \text{on }G\setminus U\}.
\]
Use $U=B_r$, $Q=\lceil 1/r\rceil$ and $T_t f=D^{-t}Cf$ for $t>0$. An undefined output has infinite norm. Define
\[
 \mathcal B_t(w;Q)=\sup_{k\in\N,\,k\ge Q}\frac{\delta(k)^{-t}}{w(k)},\qquad
 b_t(w)=\limsup_{k\to\infty}\frac{\delta(k)^{-t}}{w(k)} .
\]

\begin{theorem}[A local weighted norm]\label{thm:weighted}
For every dense pair,
\begin{equation}\label{eq:weighted}
 \sup_{\substack{0\ne f\in H_w(U)\\ f\ge0}}
       \frac{\norm{T_t f}_2^2}{\norm f_w^2}
 \asymp \frac1{w(Q)^2}+r^3\mathcal B_t(w;Q)^2 .
\end{equation}
The upper bound holds also without the sign constraint. Constants depend only on the pair, $t$ and $D_w$. Restricting the left side to functions in $H^1\cap H_w(U)$ leaves the comparison valid.
\end{theorem}

\begin{proof}
We give the localization argument since sharp frequency projections need not preserve support. Let $A_s$ be convolution by uniform probability on the conjugacy class at distance $s$ from $e$. It enlarges supports by at most $s$ and has multiplier
\[
                 a_m(s)=\frac{\sin((m+1)s)}{(m+1)\sin s}.
\]
Indeed the measure is central, and the character gives the trace. Write $a=\log_2 D_w$. Doubling gives $w(m)/w(k)\le D_w(m/k)^a$ for $m\ge k\ge1$. Fix an integer $p>a+2$ and $s_k=1/(16pk)$. The operator $A_{s_k}^p$ maps $L^2$ into $H^1\cap H_w$ with $H_w$ norm at most $C_p w(k)$. This follows from $|a_m(s_k)|\le\min(1,C_p k/(m+1))$. For $m\le k$ the multiplier of the power is bounded below by a positive constant depending on $p$.

For $k\ge Q$ take a real unit eigenfunction $v$ in a single degree $1\le m\le k$ with $Dv=\delta(k)v$. By translating on the right and choosing a sign, arrange that $\norm{\one_{B_{r/2}}v_+}_2^2\ge m(B_{r/2})/2$, where $m(\cdot)$ denotes Haar probability. This follows by adding the two signs and averaging the centre. Normalize the truncated positive part in $L^2$ and apply $A_{s_k}^p$ to obtain $u_k$. It is nonnegative, supported in $U$, and
\begin{equation}\label{eq:uk}
 \norm{u_k}_2\le1,\qquad \norm{u_k}_w\lesssim w(k),\qquad
                   |\ip{Cu_k}v|\gtrsim r^{3/2}.
\end{equation}
Here self-adjointness moves the convolution onto $v$. This proves the second lower bound. Applying $A_{s_Q}^p$ to the normalized indicator of $B_{r/2}$ gives a nonnegative function $u_*$ that agrees with that indicator on $B_{r/4}$. It has $1\gtrsim\norm{u_*}_2\gtrsim1$ and $\norm{u_*}_w\lesssim w(Q)$. Use \eqref{eq:center} and $D\le I$ for the first bound.

For the upper bound we first have $\norm f_2\lesssim\norm f_w/w(Q)$ on $H_w(U)$. Indeed the squared Hilbert--Schmidt norm of projection onto degrees $m<J$ after multiplication by $\one_U$ is $m(U)\sum_{m<J}(m+1)^2$, by translation invariance of the diagonal kernel. Take $J=\lfloor cQ\rfloor$ with small $c$ to make this less than $1/2$, and use $w(J)\gtrsim w(Q)$ by doubling. For bounded $Q$, use doubling directly.

For $r$ small choose $N$ as in \eqref{eq:env} for radius $2r$. That estimate applies to $\ip{P^n Cg}{Cg}/\norm g_2^2$ for arbitrary nonzero $g$ supported in $B_{2r}$, by taking absolute values in the uncentred overlap and dropping the subtracted constant. In particular
\begin{equation}\label{eq:far}
                  \norm{P^{N/4}Cg}_2^2\lesssim r^3\norm g_2^2 .
\end{equation}
Fractional powers use the positive functional calculus. To preserve this volume factor after weighting, for $k=2^\ell Q$, $\ell\ge0$, use $F_k=(I-A_{s_k})^p A_{s_k}^p$. It preserves support up to $2ps_k=1/(8k)\le r$. Its multiplier has absolute value bounded below on $k\le m<2k$, and for $m\ge1$ is bounded above by
\[
                    C_p\min\{(m/k)^{2p},(k/m)^p\}.
\]
The first bound on the shell follows from $1-a_m(s_k)\asymp m(m+2)s_k^2$ there, by averaging $1-\cos((m-2i)s_k)$ over $0\le i\le m$. The same average gives the small-frequency upper bound. The multiplier vanishes at zero. After squaring and multiplying by $w(k)^2/w(m)^2$, the bounds become $C_p(m/k)^{4p-2a}$ for $k\ge m$ and $C_p(k/m)^{2p}$ for $k\le m$. Both exponents are positive. Summing the two geometric series gives
\[
             \sum_{\ell\ge0}w(k)^2\norm{F_k f}_2^2\lesssim\norm f_w^2 .
\]
The $F_k$ commute with $P$ and $C$. Apply \eqref{eq:far} to $F_k f$, then sum and use the lower multiplier bounds. For degrees below $Q$ use \eqref{eq:far} on $f$ itself and $w(Q)\norm f_2\lesssim\norm f_w$. We get
\begin{equation}\label{eq:wreturn}
       \norm{P^{N/4}Cf}_w^2\lesssim r^3\norm f_w^2,\qquad
       \norm{D^{-t}P^{N/4}Cf}_2^2\lesssim r^3\mathcal B_t(w;Q)^2\norm f_w^2 .
\end{equation}
In the second inequality assume $\mathcal B_t(w;Q)<\infty$. Above degree $Q$ use its definition, and on degrees up to $Q$ use $\delta(Q)^{-t}$ and the unweighted estimate.

Choose an integer $J\ge2t$. For $0\le z<1$,
\[
 (1-z)^{-2t}\lesssim_J \sum_{n<N}c_J(n)z^n+z^{N/2}(1-z)^{-2t}.
\]
For $1-z\le1/N$ use the second term. Otherwise the first sum dominates $(\sum_{n<\lceil N/J\rceil}z^n)^J\gtrsim_J(1-z)^{-J}$. In the spectral integral for $Cf$, \eqref{eq:env} bounds the finite sum by $O_J(\norm f_2^2)$. Equation \eqref{eq:wreturn} handles the other term. For $r$ bounded below, the spectral bound on each degree gives \eqref{eq:weighted} directly, since $Q$ is bounded.
\end{proof}

\subsection{Two thresholds for individual observations}
\begin{corollary}\label{cor:weights}
Fix $U$. On its nonnegative cone in $H_w(U)$ the following statements hold.
\begin{enumerate}
\item Every nonzero observation has $\tau(h_f)>0$ if and only if $B_{1/2}(w;1)<\infty$.
\item Every nonzero observation with $\tau(h_f)>0$ is attaining if and only if $B_1(w;1)<\infty$.
\end{enumerate}
When the respective bound fails, exceptions to the corresponding universal assertion form a dense $G_\delta$ in the cone with the $H_w$ topology in (1), and in the part with $T_{1/2}f$ defined with its graph topology in (2).
\end{corollary}
\begin{proof}
Sufficiency follows degree by degree and from \eqref{eq:edge}. In (1), interior of any sublevel in the cone gives boundedness by the argument of Section~\ref{sec:cone}, contrary to \eqref{eq:weighted} when $B_{1/2}(w;1)=\infty$. In (2), interior of a sublevel of $\norm{T_1 f}$ gives
\[
        \norm{T_1 f}\le C(\norm f_w+\norm{T_{1/2}f}),\qquad
        \norm{T_{1/2}f}^2\le\norm{T_1 f}\norm f_w .
\]
Hence $\norm{T_1 f}\lesssim\norm f_w$ on that whole graph cone. This includes all the tests \eqref{eq:uk} by Proposition~\ref{prop:compact}. It contradicts $B_1(w;1)=\infty$. The two cones are complete and the sublevels closed as in Section~\ref{sec:cone}. Apply Baire's theorem.
\end{proof}

For example, $w(k)=(1+\log k)^s$ for $k\ge1$ suffices for (1) when $s\ge1/2$ and for (2) when $s\ge1$, by \eqref{eq:relative}. These are sufficient exponents, with no assertion of necessity for any given pair. The intrinsic scale $w_s(k)=\delta(k)^{-s}$ for $k\ge1$, with $w_s(0)=w_s(1)$, for $s\ge0$ is doubling by \eqref{eq:relative}, and grows at most logarithmically to the power $s$.

\begin{corollary}\label{cor:frechet}
If $\gamma=0$, then for each $t>0$ the nonnegative elements of
\[
                    \bigcap_{0<s<t}H_{w_s}(U)
\]
outside the domain of $T_t$ form a dense $G_\delta$ in its nonnegative cone with the intersection topology. All lower positive powers $T_s$ are defined on that space. In particular at $t=1$ the exceptional observations have a positive threshold without critical attainment even though every lower inverse power is defined.
\end{corollary}
\begin{proof}
A sequence $s_n\uparrow t$ of positive exponents defines the topology by increasing norms. Completeness follows by identifying all limits in $L^2$. Interior of a closed sublevel would give $\norm{T_t f}\lesssim\norm f_{w_{s_n}}$ on the cone for one $n$. The tests in \eqref{eq:uk} belong to every one of these spaces and contradict this bound because $\delta(k)^{s_n-t}\to\infty$.
\end{proof}

\subsection{An exact essential norm and existence of extremizers}

The essential norm of a bounded operator is its distance in operator norm to the compact operators. We compute this distance on the linear space of signed observations. It gives an attainment theorem even on the positive cone. For the Hilbert space argument using weak limits of maximizing sequences see \cite[p.~5]{AGPT} and \cite[Theorem~2.1]{Nor}. Here the key estimate separates the supremum on the cone from the essential norm on the whole space.

\begin{theorem}\label{thm:essential}
Suppose $\mathcal B_t(w;1)<\infty$. The operator $T_t:H_w(U)\to\HH$ is compact exactly when $b_t(w)=0$. If $w(k)\to\infty$ and $w(k+1)/w(k)\to1$, then
\begin{equation}\label{eq:essential}
                  \norm{T_t}_{\rm ess}=\sqrt{m(U)}\, b_t(w).
\end{equation}
Under the same two additional hypotheses let $W$ multiply degree $k$ by $w(k)$ and $S=D^{-t}CW^{-1}$ on $L^2$. Regard $T_t$ as taking values in $L^2$. Then $T_tT_t^*-m(U)S^2$ is compact.
\end{theorem}

\begin{proof}
A vanishing limsup gives finite-rank approximation by truncating degrees. For bounded $w$ the domain has an equivalent $L^2$ norm and $T_t$ is bounded below by \eqref{eq:center}, so it is not compact. For $w\to\infty$ the tests $u_k/w(k)$ in \eqref{eq:uk} are weakly null in $H_w$, being bounded there and converging to zero in $L^2$. If $b_t(w)>0$, their images do not converge to zero in norm. These tests are nonnegative.

For the exact formula assume the two additional hypotheses and write $b=b_t(w)$. Let $W:H_w\to L^2$ multiply degree $k$ by $w(k)$. Two facts account for the exact constant.

\lead{Multiplication by cutoffs}
For smooth $\chi$ the commutator $W\chi W^{-1}-\chi$ is compact on $L^2$, where $\chi$ denotes multiplication. For a harmonic $\chi_l$ of fixed degree $l$, products with degree $k$ have degrees in $[|k-l|,k+l]$ by the tensor product rule. Each block diagonal of the difference has multiplier $w(k+i)/w(k)-1\to0$ for fixed shift $i$, and is compact. With $a=\log_2 D_w$ the conjugated multiplication operator has norm at most
\[
             (2l+1)D_w(1+l)^a\norm{\chi_l}_\infty,\qquad
                  \norm{\chi_l}_\infty\le(l+1)\norm{\chi_l}_2 .
\]
The first bound sums the block diagonals. The second uses the diagonal projection kernel. Smoothness gives summability by applying powers of the Laplacian. This proves compactness by passage to the norm limit.

\lead{Almost invariant vectors}
If $\norm{y_i}_2=1$ and $\ip{Dy_i}{y_i}\to0$, then $|y_i|^2\,dm$ converges weakly to Haar probability. Indeed the $L^1$ difference of the densities before and after each generator is bounded by $2\norm{L_s y_i-y_i}_2$. By \eqref{eq:energy} each weak limit is $\Gamma$-invariant, hence $G$-invariant.

We use the second fact on images of any weakly null unit sequence $z_i$ in $L^2$. The self-adjoint operator $S$ commutes with $D$. On $D>\eta$ it is compact for each $\eta>0$ since $W^{-1}$ is compact on $L^2$. Thus $\ip{DSz_i}{Sz_i}\to0$ by splitting at $\eta$ and then taking $\eta\downarrow0$. For continuous real $\phi$,
\begin{equation}\label{eq:haarweak}
       \ip{\phi Sz_i}{Sz_i}=\left(\int\phi\,dm\right)\norm{Sz_i}^2+o(1).
\end{equation}
This follows on subsequences where the norms have positive limit by normalizing, and is immediate when they tend to zero.

Let $\Pi$ project orthogonally onto $W H_w(U)$, so $T_tT_t^*=S\Pi S$. Take smooth $0\le\chi_\pm\le1$ with $\chi_-$ supported inside $U$ and $\chi_+=1$ on $\overline U$. The first fact shows that $(I-\Pi)\chi_-$ and $(1-\chi_+)\Pi$ are compact. Indeed $W\chi_- W^{-1}$ has range in $W H_w(U)$ and $W\chi_+ W^{-1}$ is the identity there. Taking adjoints as well gives
\[
      \norm{\chi_- Sz_i}^2-o(1)\le\norm{\Pi Sz_i}^2
                         \le\norm{\chi_+ Sz_i}^2+o(1).
\]
Use \eqref{eq:haarweak} with $\phi=\chi_\pm^2$ and let the two cutoffs approach $\one_U$ in $L^2$, possible since $m(\partial U)=0$. The quadratic form of $S\Pi S-m(U)S^2$ tends to zero on every such sequence. This implies compactness. Otherwise some spectral projection on $[\epsilon,\infty)$ or $(-\infty,-\epsilon]$ has an orthonormal sequence in its range.

Finally $\norm S_{\rm ess}=b$. Truncation gives the upper bound. When $b>0$, take $k_i\to\infty$ realizing the limsup and replace each $k_i$ by a degree realizing $\delta(k_i)$. This can only increase the ratio. The new degrees still tend to infinity since $w(k_i)\to\infty$ and $\delta(k_i)\to0$. Choose unit eigenvectors in a subsequence of distinct degrees for the reverse inequality. Now use $\norm{T_t}_{\rm ess}^2=\norm{T_tT_t^*}_{\rm ess}$, which also follows by cutting off the finite-dimensional spectral subspaces above the essential norm of $T_tT_t^*$.
\end{proof}

\begin{corollary}[An optimal local observation]\label{cor:optimal}
Suppose $\mathcal B_t(w;1)<\infty$, $w(k)\to\infty$ and $w(k)=o(k^{3/2})$. For all sufficiently small $r$ the supremum in \eqref{eq:weighted} is attained. Every maximizing sequence normalized in $H_w$ has a strongly convergent subsequence. The same holds for signed observations. In particular these conclusions hold for $w=w_t$ if $\gamma=0$, even though $T_t$ is then noncompact.
\end{corollary}
\begin{proof}
No condition on adjacent ratios is needed. The difference $T_t-P^{N/4}T_t$ is compact for each fixed $N$. Indeed on $D>\eta$ use compactness of the embedding in $L^2$, and on $D\le\eta$ use $1-(1-x)^{N/4}\to0$ as $x\downarrow0$. Hence \eqref{eq:wreturn} gives $\norm{T_t}_{\rm ess}\lesssim r^{3/2}\mathcal B_t(w;1)$. The positive supremum of norms $a_+$ on the unit cone is at least $c/w(Q)$, strictly larger for small $r$. For a maximizing sequence $f_i\rightharpoonup f$ after extraction, $f$ is in the cone by weak closedness. Splitting at $f$ and subtracting arbitrary compact operators on $f_i-f$ gives
\[
       a_+^2\le a_+^2\norm f_w^2+\norm{T_t}_{\rm ess}^2(1-\norm f_w^2).
\]
Thus $\norm f_w=1$ and convergence is strong. The signed proof is identical. For $w_t$ we have $\mathcal B_t=b_t=1$ and the growth follows from \eqref{eq:relative}.
\end{proof}

At $t=1/2$ this selects a nonnegative observation of unit $H_w$ norm with the \emph{smallest} admissible threshold for $P+\lambda\ip{\cdot}{Cf}Cf$, since that threshold is $\tau(h_f)/\norm{Cf}_2^2=\norm{T_{1/2} f}^{-2}$. Attainment by the input vector at this selected threshold is a further question, governed by $T_1 f$. For instance both optimizations are realized for $w(k)=1+\log k$, $k\ge1$, and small $r$.

\section{Stationary variance and quadratic decisions}\label{sec:variance}

\subsection{Variance at a finite horizon}
Start the Markov chain $(X_n)$ in Haar probability and multiply on the left by independent increments with the law in \eqref{eq:defP}. Symmetry gives reversibility and $\E[h(X_k)\mid X_0]=P^kh(X_0)$. For real $h\in\HH$ of norm one the covariance at lag $k$ is $a_k(h)$. Thus
\begin{equation}\label{eq:var}
 V_n=n\,\Var\!\left(\frac1n\sum_{i=0}^{n-1}h(X_i)\right)
       =1+2\sum_{k=1}^{n-1}(1-k/n)a_k(h)\uparrow2M_1(h)-1 .
\end{equation}
A variance bound for all observables of a reversible chain is classically related to a spectral bound \cite[Theorem~14]{RR}. Here the observable is fixed and its finite-horizon error decides attainment. In fact for finite $M_1$,
\begin{equation}\label{eq:bias}
 n(V_\infty-V_n)=2\sum_{k\ge1}\min\{k,n\}a_k(h)
                       \uparrow2(M_2(h)-M_1(h)).
\end{equation}
The identity follows by subtraction and the limit by nonnegativity in \eqref{eq:moments}. A bounded left-hand side is equivalent to finite $M_2$, proving \pfref{F}. When the limit $b_\infty$ in \eqref{eq:bias} is finite, both coupling and overlap can be read from two variance characteristics,
\[
       \tau=\frac{2}{V_\infty+1},\qquad
       \omega=\frac{(V_\infty+1)^2}{2(V_\infty+1+b_\infty)}.
\]

Under the hypotheses of \pfref{B}, uniformly over the stated observations and every $n\ge1$,
\[
 V_\infty=5+O(e^{-cL^{1/a}}),\qquad
 n(V_\infty-V_n)=24+O(q^n+e^{-cL^{1/a}}).
\]
Indeed the weighted error in \eqref{eq:B} controls the error in \eqref{eq:bias} for every $n$. On the tree $2\sum_{k\ge1}kp_k=2(15-3)=24$ and $2\sum_{k>n}(k-n)p_k\le Cq^n$. These are population identities. A fixed starting point has only a countable orbit, so these assertions give neither total variation mixing from a point nor a uniform statistical test from one finite sample.

\subsection{An optimization problem with adjustment costs}
Suppose the state follows the same stationary transition, and a real, square-integrable rule $u(X_i)$ must have mean zero. Its linear reward is $\E[h(X_i)u(X_i)]$. Charge one quarter of the expected squared change between two successive states and a holding cost $\varepsilon\norm u^2/2$. Stationarity gives $\E|u(X_{i+1})-u(X_i)|^2=2\ip{Du}u$, so the value per period is
\begin{equation}\label{eq:value}
  \mathcal V(\varepsilon)=
  \sup_{u\in\HH}\left(\ip hu-\tfrac12\ip{Du}u-\tfrac\varepsilon2\norm u^2\right).
\end{equation}

\begin{proposition}\label{prop:decision}
For $\varepsilon>0$ the unique optimal rule is $v_\varepsilon=(D+\varepsilon I)^{-1}h$. At zero cost of holding, $\mathcal V(0)=M_1(h)/2$ in the extended sense. When this value is finite the following conditions are equivalent.
\begin{enumerate}
\item An admissible rule realizes $\mathcal V(0)$.
\item The norms $\norm{v_\varepsilon}_2$ stay bounded as $\varepsilon\downarrow0$.
\item $\mathcal V(0)-\mathcal V(\varepsilon)=O(\varepsilon)$.
\item The critical operator in \eqref{eq:threshold} attains its norm.
\end{enumerate}
In this case $v_\varepsilon\to D^{-1}h$ in $L^2$ and $\mathcal V'(0+)=-M_2(h)/2$.
\end{proposition}
\begin{proof}
Completing the square gives $\mathcal V(\varepsilon)=J(\varepsilon)/2$. This increases to $\mathcal V(0)$ since for every fixed rule its penalized value increases to its unpenalized value. The first variation at zero holding cost is $h-Du$ and the objective is strictly concave since $\ker D=0$. Thus the optimum exists precisely when $h\in\Ran D$. The integrals for $\norm{v_\varepsilon}^2$ and $2(\mathcal V(0)-\mathcal V(\varepsilon))/\varepsilon$ increase to $M_2$, with respective integrands $(1-z+\varepsilon)^{-2}$ and $((1-z)(1-z+\varepsilon))^{-1}$. Dominated convergence gives the claimed strong convergence in the finite case.
\end{proof}

In the regime of \pfref{B} the unpenalized value tends to $3/2$, the optimal squared norm to $15$, and the marginal loss to $15/2$. The prediction formula $v_\varepsilon=\sum_{k\ge0}(1+\varepsilon)^{-k-1}P^kh$ gives a discounted implementation. This example specifies a quadratic decision problem on a given chain. It does not impose a market equilibrium or an empirical interpretation on the rotation law.

\subsection{A local observation with finite value and no optimizer}\label{sub:circle}

To see the distinction in an actual rotation walk, consider a different compact group, $\R/\Z$, with
\[
  \theta=(\sqrt5-1)/2,\qquad P=\tfrac12 I+\tfrac14(L_\theta+L_{-\theta}).
\]
On frequency $l\ne0$, $D=I-P$ has eigenvalue $\lambda_l=\sin^2(\pi l\theta)$. The proofs of \eqref{eq:edge}, \eqref{eq:bias} and Proposition~\ref{prop:decision} apply without change. Fourier criteria for the Poisson equation and its square-root version on the circle appear in \cite[Section~2]{Czu}, with twice our $D$ for the nonlazy walk. See also \cite{BB} on the role of Diophantine approximation for circle walks. We impose positivity and localization before centering, and compare the rates of three different extremal quantities.

\begin{proposition}\label{prop:circle}
Inside any open arc and for every $\alpha\ge1$ there is a nonzero continuous nonnegative $f_\alpha$ supported there such that, with $h=h_{f_\alpha}$ and $t>0$,
\[
          f_\alpha\in H^s\quad(0\le s<\alpha),\qquad
          h\in\Dom D^{-t}\quad\Longleftrightarrow\quad 2t<\alpha .
\]
For the remaining assertions assume $1<\alpha\le2$. Then $\tau(h)>0$, but $P+\tau(h)R_h$ does not attain its norm. With $\Psi_\alpha(n)=n^{2-\alpha}$ for $\alpha<2$ and $\Psi_2(n)=\log n$, as $n\to\infty$,
\begin{equation}\label{eq:circle}
 n(V_\infty-V_n)\asymp\norm{v_{1/n}}_2^2
       \asymp n\big(\mathcal V(0)-\mathcal V(1/n)\big)
       \asymp\Psi_\alpha(n).
\end{equation}
As $u\downarrow0$, the gain above threshold satisfies
\[
      F_h(\tau+u)-1\asymp
         \begin{cases}
           u^{1/(\alpha-1)},&1<\alpha<2,\\
           u/\log(1/u),&\alpha=2 .
         \end{cases}
\]
\end{proposition}
\begin{proof}
Write $q_j$ for the Fibonacci numbers with $q_1=q_2=1$. The algebraic norm of $p-l\theta$ is $(p-l\theta)(p+l(1+\theta))$, a nonzero integer when $l\ne0$. Taking $p$ nearest to $l\theta$ gives $\dist(l\theta,\Z)\gtrsim 1/|l|$. By induction $|q_j\theta-q_{j-1}|=\theta^j$ for $j\ge2$ and $q_j\asymp\theta^{-j}$. Hence $\lambda_l\gtrsim l^{-2}$ with comparable values along the $q_j$.

Translate the arc to contain zero. Take a nonzero smooth nonnegative bump $\phi$ on a sufficiently small neighbourhood of zero so that $\psi=\phi*\phi(-\cdot)$ is supported inside the arc. Both $\psi$ and all its Fourier coefficients are nonnegative. Put
\[
 f_\alpha(x)=\psi(x)\left(1+\sum_{j\ge j_0}q_j^{-\alpha}\cos(2\pi q_j x)\right),
        \qquad \sum_{j\ge j_0}q_j^{-\alpha}<1 .
\]
The $H^s$ norms of the terms are summable for $s<\alpha$ by the Fourier shift and rapid decay of $\widehat\psi$. The same decay and positivity give
\[
      |\widehat h(l)|\lesssim |l|^{-\alpha}\ (l\ne0),\qquad
      |\widehat h(q_j)|\gtrsim q_j^{-\alpha}\ (j\ge j_0).
\]
For the upper bound split the shifts at $q_j=|l|/2$. Smaller shifts give rapid decay and larger ones have total weight $O(|l|^{-\alpha})$. For the lower bound keep the term with $\widehat\psi(0)>0$. Translating back preserves the moduli. The domain assertion follows from $\lambda_l^{-2t}\lesssim |l|^{4t}$ and divergence along $q_j$ when $2t\ge\alpha$.

For $N\ge2$ consider
\[
    \frac{M_1-J(1/N)}{1/N}=
                  \sum_{l\ne0}\frac{|\widehat h(l)|^2}
                                     {\lambda_l(\lambda_l+1/N)}.
\]
On $M\le l<2M$ the points $l\theta$ modulo one are separated from zero and one another by $c/M$. Ordering by distance from zero gives $\sum_{M\le l<2M}\lambda_l^{-j}\lesssim M^{2j}$ for $j=1,2$ since the $k$th distance is at least $c'k/M$. Thus a dyadic block contributes at most $CM^{4-2\alpha}$ for $M\le\sqrt N$ and $CN M^{2-2\alpha}$ otherwise. Summation gives $O(\Psi_\alpha(N))$ for $1<\alpha\le2$. The terms with $q_j\le\sqrt N$ give the matching lower bound by summing $q_j^{4-2\alpha}$.

The weights for $\norm{v_{1/n}}_2^2$ and for half the left side of \eqref{eq:bias} are, respectively,
\[
    (\lambda+1/n)^{-2},\qquad
          \frac{(1-\lambda)(1-(1-\lambda)^n)}{\lambda^2}.
\]
Both are at most a constant times $1/(\lambda(\lambda+1/n))$ and are comparable to $\lambda^{-2}$ at all sufficiently large $q_j\le\sqrt n$. This proves \eqref{eq:circle}. Finally, if $s=F_h(\tau+u)-1$, then $J(s)=1/(\tau+u)$ so $u\asymp M_1-J(s)\asymp s\Psi_\alpha(1/s)$. Inverting gives the stated rates.
\end{proof}

Thus $H^1$ suffices for positivity and $H^2$ for attainment on this circle, by the eigenvalue lower bound. Neither exponent can be lowered even on local positive observations, by taking $\alpha=1$ and $\alpha=2$. This supplies no gapless dense pair in $\SU$.

\section{Three-time correlations and arithmetic tensor geometry}\label{sec:tensor}

A family of local observations carries more information than the optimal gain in a single direction. We first compute the limiting three-time correlations, then select many centres at once. The number of simultaneous directions and the cost of the resulting tensor will be quantified separately.

\subsection{A tensor from strictly positive time lags}
For the tent $f=f_r$ and distinct centres $g_1,\ldots,g_d\in G$, set
\[
 f_i=L_{g_i}f,\qquad b=\int f\,dm,\qquad H_i=f_i-b,\qquad
 b_3=\int f^3\,dm,\qquad Q=D^{-1}-I .
\]
Here $H_i$ is centred without renormalization and $\Dom Q=\Ran D\subset\HH$. By polar integration $b\asymp r^{3/2}$ and $b_3\asymp r^{-3/2}$. Let $p_n^\Gamma(g)=\Pr(Z_n=g)$, $U_+(g)=\sum_{n\ge1}p_n^\Gamma(g)$ and $\lambda=U_+(e)>0$. Both $p_n^\Gamma$ and $U_+$ are extended by zero off $\Gamma$. Positivity of the lazy convolution on $\ell^2(\Gamma)$ gives $p_n^\Gamma(g)\le p_n^\Gamma(e)$ by Cauchy--Schwarz. These sums converge by \eqref{eq:env} and \eqref{eq:exact}. Define the real tensor
\begin{equation}\label{eq:tensor}
 \mathcal T_{ijk}(r)=\frac{1}{\lambda^2 b_3}
      \sum_{s,t\ge1}\E[H_i(X_0)H_j(X_s)H_k(X_{s+t})].
\end{equation}
All three times are distinct. The order of the three slots is part of the definition. For related moment formulas for additive functionals of Markov processes see Fitzsimmons and Pitman \cite{Kac}. For a related three-view factorization obtained by conditioning on the middle state in a finite hidden Markov model, see Anandkumar et al.\ \cite[Section~3.3.3]{Anand}.

\begin{lemma}\label{lem:tensor}
The sum in \eqref{eq:tensor} converges absolutely and equals $\ip{QH_i}{H_j QH_k}/(\lambda^2b_3)$ after normalization. For fixed centres,
\begin{equation}\label{eq:tlimit}
  \lim_{r\downarrow0}\mathcal T_{ijk}(r)
       =\lambda^{-2}U_+(g_jg_i^{-1})\,U_+(g_jg_k^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
Since $H_i\in H^1\cap\HH$, we have $M_4(H_i)<\infty$ by Proposition~\ref{prop:compact}, using the same homogeneous quadratic form for unnormalized inputs. Hence $\sum_{n\ge1}n^3\norm{P^n H_i}_2^2<\infty$ by \eqref{eq:moments}, and Cauchy--Schwarz gives $\sum_{n\ge1}\norm{P^n H_i}_2<\infty$. The sum of the vectors is $QH_i$, by telescoping after applying $D$. Reversibility and the Markov property give each expectation as $\ip{P^sH_i}{H_jP^tH_k}$. The bound by $\norm{H_j}_\infty\norm{P^sH_i}_2\norm{P^tH_k}_2$ proves the assertion about the sum.

Let $Y_i=\sum_{s=1}^N P^sH_i$ and $U_{+,N}=\sum_{s=1}^N p_s^\Gamma(\cdot)$. The norms of $Y_i$ and $QH_i$ are uniformly bounded as $r\downarrow0$, by \eqref{eq:E} with $j=2$ and $K=C_{\rm loc}/r$, and \eqref{eq:relative}. Indeed a translated radial tent is also a right translate, so the diagonal moments are independent of $i$. The same bounds hold for $M_4(H_i)$. A useful tail estimate is
\begin{equation}\label{eq:qtt}
 \norm{QH_i-Y_i}_2^2
  =\int z^{2N+2}(1-z)^{-2}\,d\mu_{H_i}(z)
  \le \ip{P^NH_i}{H_i}^{1/2}\, M_4(H_i)^{1/2}.
\end{equation}
This uses $z^{2N+2}\le z^{N/2}$ and Cauchy--Schwarz. Also $\norm{H_j}_\infty/b_3\le C$. Thus replacing both outer factors by $Y_i,Y_k$ costs at most $C\max_i\ip{P^NH_i}{H_i}^{1/4}$ in each normalized entry.

For fixed $N$ and sufficiently small $r$, two balls centred at $wg_i$ and $g_j$, for $w$ in the first $N$ steps, are disjoint unless their centres coincide. On the support of $f_j$ we then have $Y_i=u f_j-Nb$ with $u=U_{+,N}(g_jg_i^{-1})$. Writing $v=U_{+,N}(g_jg_k^{-1})$ gives
\begin{equation}\label{eq:entry}
 \ip{Y_i}{H_jY_k}=uv b_3-Nb(u+v)+N^2b^3-b\ip{Y_i}{Y_k}.
\end{equation}
The last three terms divided by $b_3$ are $O(N^2r^3)$ for $N\ge1$. Send $r$ to zero first. The upper limit of the replacement error is at most $C(p_N^\Gamma)^{1/4}$ by \eqref{eq:exact}. Sending $N$ to infinity proves \eqref{eq:tlimit}.
\end{proof}

\subsection{Selecting an exponentially large family}
Put $\mathcal D_d=\sum_{i=1}^d e_i^{\otimes3}$ in the standard bases. Since $U_+$ is a uniform limit of finitely supported functions, it vanishes at infinity on the discrete group. For $d=2^m$ inductively choose $d$ centres such that $U_+(g_jg_i^{-1})/\lambda\le e^{-2m}$ when $i\ne j$. Each step excludes only a finite subset of the infinite group. By \eqref{eq:tlimit} choose a common $r_m<1/m$ so that the approximation error in every entry is at most $e^{-2m}$. Since $\norm{\mathcal D_d}_F=\sqrt d$ and the tensor has $d^3$ entries,
\begin{equation}\label{eq:frob}
       \frac{\norm{\mathcal T(r_m)-\mathcal D_d}_F}{\sqrt d}
                                      \le 2d e^{-2m}\longrightarrow0 .
\end{equation}

Under $\Sep(a)$ one can specify the centres and radii. Let $u_i$ run over all positive words of length $m$ in $A,B$ and take $g_i=u_i u_i$. Distinct such words have common suffix of length at most $m-1$, so $|g_jg_i^{-1}|\ge2m+2$ if $i\ne j$. Choose
\[
             N=128m,\qquad r_m=\exp(-C_*(132m)^a)
\]
with $C_*$ larger than the separation constant by at least one. Any nonidentity $g_j^{-1}wg_i$ in the first $N$ steps has length at most $132m$, so the disjointness used in \eqref{eq:entry} holds. Here $\lambda=2$ and $U_+(g)=3\cdot3^{-|g|}$ for $g\ne e$ by \eqref{eq:tree}. The error from truncating this kernel is $O(q^N)$, and $\ip{P^NH_i}{H_i}\le q^N$ by disjointness. We obtain
\begin{equation}\label{eq:tensor-rate}
 \frac{\norm{\mathcal T(r_m)-\mathcal D_d}_F}{\sqrt d}
        \le C d\big(9^{-m}+q^{N/4}+N^2r_m^3\big)\le C'e^{-c m},
\end{equation}
since $2q^{32}<1$.

\begin{corollary}[A subspace of near-constant thresholds]\label{cor:span}
Under the explicit construction with $\Sep(a)$, the span $E_m$ of the $H_i$ has dimension $2^m$ for large $m$. Every unit $h\in E_m$ satisfies, uniformly,
\[
             |\tau(h)-1/3|+|\omega(h)-3/5|\le Ce^{-cm}.
\]
\end{corollary}
\begin{proof}
As $M_{2j}(H_i)<\infty$ for $j=1,2$, we have $D^{-j}H_i\in L^2$. Set $B_j=(\ip{D^{-j}H_i}{H_k})_{ik}$ for $j=0,1,2$. By disjointness $B_0=I-b^2\one\one^*$, with $\one$ the vector of ones. For $n\le N$ the exact cross coefficient is $p_n(|g_kg_i^{-1}|)-b^2$. The positive tail form $\sum_{n>N}c_j(n)P^n$ has diagonal entries on these vectors bounded by
\[
 C_j\int z^{N/2}(1-z)^{-j}d\mu_{H_i}(z)
           \le C_j q^{N/2}M_{2j}(H_i)^{1/2}\qquad(j=1,2)
\]
by \eqref{eq:binom}. The same bound holds for absolute cross entries by Cauchy--Schwarz. On the tree the tails are $O((N+1)q^N)$, and by \eqref{eq:tree} the off-diagonal kernels are $O((m+1)9^{-m})$. The centering error is $O((N+1)^2 b^2)$. Multiplication of the maximal entry error by $d$ bounds the operator norm. Thus $B_0,B_1,B_2$ differ from $I,3I,15I$ by $O(e^{-cm})$ in operator norm. In particular $B_0$ is invertible. For $h=\sum_i z_i H_i\ne0$, the normalized moments are $z^*B_jz/(z^*B_0z)$. Use \eqref{eq:edge}--\eqref{eq:overlap}.
\end{proof}

\subsection{Word centres near the volume bound}

One can also choose many centres with controlled radius and length without any word separation. This construction compares different directions in the same subspace at the same radius. Let $t_r=\mathcal T_{111}(r)$. This is independent of the centre by right translation, and $t_r\to1$ by \eqref{eq:tlimit} applied at $e$.

We use the upper barrier argument of Batson, Spielman and Srivastava \cite[Lemma~3.3]{BSS}, with a weighted trace as in the restricted invertibility method of Spielman and Srivastava \cite{SS} and in Youssef's weighted upper barrier \cite[Section~4]{Yous}. We give the selection step since we need to impose extra conditions on the centres.

\begin{lemma}\label{lem:select}
Let $v=v(g)$ be a Hilbert space valued function on a finite probability space, and $C=\E vv^*$. At each of $n$ successive choices one may exclude any set of probability at most $1/2$ depending on previous choices. There is a permitted sequence satisfying
\[
           \left\|\sum_{i=1}^n v_i v_i^*\right\|
                      \le 8\tr C+8n\norm C .
\]
\end{lemma}
\begin{proof}
Work on the span of the support and assume $C\ne0$. Let $A$ be the sum so far. Start with $A=0$, $b=8\tr C$, and maintain $A<bI$ and $\Phi_b=\tr(C(bI-A)^{-1})\le1/8$. Write $b'=b+8\norm C$, $R=(b'I-A)^{-1}$ and $D_*=\Phi_b-\Phi_{b'}$. With $A$ fixed, the resolvent identity gives $D_*\ge8\norm C\tr(CR^2)>0$. Thus
\[
 \E\left(v^*Rv+\frac{v^*RCRv}{D_*}\right)
   =\Phi_{b'}+\frac{\tr(RCRC)}{D_*}\le\frac14 .
\]
Here $RCR\le\norm C R^2$. There is an allowed choice with the expression in parentheses strictly less than one. This gives $A+vv^*<b'I$ and, by the rank-one inverse formula, the new potential is $\Phi_{b'}+v^*RCRv/(1-v^*Rv)\le\Phi_b$. Iteration proves the assertion.
\end{proof}

\begin{theorem}\label{thm:pack}
For every dense pair there are constants $c_0,C>0$ with the following property. Let $d\ge2$ be an integer and $r$ be sufficiently small with $d r^3<1$. Put
\[
    a_*=d r^3,\quad U=1+\log(1/a_*),\quad
 \Lambda=U/\delta(a_*^{-1/3}),\quad
 B_j^*=a_*(\Lambda^j+\delta(1/r)^{-j}).
\]
If $a_*\le c_0$, there are $d$ centres given by words of length at most $C(1+L)/\delta(1/r)$ with pairwise disjoint $r$-balls. The corresponding observations satisfy
\begin{equation}\label{eq:packing}
 \frac{\norm{\mathcal T(r)-t_r\mathcal D_d}_F}{\sqrt d}
 \le\max_k\bigg(\sum_{(i,l)\ne(k,k)}|\mathcal T_{ikl}|^2\bigg)^{1/2}
 \le Ca_*\Lambda.
\end{equation}
Their centred span $E$ has dimension $d$. For every fixed positive integer $j$ the same choice satisfies
\begin{equation}\label{eq:spanrate}
 \sup_{h\in E,\ \norm h=1}
   \sum_{n\ge0}c_j(n)|a_n(h)-a_n(h_{f_r})|\le C_j B_j^* .
\end{equation}
\end{theorem}
\begin{proof}
Let $\delta_*=\delta(1/r)$ and $N=2\lceil A_0(1+L)/\delta_*\rceil$ with $A_0$ sufficiently large. Thus $N\asymp t_\mu(r)$ for the lazy measure in \eqref{eq:defP}, by \eqref{eq:mixlower}, and $N\le C(1+L)^2$. Choose centres from the law of $Z_N$. Write $p_n^{\rm loc}=\sup_x\PP\{d(Z_n,x)\le 2r\}$. Then
\begin{equation}\label{eq:uniformball}
    p_n^{\rm loc}\le Cr^3\quad(n\ge N/2),\qquad
    p_n^{\rm loc}\le Ce^{-c\sqrt n}\quad(0\le n\le N).
\end{equation}
The first bound follows by coupling to Haar as in \pfref{thm:transport}. For the second, \eqref{eq:char} holds also at arbitrary centres since the absolute trace of a unitary times $\E\rho_l(Z_n)$ is at most the trace of the latter positive matrix. Use the first choice of degree following \eqref{eq:char} and $\sqrt N=O(L)$. Put $R_i=QH_i-Y_i$, using this $N$. We have
\begin{equation}\label{eq:packtail}
 \sum_{n\ge N}c_j(n)\ip{P^nH_i}{H_i}
        \le C_jr^3\delta_*^{-j},\qquad \norm{R_i}_2\le C r^3 .
\end{equation}
For the first estimate repeat the split in \eqref{eq:binom} at degree $r^{-3}$, using $a_{N/2}(h_{f_r})\le Cr^3$ from \eqref{eq:uniformball}, $\delta(r^{-3})\gtrsim\delta_*$ and \eqref{eq:sobtail}. For the second split $R_i=P^{N+1}D^{-1}H_i$ at degree $r^{-5}$. Below this degree the norm is bounded by $C\delta_*^{-1}e^{-cN\delta_*}\le C'r^3$ upon increasing $A_0$. Above it, \eqref{eq:sobtail} gives $Cr^4(1+L)$.

\lead{Controlling all the tails}
Take $T=\min(N,\lceil A_1\Lambda\rceil)$ with $A_1$ sufficiently large. When $T<N$ we may assume $r\le a_*^{4/3}$. Indeed otherwise $1+L\le C U$, and $\delta_*\ge c\delta(a_*^{-1/3})$ by \eqref{eq:relative} after reducing $c_0$, so $T=N$ for large $A_1$. By \eqref{eq:mixupper} at radius $a_*^{4/3}$ and the same cutoff comparison, $p_n^{\rm loc}\le C a_*^4$ on $T\le n\le N$ when $T<N$. Taking a geometric mean with \eqref{eq:uniformball} gives
\begin{equation}\label{eq:middle}
        (p_n^{\rm loc})^{1/2}\le C a_* e^{-c\sqrt n}
                              \qquad(T\le n\le N,\ T<N).
\end{equation}
Define the positive spectral multiplier $J_j$ and vectors $v_j(g)$ by
\[
 J_j(z)^2=\sum_{n\ge T}c_j(n)z^n,\qquad
 H_g=L_g f-b,\qquad v_j(g)=J_j(P)H_g,\quad g\sim Z_N .
\]
There are constants $D_j>0$ such that
\begin{equation}\label{eq:covtail}
 \E\norm{v_j(g)}_2^2\le D_j B_j^*,\qquad
 \norm{\E v_j(g)v_j(g)^*}\le D_j B_j^*/d .
\end{equation}
Indeed the part $T\le n<N$ of the first estimate is at most $C_j a_*$ by \eqref{eq:middle}. The rest is bounded by \eqref{eq:packtail}.

For the second estimate, for any $u\in\HH$,
\[
  \E|\ip{u}{H_g}|^2\le \E\int_{B_r(g)}|u|^2\,dm\le Cr^3\norm u^2
\]
by \eqref{eq:uniformball}. Up to degree $r^{-3}$, $J_j(P)$ has squared norm at most $\delta(r^{-3})^{-j}\le C_j\delta(1/r)^{-j}$. Above that cutoff, \eqref{eq:sobtail} and $\norm{\nabla f}_2=O(1/r)$ bound the squared norm of the high-frequency part of each $v_j(g)$ by $C_jr^4(1+L)^j\le C_j' r^3$. Applying $|x+y|^2\le2(|x|^2+|y|^2)$ proves \eqref{eq:covtail}.

Use Lemma~\ref{lem:select} with $n=2d$ and
\[
              v(g)=\bigoplus_{j\ge1}
                   \frac{v_j(g)}{\sqrt{2^j D_j B_j^*}} .
\]
The first bound in \eqref{eq:covtail} gives trace at most one. For a test vector $(u_j)$,
\[
  \left(\E\left|\ip{v(g)}{(u_j)}\right|^2\right)^{1/2}
   \le d^{-1/2}\sum_j 2^{-j/2}\norm{u_j}
   \le d^{-1/2}\left(\sum_j\norm{u_j}^2\right)^{1/2}.
\]
Thus the second moment has operator norm at most $1/d$. Only finitely many $g$ occur. Even after the exclusions below and discarding any of the chosen centres, the remaining Gram matrices satisfy
\begin{equation}\label{eq:gramtails}
 \left\|\big(\ip{v_j(g_i)}{v_j(g_k)}\big)_{ik}\right\|
             \le 24\cdot 2^j D_j B_j^*.
\end{equation}
This follows by compressing the positive sum to one summand of the Hilbert space and using $\norm{VV^*}=\norm{V^*V}$.

\lead{Pairwise interactions}
With $w_s$ an independent walk of length $s$, set
\[
 K_{ik}(a)=\sum_{s=0}^{a}\PP_{w_s}\{d(w_sg_i,g_k)\le2r\},
 \qquad
 S_{ik}=\frac{K_{ik}(T)}{T+1}.
\]
The kernels $K_{ik}(a)$ are symmetric. When either centre is fixed and the other sampled with law $Z_N$, we have $\E(S_{ik}+S_{ki})\le Cr^3$ by \eqref{eq:uniformball}, conditionally on each walk.

At step $i$ exclude choices with $\sum_{k<i}(S_{ik}+S_{ki})>2C(i-1)r^3$. Their probability is at most $1/2$. Apply the lemma and keep the $d$ centres with smallest full row sums. As the sum over all ordered pairs $i\ne k$ is $O(d^2r^3)$, in the retained array
\begin{equation}\label{eq:packingrow}
                        \max_i\sum_{k\ne i} S_{ik}\le C'a_* .
\end{equation}
It follows that $\sum_{i\ne k}K_{ki}(T)\le C a_*\Lambda$ for every $k$. Since $\Lambda\lesssim U^2$, taking $c_0$ small enough makes this bound less than one. The term $s=0$ forces disjointness. Each centre uses at most $N$ letters.

\lead{From the estimates to the observations}
Fix the middle index $k$ and put $z_i=\norm{\one_{B_r(g_k)} QH_i}_2$. We have $z_k\le C$. Through time $T$, the local norm of the sum of uncentred translates for $i\ne k$ is at most $K_{ki}(T)$, since each translated tent contributes at most one, and only upon an intersection. Summing even in $\ell^1$ costs at most $Ca_*\Lambda$.

For $T<s\le N$, $P^sf_i\le C r^{-3/2}p_s^{\rm loc}$, while disjointness implies $\sum_iP^sf_i\le C r^{-3/2}$ by positivity. Thus $\sum_i(P^sf_i)^2\le C r^{-3}p_s^{\rm loc}$. Integrate on $B_r(g_k)$ and use the triangle inequality in the direct sum of local $L^2$ spaces. The resulting bound is
\[
  \bigg(\sum_i\bigg\|\one_{B_r(g_k)}
              \sum_{T<s\le N}P^sf_i\bigg\|_2^2\bigg)^{1/2}
      \le C\sum_{T<s\le N}\sqrt{p_s^{\rm loc}}\le C'a_*
\]
by \eqref{eq:middle} and the same middle bound at $N$ when $T<N$. For centering and the remainder in \eqref{eq:packtail} the combined cost is at most $C\sqrt d(N+1)r^3$. This is $O(a_*\Lambda)$, since \eqref{eq:relative} gives
\[
 \frac N{\sqrt d}\lesssim
 \frac{(1+L)^2}{\sqrt d\, U\delta(a_*^{-1/3})}\lesssim \Lambda ,
             \qquad 3L=U-1+\log d.
\]
Hence $(\sum_{i\ne k}z_i^2)^{1/2}\le Ca_*\Lambda$.
Since $\norm{f_k}_\infty/b_3\le C$ and $b/b_3\le Cr^3$, we get $|\mathcal T_{ikl}|\le C(z_i z_l+r^3)$. The Frobenius norm on this slice away from $(k,k)$ is at most
\[
 C\left(2 z_k\left(\sum_{i\ne k} z_i^2\right)^{1/2}
                      +\sum_{i\ne k} z_i^2+d r^3\right)\le C'a_*\Lambda.
\]
This proves \eqref{eq:packing}. For \eqref{eq:spanrate} put $C_n=(\ip{P^nH_i}{H_k})_{ik}$ and $a_n^*=a_n(h_{f_r})$. Then $C_0=I-b^2\one\one^*\ge I/2$ after decreasing $c_0$, so the vectors are independent. The matrices $C_n-a_n^*C_0$ have zero diagonal. For $n<T$ the sum of the absolute values in a fixed row, summed over $n$ with weights $c_j(n)$, is at most
\[
 C_j(T+1)^{j-1}\left(\sum_{k\ne i}K_{ik}(T)+d(T+1)b^2\right)
                      \le C'_j a_* \Lambda^j.
\]
Indeed $0\le a_n^*\le1$ and the uncentred overlap is bounded by the probability of intersection. For $h=\sum_i y_i H_i$ of norm one we have $\sum_i|y_i|^2\le2$. Apply $2|y_i y_k|\le|y_i|^2+|y_k|^2$ to the symmetric array of the summed absolute errors. For $n\ge T$ both autocorrelations are nonnegative. Their weighted sums are bounded by \eqref{eq:gramtails} applied to $y$ and to a normalized coordinate vector. This gives \eqref{eq:spanrate}.
\end{proof}

\subsection{How many simultaneous directions are possible?}

\begin{theorem}\label{thm:many}
Fix a dense pair and let $r\downarrow0$, with integers $d=d(r)\ge2$. The following statements hold.
\begin{enumerate}
\item
There exist $d$ centres such that $\norm{\mathcal T-\mathcal D_d}_F/\sqrt d\to0$ if and only if $d r^3\to0$. Necessity allows overlapping balls.
\item
Consider only centres with pairwise disjoint $r$-balls. For each fixed $j\ge1$ we have
\begin{equation}\label{eq:many}
       \text{some choice has }\sup_{h\in E,\ \norm h=1}M_j(h)\longrightarrow G_j^\Gamma
 \quad\Longleftrightarrow\quad
                    d r^3\,\delta(1/r)^{-j}\longrightarrow0
\end{equation}
and the condition on the right suffices to choose centres giving uniform convergence on the whole unit sphere, even in the weighted autocorrelation distance to $p_n^\Gamma$. Convergence of the supremum alone for any such choice implies the condition.
\item
For $a_*=dr^3\le c_0$ the infimum over these disjoint configurations satisfies
\begin{equation}\label{eq:minimax}
    \inf_{(g_i)}\ \sup_{h\in E,\ \norm h=1}M_j(h)
                       \asymp 1+d r^3\,\delta(1/r)^{-j}.
\end{equation}
\end{enumerate}
In all sufficiency statements one can use the same centres from \pfref{thm:pack}. All necessary bounds allow arbitrary centres in $G$.
\end{theorem}
\begin{proof}
Sufficiency and the upper bound follow from \eqref{eq:packing}, \eqref{eq:spanrate} and \eqref{eq:l1}, since $a_*U^{2j}\to0$ when $a_*\to0$. We prove necessity in two steps.

\lead{Volume obstruction}
Suppose $dr^3\ge\beta>0$ along a subsequence. Write $v=m(B_{r/8})$. Choose a fixed integer $M$ so large that $Mdv\ge2$ and choose $M$ distinct fixed elements $w_a\in\Gamma$. Put $J(x)=\sum_{a,i}\one_{B_{r/8}(w_a g_i)}(x)$. Then
\[
             \int J(J-1)\,dm\ge Mdv(Mdv-1)\ge Mdv .
\]
For small $r$ terms with the same $i$ and different $a$ are disjoint. Each intersection has volume at most $v$, so at least $Md$ ordered pairs of distinct terms intersect. For some $a,b'$ at least $d/M$ distinct ordered pairs $i\ne k$ satisfy $d(wg_i,g_k)\le r/4$ with $w=w_{b'}^{-1}w_a$. All possible $w$ come from a fixed finite set. Each has a positive time $s_w$ with $p_{s_w}^\Gamma(w)\ge p_*>0$, using a lazy step for $e$.

Put $A_i=Y_i+Nb=\sum_{s=1}^NP^sf_i$ with $N$ as above. Then $A_i\ge p_*L_w f_i$ and $A_k\ge f_k/2$. On $B_{r/4}(g_k)$ both $L_w f_i$ and $f_k$ are at least $c r^{-3/2}$. Thus $\int A_i f_k A_k\,dm\ge c p_* b_3$. Replacing $A_i,f_k,A_k$ by $Y_i,H_k,Y_k$ costs $O(N^2r^3)$ after division by $b_3$, by $\norm{A_i}_2,\norm{A_k}_2\le N$ and $b/b_3=O(r^3)$. By \eqref{eq:packtail} the subsequent replacement of the outer factors by $QH_i,QH_k$ costs $O(r^3)$. Consequently $\mathcal T_{ikk}\ge c_\beta>0$ on at least $d/M$ off-diagonal entries. This proves necessity in (1).

For disjoint balls the same pairs satisfy $\ip{P^{s_w}f_i}{f_k}\ge c p_*$. In the quadratic form on $H_i+H_k$ keep just the first $T_0$ terms, where $T_0>\max s_w$ is fixed. Each diagonal uncentred term is at least $p_n^\Gamma$ and the cross terms are nonnegative before centering. As $\norm{H_i+H_k}^2=2-4b^2$, the normalized moment is at least
\[
             \sum_{n<T_0} c_j(n)p_n^\Gamma+c p_*-O_{T_0,j}(b^2).
\]
Take $T_0$ large enough to leave a tail below $cp_*/2$. Convergence of the supremum therefore requires $a_*\to0$.

\lead{Testing a slow eigenspace}
Put $\delta_*=\delta(1/r)$ and let $\Pi$ project onto the full $\delta_*$-eigenspace of $D$ in one degree $m_0\le 1/r$ attaining the minimum. Its rank is denoted by $l$. Right translations preserve this space, so for any orthonormal basis $(\psi_u)$ of it, $\sum_u|\psi_u(x)|^2=l$ everywhere by invariance and integration. Convolution by the central tent on that degree has multiplier
\[
       \kappa=\int f(x)\frac{\chi_{m_0}(x)}{m_0+1}\,dm(x)
                        \ge c b\ge c' r^{3/2},
\]
by the sine formula on $B_r$. Hence $|\ip{H_i}{\psi_u}|=\kappa|\psi_u(g_i)|$. For $Vy=\sum_i y_i H_i$ this gives
\begin{equation}\label{eq:ranktest}
       \norm{V^*\Pi V}\ge\tr(V^*\Pi V)/l=d\kappa^2\ge c a_*.
\end{equation}
As $V^*V=I-b^2\one\one^*\le I$, testing $D^{-j}\ge\delta_*^{-j}\Pi$ proves the lower bound in \eqref{eq:minimax} together with $M_j\ge1$ on unit vectors.

We prove a stronger converse on the same configuration. Assume $a_*\le c_0$, put $a_n^*=a_n(h_{f_r})$, $m_j=M_j(h_{f_r})$, and let $\mathscr R_j$ denote the left side of \eqref{eq:spanrate}. Define
\[
        \Delta_j^+=\sup_{y\ge0,\ y\ne0}
               M_j(Vy/\norm{Vy})-m_j\ge0 .
\]
The sign constraint is on the coefficients before centering. We claim, for every disjoint family,
\begin{equation}\label{eq:positivebasis}
      \mathscr R_j+a_*\delta_*^{-j}
            \le C_j(\Delta_j^++a_*\Lambda^j).
\end{equation}
Use $T,N$ in the proof of \pfref{thm:pack}. None of the single-tent bounds depends on the selection. In particular
\[
 R_T^*=\sum_{n\ge T}c_j(n)a_n^*
      \le C_j(a_*+r^3\delta_*^{-j})\le C'_j a_*\Lambda^j .
\]
Here \eqref{eq:middle} and \eqref{eq:packtail} give the first bound. For the second use $\delta_*^{-1}\lesssim(1+L)/(U\delta(a_*^{-1/3}))$ and $(1+\log d)^j\le C_jd$. Write
\[
 \begin{split}
 F_n&=(\ip{P^n f_i}{f_k})_{ik},\qquad \alpha_n=(1-b^2)a_n^*+b^2,\\
 B&=\sum_{n<T}c_j(n)(F_n-\alpha_n I),\qquad
 W=\sum_{n\ge T}c_j(n)V^*P^nV .
 \end{split}
\]
The matrix $B$ is symmetric and entrywise nonnegative with zero diagonal, and $W\ge0$. For $y\ge0$, add back $b^2\one\one^*$ for each early term. Using $V^*V\le I$ and $\alpha_n\ge a_n^*$ yields
\[
 y^{\mathsf T}(B+W)y\le\xi\norm y^2,\qquad
 \xi=\Delta_j^++R_T^*+C_j a_*(1+T)^j .
\]
For any real $y$ take coordinatewise absolute values for $B$ and split $y=y_+-y_-$ for $W$. Then
\[
 \begin{split}
 |y^{\mathsf T}By|&\le |y|^{\mathsf T}B|y|\le\xi\norm y^2,\\
 y^{\mathsf T}Wy&\le2y_+^{\mathsf T}Wy_++2y_-^{\mathsf T}Wy_-
                                           \le2\xi\norm y^2 .
 \end{split}
\]
Spectral calculus gives $W\ge(\delta_*^{-j}-C_j T^j)_+V^*\Pi V$. With \eqref{eq:ranktest} this proves the required bound on $a_*\delta_*^{-j}$. For the other term use
\[
 V^*P^nV-a_n^*V^*V=F_n-\alpha_n I+
                         (1-a_n^*)b^2(I-\one\one^*).
\]
For $\norm{Vy}=1$, we have $\norm y^2\le2$. Up to $T-1$ the weighted sum of absolute errors is at most $|y|^{\mathsf T}B|y|+C_j a_*(1+T)^j\norm y^2$. The later sum is bounded by $y^{\mathsf T}Wy+R_T^*$. This proves \eqref{eq:positivebasis}. Now $m_j\to G_j^\Gamma$ and the volume argument used only nonnegative combinations. Thus even a limiting upper bound $G_j^\Gamma$ on this cone forces $a_*\to0$, $\Delta_j^+\to0$ and the required convergence on the entire sphere. This proves (2).
\end{proof}

In particular the existence of disjoint families with uniform convergence of the critical thresholds to $1/G_1^\Gamma$ is equivalent to $d r^3/\delta(1/r)\to0$. For simultaneous uniform convergence also of $\omega$ to $(G_1^\Gamma)^2/G_2^\Gamma$ the criterion is $d r^3/\delta(1/r)^2\to0$, by \eqref{eq:edge}--\eqref{eq:overlap}. These conditions refer to all unit vectors of a subspace, whereas \eqref{eq:transition} refers to individual positive inputs with a gradient bound.

\begin{corollary}\label{cor:omegaalone}
In the preceding simultaneous assertion one may require only uniform convergence of $\omega$ to $(G_1^\Gamma)^2/G_2^\Gamma$. This already gives both limits on the same subspaces.
\end{corollary}
\begin{proof}
Set $q_*=G_2^\Gamma/(G_1^\Gamma)^2$ and $\epsilon=\sup_{\norm h=1,h\in E}|1/\omega(h)-q_*|\to0$. Let $x,y$ be the smallest and largest eigenvalues of the form $M_1$ on $E$. If distinct, take corresponding orthogonal unit eigenvectors $u,v$. Apply the parallelogram identity for $M_2$ to $u,v$ and compare with $(u\pm v)/\sqrt2$. Since $M_2(h)=M_1(h)^2/\omega(h)$ on the sphere,
\[
  (q_*-\epsilon)\frac{x^2+y^2}{2}\le
         \frac{M_2(u)+M_2(v)}2
       \le(q_*+\epsilon)\left(\frac{x+y}{2}\right)^2 .
\]
Hence $(q_*-\epsilon)(y-x)^2\le2\epsilon(x+y)^2$, also true if $x=y$. The normalized first observation has first moment $m_1\in[x,y]$ tending to $G_1^\Gamma>0$. Thus $x,y$ tend to this same limit and the second moment follows.
\end{proof}

Take $d=2^m$ and $r=d^{-(1+\epsilon)/3}$ for any fixed $\epsilon>0$. The errors in \eqref{eq:packing} and \eqref{eq:spanrate} are exponentially small in $m$ for each fixed $j$. For any dense pair the unit sphere of this subspace has uniform limits $\tau\to1/G_1^\Gamma$ and $\omega\to(G_1^\Gamma)^2/G_2^\Gamma$ by \eqref{eq:l1}. The rate at which the single tent approaches these limits need not be exponential in this argument. For disjoint balls the volume bound requires $d r^3\le C$. Thus the exponent $1/3$ in the radius can be approached arbitrarily closely. The normalized tensor $\mathcal T/t_r$ has exponentially small relative error from $\mathcal D_d$, while $\mathcal T$ itself has relative error $o(1)$.

\subsection{Word separation from the three-time measurement}

The normalization by the actual return kernel suppressed exact relations. To test freeness as well, use the free normalization $\mathcal T^{\fr}=(\lambda/2)^2\mathcal T$ and write $G_j^{\fr}=\sum_n c_j(n)p_n$. For fixed $a\ge1$ say a nonnegative error has the required rate if it is $O(\exp(-c L^{1/a}))$ for some $c>0$.

\begin{theorem}\label{thm:tensorsep}
For every dense pair and integer function $d=d(r)\ge2$, the following are equivalent as $r\downarrow0$.
\begin{enumerate}
\item
$\Sep(a)$ holds and $dr^3$ has the required rate.
\item
There exist centres for which $\norm{\mathcal T^{\fr}-\mathcal D_d}_F/\sqrt d$ has the required rate.
\item
For some fixed $j\ge1$ there are disjoint $r$-balls for which the positive part of $\sup_{0\ne y\ge0}M_j(Vy/\norm{Vy})-G_j^{\fr}$ has the required rate.
\end{enumerate}
In (1) a single choice of disjoint word centres realizes (2) and the uniform weighted autocorrelation rate on the whole unit sphere for every fixed $j$. Their lengths are $O(t_\mu(r))$.
\end{theorem}
\begin{proof}
A nontrivial relation implies $\lambda>2$ and $G_j^\Gamma>G_j^{\fr}$ for every $j$, by retaining all free returns and one additional path. Thus either (2), by its $d$ diagonal entries and $t_r\to1$, or (3), by a single coordinate, forces freeness. We henceforth work with a free pair.

To control the diagonal choose the $N$ in the proof of \pfref{thm:pack}. At $e$ write
\[
  \sum_{s=1}^N P^s f=\lambda_N f+R^+,\qquad
  \lambda_N=\sum_{s=1}^N p_s,\quad R^+\ge0,\quad X=\ip{R^+}f .
\]
By \eqref{eq:uniformball}, $\norm{R^+}_\infty\le C r^{-3/2}$. The tree tail gives $2-\lambda_N=O(r^3)$ after increasing $A_0$. With $\zeta=r^3(1+L)^4$, the same centering estimates as for \pfref{thm:many} and \eqref{eq:packtail} give
\begin{align*}
 t_r-1&=\frac{2\lambda_N\int f^2R^+\,dm+\int f(R^+)^2\,dm}{4b_3}+O(\zeta),\\
 X&=(1-b^2)(m_1-1)+Nb^2-\lambda_N+O(r^3)=m_1-3+O(\zeta).
\end{align*}
Here $m_1=M_1(h_{f_r})$. Both numerator terms are nonnegative and together bounded by $Cb_3X$. Also $X^2\le b\int f(R^+)^2\,dm$ and $bb_3\asymp1$. Therefore
\begin{equation}\label{eq:tensorone}
          c|m_1-3|^2-C\zeta\le t_r-1\le C|m_1-3|+C\zeta .
\end{equation}

Thus (2) implies the rate for $|m_1-3|$, and \pfref{C} gives $\Sep(a)$. Condition (3) implies $\Sep(a)$ by the single-coordinate test \eqref{eq:near}: a word of length $n<N$ within $\kappa r$ would give an extra $8^{-n}/2$ up to the tree tail and centering loss $O_j(r^3(1+L)^{2j})$. Hence $n\gtrsim L^{1/a}$, as also holds for $n\ge N$. Substitute $r=e^{-K n^a}$ with $K$ large as in \pfref{C}.

It remains to force the rate for $a_*=dr^3$, which already tends to zero by the volume argument of \pfref{thm:many}. If $U=1+\log(1/a_*)\ge c_1 L^{1/a}$ there is nothing to prove. In the complementary range we give a lower bound of order $a_*^{3/2}$ for each of the errors in (2) and (3). Take $c_1>0$ sufficiently small. Put $M=\lceil C_1/a_*\rceil$ with $C_1$ large and $\ell=\lceil\log_3 M\rceil$. Use $M$ distinct reduced words of length $\ell$ in the same counting argument. Distinct group elements of length at most $2\ell$ are separated by more than $r/2$, by $\Sep(a)$ applied through length $4\ell$.

For $i\ne k$ let $n_{ik}$ be the number of ordered pairs of translated balls that intersect for these labels. Then $\sum_{i\ne k}n_{ik}\ge Md$. Whenever $n_{ik}>0$, all the quotients $w=w_{b'}^{-1}w_a$ for that pair coincide, since $d(wg_i,g_k)\le r/4$. If $|w|=2s$, the common prefix has length $\ell-s$ and both remaining suffixes are determined by $w$. Thus
\begin{equation}\label{eq:multi}
         n_{ik}\le C 3^{\ell-s}\le CM3^{-s},
          \qquad U_+(w)\gtrsim 3^{-2s}\gtrsim(n_{ik}/M)^2 .
\end{equation}
This includes $w=e$ since $U_+(e)=2$. Truncation at time $N$ costs $O(q^N)$ on the tree. Both this and $\zeta$ are $o(M^{-2})$ for small $c_1$, using $N\gtrsim1+L$. In the volume argument retain all visits to $w$ through time $N$ on the first leg. It gives $\mathcal T_{ikk}\gtrsim(n_{ik}/M)^2$ for the indicated pairs. Thus
\[
  \frac{\norm{\mathcal T-\mathcal D_d}_F^2}d
       \gtrsim\frac{\sum_{i\ne k}n_{ik}^4}{dM^4}\ge M^{-3}.
\]

For (3) take a row with sum at least $M$ and retain at most $M$ positive integer entries with sum still at least $M$. Set $z_k=(n_{ik}/M)^2$ there and zero elsewhere. Then $\norm z_2\ge M^{-3/2}$. Test $y=(e_i+z/\norm z_2)/\sqrt2$. The disjoint tents give $\norm{\sum y_k f_k}_2=1$. In the uncentred moment through time $N$ the diagonal gives at least the truncated tree sum and the cross terms involving $i$ contribute at least $c\norm z_2$ by \eqref{eq:multi} and the inner-ball overlap. The other cross terms are nonnegative. Subtracting the mean costs $O_j(r^3(M+1)(N+1)^j)=o(M^{-3/2})$, and the weighted tree tail is of smaller order as well. The centred norm is at most one, and later quadratic terms are nonnegative. This proves the claimed lower bounds and hence the volume rate.

Conversely, (1) gives the single-tent rate at each fixed order by \eqref{eq:l1} and \eqref{eq:seperr}. Use \eqref{eq:tensorone} and \pfref{thm:pack}. Since $a_*U^{2j}$ has the same type of decay and $\delta_*^{-1}=O(1+L)$, all the asserted rates follow. The normalization by $t_r$ would remove precisely the diagonal information used in this test.
\end{proof}

\section{Small values in prescribed polynomial families}\label{sec:distance}

We turn to the arithmetic input to \pfref{H}. In the next two sections $d$ denotes the number of real variables, and $P$ denotes a polynomial. Throughout these sections logarithms are natural. For $0\ne P\in\Z[X_1,\ldots,X_d]$ let
\[
        H(P)=\max_\alpha |P_\alpha|,\qquad t(P)=1+\deg P+\log H(P).
\]
For $x\in\R^d$ put $\xi=[1:x]$. A projective point in an evaluation is represented by a unit vector unless otherwise stated. For a nonconstant $P$ let $Z_P$ be the full complex projective zero set of its homogenization at its actual degree. Use
\[
 \Delta([u],[v])=\frac{\norm{u\wedge v}_2}{\norm u_2\norm v_2},\qquad
 M_P=1+\log\frac1{\Delta(\xi,Z_P)} ,
\]
where $\Delta(\xi,Z_P)=\inf_{p\in Z_P}\Delta(\xi,p)$. For constants put $M_P=1$ and at a zero put $M_P=+\infty$.

\begin{theorem}[Distance and value]\label{thm:interp}
Let $d\ge1$. Suppose that for one real point $x$ and some finite $B_x$,
\begin{equation}\label{eq:Bdist}
             M_P\le B_x t(P)^{d+1}\qquad(0\ne P\in\Z[X_1,\ldots,X_d]),
\end{equation}
then for a constant $C_{x,d}$ and all these polynomials,
\begin{equation}\label{eq:interp}
                   -\log|P(x)|\le C_{x,d}\,t(P)\,M_P^{d/(d+1)} .
\end{equation}
\end{theorem}

We prove the theorem in Section~\ref{sec:chow}. First we explain its scope. The global estimate $-\log|P(x)|\le C_x t(P)^{d+1}$ implies \eqref{eq:Bdist} directly. Indeed, take unit representatives $u$ of $\xi$ and $v$ of a nearest zero. A phase makes $\norm{u-v}\le\sqrt2\Delta(\xi,[v])$. Subtracting the two evaluations of the homogenization, monomial by monomial, gives for $m=\deg P\ge1$
\[
 |P(x)|\le \norm{(1,x)}^m\sqrt2\,m\binom{m+d}d H(P)\,\Delta(\xi,Z_P).
\]
Thus $M_P\le 1+C_{x,d}t(P)-\log|P(x)|$. For the reverse implication, first prove \eqref{eq:interp} from \eqref{eq:Bdist} and then substitute \eqref{eq:Bdist} in its right-hand side. This recovers the global estimate.

Mikhailov \cite[Theorem~1]{Mik} proved the global estimate for almost every real point. Amoroso \cite[Theorem~1 and Lemma~2]{Am} studies the passage from small values to nearby zeros at the transcendence scale. The intersection step has direct precedents in Nesterenko \cite[Corollary~3]{Nes} and Mikhailov \cite[Propositions~3,~8 and Lemma~8]{Mik}. In particular the choice of a scale comparable to a $(d+1)$st root of a logarithmic distance already appears in that method. We retain the individual distance throughout the descent. This is useful when the list of polynomials is fixed in advance and has comparatively few members.

\begin{theorem}[A prescribed sequence of families]\label{thm:sparse}
Fix finite sets $\mathcal P_n$ of nonzero integer polynomials in $d$ variables, $n\ge1$, with cardinalities and degrees bounded by $\exp(C_0n)$. For almost every $x\in\R^d$ there is $C_x<\infty$ such that
\begin{equation}\label{eq:sparse}
       -\log|P(x)|\le C_x\,t(P)\,n^{d/(d+1)}
             \qquad(n\ge1,\ P\in\mathcal P_n).
\end{equation}
The full-measure set may depend on the sequence. In particular $t(P)\le C_1n$ gives an exponent $2-1/(d+1)$.
\end{theorem}

\begin{proof}[Proof assuming Theorem~\ref{thm:interp}]
Work on a fixed bounded real cube. For a nonzero polynomial $f$ in one variable of degree at most $N\ge1$ its logarithmic derivative is a sum of at most $N$ reciprocals $(t-z)^{-1}$, with multiplicity. Except at its zeros, $|f'|>K|f|$ thus requires $|t-z|<N/K$ for some complex zero. The exceptional set has length at most $2N^2/K$. An identically zero slice contributes nothing to the strict inequality. Fubini gives a bound $C_{\rm cube}N^2/K$ in any one coordinate.

Take $N=\max(1,\max_{P\in\mathcal P_n}\deg P)$ for each nonempty family. Include every nonzero partial derivative of each member, starting at order zero. There are at most $(N+1)^d$ per polynomial. The measure where at least one of the first derivative tests fails is at most
\[
           C_{\rm cube}\,d\,|\mathcal P_n|(N+1)^d N^2/K .
\]
Set $K=\exp(C_2n)$ with $C_2>(d+3)C_0+1$. The sum of these bounds is finite. Borel--Cantelli and successive differentiation give, for almost every $x$ and all sufficiently large $n$, $|\partial^\alpha P(x)|\le K^{|\alpha|}|P(x)|$ simultaneously for $P\in\mathcal P_n$. Remove also the null set of real zeros of all nonzero integer polynomials. For $z\in\C^d$ the Taylor expansion gives
\[
 |P(x+z)-P(x)|\le |P(x)|\sum_{|\alpha|\ge1}\frac{K^{|\alpha|}|z^\alpha|}{\alpha!}
            = |P(x)|\big(\exp(K\norm z_1)-1\big).
\]
Thus $\norm z_1\le1/(4K)$ excludes a zero. Near $\xi$ the projective affine chart and its inverse are Lipschitz. Indeed, the first coordinate of a nearby unit representative stays bounded away from zero after phase alignment. Dividing by that coordinate gives the inverse estimate. We conclude that $M_P\le C_x'+C_2n$ after absorbing the finitely many exceptional indices.

This argument has used neither global transcendence nor \eqref{eq:interp}. Apply it also to the family of \emph{all} $P$ of type $t(P)\le u$ at index $n=u^{d+1}$ for each positive integer $u$, leaving other families empty. Its size is at most $(2e^u+1)^{\binom{u+d}d}\le e^{C_du^{d+1}}$. Taking $u=\lceil t(P)\rceil$ gives \eqref{eq:Bdist} almost everywhere. Intersect the two full-measure sets, use \eqref{eq:interp} with $M_P\le C_x'+C_2n$ for the original list, and exhaust $\R^d$ by countably many cubes.
\end{proof}

\subsection{Sharpness for unrestricted families}
We record the elementary approximation used twice below. For every fixed $x$ and sufficiently large integer $s$ there is a nonzero $Q\in\Z[X_1,\ldots,X_d]$ with
\begin{equation}\label{eq:pigeon}
       \deg Q\le s,\qquad H(Q)\le e^s,\qquad
       |Q(x)|\le \exp(-c_d s^{d+1}) .
\end{equation}
Indeed choose every coefficient of total degree at most $s$ independently from $0,\ldots,\lfloor e^s\rfloor$. There are at least $\exp(s\binom{s+d}d)$ choices, and the values lie in an interval of length $e^{O_x(s)}$. Two choices give equal values or have distance at most the length divided by the number of choices minus one. Subtract them.

At $n=s^{d+1}$ now list all $P=Q^{s^d}$ with $0\ne Q$ satisfying the first two bounds of \eqref{eq:pigeon}. The list is fixed independently of $x$. Its size is at most $\exp(C_dn)$, and $t(P)\le C_dn$ by submultiplicativity of the coefficient $\ell^1$ norm. For every fixed $x$ and all large $s$ some member satisfies
\[
              |P(x)|\le\exp(-c_d s^{2d+1})
                     =\exp(-c_d n^{\,2-1/(d+1)}).
\]
Fill the remaining indices with $\{1\}$. This proves sharpness in the stated class. The construction uses large powers. It gives no optimality claim for trace polynomials of reduced words.

\section{Arithmetic intersection with a distance bound}\label{sec:chow}

\subsection{Normalization and products}
Assume \eqref{eq:Bdist}. Let $V\subsetneq\PP^d$ be a nonempty reduced projective variety over $\Q$, irreducible over $\Q$, of dimension $k$ and degree $\delta$. Its geometric components over $\C$ are conjugate, with degrees summing to $\delta$. The point $\xi$ lies on no such variety by \eqref{eq:Bdist}. Use the Chow form
\[
                F_V(L_1,\ldots,L_k,H)
\]
with primitive integer coefficients, unique up to sign. It is the product over geometric components with this normalization. Its blocks are coefficients of linear forms, each of degree $\delta$ in the block variables. It vanishes exactly when the $k+1$ hyperplanes meet $V$ simultaneously. For general $\mathbf L=(L_1,\ldots,L_k)$ the section is a set of $\delta$ distinct points with nonzero representatives $p_i$ and
\begin{equation}\label{eq:chow}
                  F_V(\mathbf L,H)=c(\mathbf L)\prod_{i=1}^{\delta}H(p_i).
\end{equation}
These are the standard incidence, multidegree and product properties of Chow forms. See \cite[\S\S1.2.2, 2.1.1]{KPS} and \cite[Propositions~1.32,~1.37, Corollary~1.38 and Remark~1.39(2)]{DKS}. In characteristic zero the general fibre of a finite linear projection is separable. The factors in \eqref{eq:chow} then follow from the incidence condition by varying $H$ and comparing degrees. For $k=0$ the list $\mathbf L$ is empty.

Let $U_\xi$ be the space of complex linear forms vanishing at $\xi$, with the Euclidean coefficient norm. For a multihomogeneous form $F$ let $\norm F_\xi$ be the supremum of its absolute value on independent unit balls of $U_\xi$, one per block. Write
\begin{equation}\label{eq:local}
\begin{aligned}
 S(V)&=\delta+\log H(F_V),& L(V)&=-\log\norm{F_V}_\xi,\\
 M(V)&=1+\log\frac1{\Delta(\xi,V(\C))},&
 D_V&=M(V)^{1/(d+1)} .
\end{aligned}
\end{equation}
The restriction of $F_V$ is nonzero. Project $V$ from $\xi$ to $\PP^{d-1}$. Its image has dimension at most $k$, and $k+1$ general hyperplanes have no common point on it. In particular $L(V)$ is finite and may be negative.

For a product $F=c\prod_i F_i^{m_i}\ne0$ in a bounded number of variables and total degree $D_F$, we use
\begin{align}
 \sum_i m_i\log H(F_i)&\le\log H(F)-\log|c|+C_dD_F,\label{eq:prodH}\\
 -\log\norm F_\xi&\le-\log|c|-\sum_i m_i\log\norm{F_i}_\xi+C_dD_F.\label{eq:prodL}
\end{align}
In \eqref{eq:prodL} assume all restrictions are nonzero and the factors are multihomogeneous. To see the uniformity of the constants, write $\mathfrak m(F)$ for the mean of $\log|F|$ on the unit coordinate torus. It is additive on products. The coefficient sum bounds the maximum there by $H(F)e^{C_dD_F}$. Conversely, in one variable Jensen's formula and the elementary symmetric functions bound every coefficient by $2^{\deg F}\exp(\mathfrak m(F))$. Apply this in each variable in turn, integrating the logarithm in the remaining variables. Identically zero exceptional specializations have measure zero when the selected coefficient polynomial is nonzero. The total loss is at most $(\log2)\sum_l\deg_{X_l}F=O_d(D_F)$. This proves \eqref{eq:prodH}. For \eqref{eq:prodL}, choose an orthonormal basis of $U_\xi$. The supremum on each coordinate polydisc and that on the Euclidean ball differ by at most a fixed dilation to the power of the block degree. The maximum modulus principle and the same mean estimate give \eqref{eq:prodL}. The proof also applies to unrestricted coefficient balls.

In \eqref{eq:chow} choose unit representatives over $\C$ and set $\ell(p)=\log(1/\Delta(\xi,p))$. For $\norm{L_j}\le1$ the preceding estimates give
\begin{align}
 \log |c(\mathbf L)|&\le\log H(F_V)+C_d\delta,\label{eq:c1}\\
 \log |c(\mathbf L)|-\sum_i\ell(p_i)
      &\le-L(V)+C_d\delta\qquad (L_j\in U_\xi).\label{eq:c2}
\end{align}
Indeed the linear form $H\mapsto H(p_i)$ has norm one on the full ball. On $U_\xi$ its norm is the projection length $\Delta(\xi,p_i)$, since its representing vector is $\overline{p_i}$ and $U_\xi$ is orthogonal to the conjugate of a representative of $\xi$. Apply \eqref{eq:prodL} in the last block and use the height bound for the full input ball. The next argument justifies these estimates on special slices as needed.

\subsection{Integral normalization of the intersection product}
Let $Q$ be an integral homogeneous form of degree $q\ge1$ which does not vanish identically on $V$. Since it is rational, it does not vanish identically on any geometric component. On the general section define
\begin{equation}\label{eq:poisson}
                   G(\mathbf L)=c(\mathbf L)^q\prod_i Q(p_i).
\end{equation}

\begin{lemma}\label{lem:integral}
The expression \eqref{eq:poisson} is a nonzero polynomial in $\Z[\mathbf L]$. For $k=0$ it is a nonzero integer. For $k>0$ the rational irreducible components $W$ of $V\cap Z_Q$ have dimension $k-1$ and
\begin{equation}\label{eq:factG}
   G=c_0\prod_W F_W^{m_W},\quad
   c_0\in\Z\setminus\{0\},\quad m_W\ge1,\qquad
   \sum_W m_W\deg W=q\delta .
\end{equation}
\end{lemma}

\begin{proof}
Temporarily use the universal form $\sum_{|\nu|=q}a_\nu X^\nu$, with a variable for every degree-$q$ monomial, including those with zero coefficient in $Q$. Work over $K=\Q(\mathbf L)$ and choose representatives of the generic section in a finite Galois splitting field. If a Galois automorphism sends $p_i$ to $\lambda_i p_{\sigma(i)}$, \eqref{eq:chow} sends $c$ to $c/\prod_i\lambda_i$. Homogeneity shows that \eqref{eq:poisson} is independent of these rescalings and is fixed coefficientwise. Its coefficients in the indeterminates therefore belong to $K$.

For each irreducible element of the unique factorization domain $\Z[\mathbf L]$, take the corresponding discrete absolute value and extend it to the splitting field. Choose a representative of each point with non-Archimedean maximum norm one, allowing a different choice at each place. The Gauss norm of $H(p_i)$ in the $H$-variables equals one. The universal $Q(p_i)$ also has Gauss norm one, since a coordinate of norm one gives a pure power of norm one. Multiplicativity of the Gauss norm follows by reducing normalized factors modulo the maximal ideal and using that their nonzero reductions have nonzero product. Thus
\[
 |c|_v=\norm{F_V(\mathbf L,\cdot)}_{{\rm Gauss},v}\le1,\qquad
 \norm{c^q\prod_i Q(p_i)}_{{\rm Gauss},v}\le1 .
\]
A reduced denominator of any coefficient in $K$ cannot have a prime factor. This checks rational primes and polynomial denominators in the section parameters alike. Hence the coefficients lie in $\Z[\mathbf L]$. Specializing back to the given $Q$ preserves integrality. The generic section misses the proper hypersurface cut, so the resulting polynomial is nonzero. For $k=0$ the conjugate points all avoid $Z_Q$, giving the integer assertion.

For $k>0$ approximate any complex slice by tuples whose joint coordinates are algebraically independent over $\Q$. These are dense since there are only countably many rational polynomial relations. Each substitution embeds $K$ into $\C$, and the embedding extends to the splitting field. Hence both product identities hold for these tuples. For $k=0$ use the fixed algebraic points directly. The approximating forms need not belong to $U_\xi$. By compactness, pass to a subsequence on which the unit point representatives converge. The full-ball version of \eqref{eq:prodL} implies
\[
       |c(\mathbf L)|\le e^{C_d\delta}
                         \sup_{\norm H\le1}|F_V(\mathbf L,H)|.
\]
Thus we may also assume convergence of $c$. If the limiting polynomial in $H$ is identically zero, $c$ tends to zero and the specialized $G$ vanishes. The section must be positive-dimensional, since a finite set or the empty set admits a hyperplane missing it. It therefore meets every positive-degree hypersurface. If the limiting polynomial is nonzero, the section is finite and the limiting linear factors give all its distinct points, possibly with repetitions. Indeed each limiting point is on the section by closedness. Conversely the hyperplane of $H$'s through any point of the section lies in the zero set of the product and must be one of its factors. Formula \eqref{eq:poisson} follows by continuity, and \eqref{eq:c1}--\eqref{eq:c2} apply directly to this factorization whenever $G\ne0$.

It follows that the zero set of $G$ is exactly the incidence locus for $V\cap Z_Q$. Zero linear forms simply impose no constraint. The projective hypersurface section theorem gives pure dimension $k-1$ for $k>0$. Over each geometric component the incidence space is a vector bundle, so its projective projection to the parameters has irreducible closed image. Distinct components have distinct incidence hypersurfaces. To see this choose a point on one outside the other and take $k$ general hyperplanes through it, projecting the other component away from the point. Factorization over $\Q$ now gives the product in \eqref{eq:factG}, and primitivity and Gauss's lemma give the integral constant. Scaling any $L_j$ shows that its block degree in $G$ is $q\delta$, which gives the last identity. We do not need a separate identification of the multiplicities with intersection numbers.
\end{proof}

In tensor language the Chow form is multihomogeneous in its blocks, and \eqref{eq:poisson} uses symmetric powers of the same point representatives. The complex restriction and the non-Archimedean normalization govern this same product. This part uses classical arithmetic intersection. The planar tensor inequality in Section~\ref{sec:tensor} enters no step of the distance estimate.

\subsection{Selecting the auxiliary hypersurface}
\begin{lemma}\label{lem:aux}
There are constants $0<\alpha\le1$ and $C$ depending only on $x,d$ such that every $V$ above admits a homogeneous integral $Q$ of degree $q\ge1$, not vanishing identically on $V$, with
\begin{equation}\label{eq:aux}
 q+\log H(Q)\le C D_V,\qquad
 |Q(p)|\le \exp(CD_V-\alpha\ell(p))\quad (p\in V(\C),\ \norm p=1).
\end{equation}
\end{lemma}
\begin{proof}
Choose $0<\eta\le1$ so that $B_x(3\eta)^{d+1}<1$. For large $D_V$, take $s=\lfloor\eta D_V\rfloor$ and let $Q$ be the homogenization of $Q_0$ given by \eqref{eq:pigeon}. The degree is positive since a nonzero integer constant cannot have modulus less than one. By \eqref{eq:Bdist},
\[
       M_{Q_0}\le B_x(1+2s)^{d+1}<D_V^{d+1}=M(V).
\]
Containment $V\subset Z_{Q_0}$ would reverse this strict inequality. For the unit representative of $\xi$ one has $|Q(\xi)|\le e^{-c_d s^{d+1}}$. The monomial difference estimate on the unit ball gives Lipschitz constant $e^{O_d(s)}$. Since $s\ge\eta D_V/2$ and $\ell(p)\le D_V^{d+1}$, phase alignment gives
\[
 |Q(p)|\le e^{-c_d s^{d+1}}+e^{C_ds}\Delta(\xi,p)
                  \le e^{CD_V-\alpha\ell(p)}
\]
for $\alpha=\min(1,c_d(\eta/2)^{d+1})$, increasing $C$ to absorb a factor two. For bounded $D_V$ choose any coordinate form not identically zero on $V$ and increase $C$ once more. This works since $\ell(p)$ is then bounded independently of $V$.
\end{proof}

\subsection{Descent in dimension}
\begin{proposition}\label{prop:desc}
With the normalization in \eqref{eq:local} one has
\begin{equation}\label{eq:desc}
                    L(V)\le C_{x,d}\,S(V)D_V^{k+1}.
\end{equation}
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:aux} and form $G$ as in \eqref{eq:poisson}. On unrestricted unit inputs, \eqref{eq:c1} and \eqref{eq:aux} give $\log|G|\le CD_V S(V)$. Dilating each unit ball to cover its coordinate torus costs at most $O_d(kq\delta)$ in the logarithm. Cauchy's coefficient bound yields $\log H(G)\le C'D_V S(V)$. For $k>0$, \eqref{eq:prodH} and \eqref{eq:factG} give
\begin{equation}\label{eq:heighttransfer}
                        \sum_W m_WS(W)\le C D_V S(V).
\end{equation}

Restrict now to $\norm{L_i}\le1$ in $U_\xi$. For $G(\mathbf L)\ne0$, equations \eqref{eq:aux}, \eqref{eq:c1} and \eqref{eq:c2} give
\begin{align*}
 \log|G(\mathbf L)|
 &\le q\log|c|-\alpha\sum_i\ell(p_i)+C D_V\delta\\
 &=\alpha\left(\log|c|-\sum_i\ell(p_i)\right)
             +(q-\alpha)\log|c|+C D_V\delta\\
 &\le -\alpha L(V)+C' D_V S(V).
\end{align*}
Here $q-\alpha\ge0$. If $k=0$, integrality gives $\log|G|\ge0$, proving the base case. For $k>0$ the product in \eqref{eq:factG} restricts to a nonzero form since every $W$ misses $\xi$. Taking the supremum and applying \eqref{eq:prodL}, with $|c_0|\ge1$, gives
\begin{equation}\label{eq:localtransfer}
                     \alpha L(V)\le\sum_W m_W L(W)+C D_V S(V).
\end{equation}
Since $W\subset V$, $D_W\le D_V$. Applying \eqref{eq:desc} in dimension $k-1$ and then \eqref{eq:heighttransfer} bounds the sum by $C_{k-1}D_V^k\sum_W m_WS(W)\le C_{k-1}C D_V^{k+1} S(V)$. As $D_V\ge1$, this proves the induction. With a common constant $C$ in both transfer inequalities we may take $C_0=C/\alpha$ and $C_k=C(C_{k-1}+1)/\alpha$.
\end{proof}

Related metric B\'ezout inequalities also separate the algebraic distance of a cycle from the distance to its support, for instance \cite[Theorem~2.4 and Corollary~2.5]{Mass}. The direct argument above specifies the chosen integral scalar and does not require changing height normalizations.

\begin{proof}[Proof of Theorem~\ref{thm:interp}]
For nonconstant $P$ let $P^{\rm h}$ be its homogenization and $w$ the vector of signed maximal minors of the $d$ by $(d+1)$ matrix with rows $L_1,\ldots,L_d$. Put $F=P^{\rm h}(w)$. At full rank the common point of the hyperplanes is $[w]$. At smaller rank their intersection has positive dimension and meets the hypersurface. For each irreducible homogeneous factor of $P^{\rm h}$ this identifies the incidence hypersurface, and comparison of block degrees gives multiplicity one for the factor's own Chow form. Multiplying with the original multiplicities and using primitivity expresses $F$ as a nonzero integer times the corresponding product of $F_V$'s.

Expansion of minors gives $\log H(F)\le\log H(P)+C_d\deg P$, using their bounded coefficient sums and the number of monomials of $P$. For unit rows in $U_\xi$, the vector $w$ lies on the line of $\xi$ and has norm at most one by the Gram determinant identity. An orthonormal basis attains one. Hence
\[
                   \norm F_\xi= |P(x)|\,\norm{(1,x)}^{-\deg P}.
\]
The sum of the $S(V)$ with multiplicities is at most $C_dt(P)$ by \eqref{eq:prodH}. Every $V$ has $k=d-1$ and $M(V)\le M_P$. Equations \eqref{eq:prodL} and \eqref{eq:desc} now imply $-\log|P(x)|\le-\log\norm F_\xi\le C_{x,d} t(P) M_P^{d/(d+1)}$. The constant case is immediate.
\end{proof}

\begin{remark}[Derivation from earlier local inequalities]
For comparison, one can also obtain \eqref{eq:interp} from \cite[Propositions~1.2--1.5 and Corollary~3 following Proposition~1.4]{Nes}. Use the notation of that paper over $\Q$ at the real place. For a homogeneous prime ideal $\mathfrak p$ of $V$ put $T(\mathfrak p)=h(\mathfrak p)+\deg\mathfrak p$, $U(\mathfrak p)=-\log|\mathfrak p(\xi)|$. The maximum-norm distance $\rho$ there satisfies $\log(1/\rho)=M(V)+O_d(1)$. Bounded $M(V)$ is covered by Proposition~1.5. For large $M(V)$, the construction in Lemma~\ref{lem:aux} gives $Q\notin\mathfrak p$ with normalized value $\norm Q_\xi\le e^{-a M(V)}$ for some fixed $a>0$, using here the point-value convention of \cite{Nes}. Normalization changes the logarithm by at most $O_{x,d}(D_V)$.

For $U(\mathfrak p)>0$ take $S=U(\mathfrak p)$ and a fixed integer $\eta>4/a$ in that corollary. Both smallness conditions hold, since $-\log\norm Q_\xi\ge2d\deg Q$ and $-\eta\log\norm Q_\xi\ge 2\min(S,\log(1/\rho))$. For $k>0$ the corollary gives an unmixed ideal $J$ of dimension $k-1$ with zero set $V\cap Z_Q$ and bounds
\[
 T(J)\ll_{x,d}D_VT(\mathfrak p),\qquad
 U(\mathfrak p)\le U(J)+O_{x,d}(D_VT(\mathfrak p)).
\]
For $k=0$ only the second inequality is needed, and the corollary gives it with $U(J)$ formally set to zero. For $k>0$, let $\mathfrak p_i$ and $m_i$ denote the component primes and multiplicities of $J$, extending $T,U$ to unmixed ideals by the same definitions. Proposition~1.2 gives
\[
  \sum_i m_i T(\mathfrak p_i)\le T(J)+d^2\deg J,\qquad
  U(J)\le\sum_i m_i U(\mathfrak p_i)+d^3\deg J .
\]
The parameter $D_V$ can only decrease on these components. Induction therefore gives $U(\mathfrak p)\ll_{x,d} D_V^{k+1}T(\mathfrak p)$. For $I=(P^{\rm h})$, Proposition~1.3 gives $T(I)\le(1+d^2)\deg P+\log H(P)$ and $-\log|P(x)|\le U(I)+2d^2\deg P$. Apply Proposition~1.2 once more to obtain \eqref{eq:interp}. Thus the local inequality is a consequence of earlier intersection estimates. It is the selection of the polynomial family in \pfref{thm:sparse} that permits the smaller exponent used below.
\end{remark}

\section{Half-traces and metric word separation}\label{sec:words}

We return to independent Haar elements $A,B$ of $\SU$. Write $R_g$ for conjugation by $g$ on the purely imaginary quaternions, identified with $\R^3$. Thus $R_g\in\SO$. This notation is distinct from the rank-one operator $R_h$ with $h\in\HH$.

\subsection{Coordinates and polynomial complexity}
Put $x=\Ree A$, $y=\Ree B$, $z=\Ree(AB)$. The real part of a Haar quaternion has density $2\sqrt{1-x^2}/\pi$ on $(-1,1)$, independently of its uniform imaginary direction. For independent such directions $u,v$,
\[
       z=xy-\sqrt{1-x^2}\sqrt{1-y^2}\,u\cdot v.
\]
The scalar product is uniform on $[-1,1]$ by the area of spherical zones. Multiplying the marginal densities by the conditional density of $z$ gives the constant density $2/\pi^2$ on the region $|x|,|y|<1$, $(z-xy)^2<(1-x^2)(1-y^2)$.

For any word $w$, its real part is an integer polynomial $F_w(x,y,z)$. Quantitative trace polynomials are studied in detail by Kapovich \cite[Theorems~1.1 and~1.5]{Kap}. We give the elementary bounds in half-trace coordinates. Write a partial product as $a+bA+cB+dBA$. Left multiplication by $A$ and by $B$ sends its coefficient vector respectively to
\begin{align*}
 &\big(-b+(2z-4xy)c-2yd,\ a+2xb+2yc+2zd,\ 2xc+d,\ -c\big),\\
 &\big(-c,\ -d,\ a+2yc,\ b+2yd\big).
\end{align*}
Indeed $A^2=2xA-1$, $B^2=2yB-1$, $AB+BA=2xB+2yA+2z-4xy$ and $ABA=2zA+B-2y$. The inverse letters act by subtracting these two maps from $2xI$ and $2yI$, respectively. Start at $(1,0,0,0)$ and read the letters from the right. Each step adds at most two to the degree and multiplies the sum of the four coefficient $\ell^1$ norms by at most $16$, as seen by summing absolute coefficients in each column. Taking the final scalar product with $(1,x,y,z)$ and substituting $y=x$ if desired gives
\begin{equation}\label{eq:trace}
 \deg F_w\le2|w|+1,\qquad \norm{F_w}_1\le 16^{|w|},\qquad
       t(1-F_w^2)\le C(1+|w|)
\end{equation}
whenever the last polynomial is nonzero. The identities do not require independence of the four quaternions as a real basis.

\subsection{One test point for two parameter spaces}
Take
\[
 A_0=(3+4\mathbf i)/5,\qquad B_0=(3+4\mathbf j)/5 .
\]
For each of the four letters $s$ let $q_s$ be its integer quaternion numerator at this point. In the quaternion ring modulo five, if $s\ne t^{-1}$ then
\[
            q_tq_sq_t=
             \begin{cases}
                q_t,&s=t,\\
                3q_t,&s\ne t .
             \end{cases}
\]
In fact $q_t^2=q_t$ modulo five. For distinct axes the imaginary unit $J$ of $s$ anticommutes with the imaginary unit of $t$, whence $q_tJq_t=J\overline q_t q_t=0$ modulo five. A reduced product $q_sq_t\cdots$ cannot vanish. Otherwise left multiplication by $q_t$ would give a vanishing shorter product $q_t\cdots$, since both displayed scalars are units. Each individual numerator is nonzero modulo five. Induction excludes a zero product at every positive length. A central value would have numerator $\pm5^{|w|}$, a contradiction. The test pair has $x=y=3/5$, so both
\begin{equation}\label{eq:defect}
                 1-F_w(x,y,z)^2,\qquad 1-F_w(s,s,t)^2
\end{equation}
are nonzero integer polynomials for every nonempty reduced word.

\subsection{The two exponents}
Take all nonempty reduced words of length at most $2n$. Their number is $2(3^{2n}-1)$. Applying \pfref{thm:sparse} to the first family in \eqref{eq:defect}, with $d=3$, and using the joint density above gives almost surely
\[
             1-\big(\Ree w(A,B)\big)^2\ge e^{-C n^{7/4}} .
\]
For a unit quaternion $g$ we have
\begin{equation}\label{eq:quat}
 \norm{R_g-I}_F^2=8\big(1-(\Ree g)^2\big),\qquad
 |g-1|^2=2(1-\Ree g)\ge1-(\Ree g)^2.
\end{equation}
The first identity follows from the rotation angle $2\arccos(\Ree g)$. The chordal distance is between $2d(g,e)/\pi$ and $d(g,e)$. For different reduced words $u,w$ of length at most $n$, reduce $w^{-1}u$ and use bi-invariance. This proves the claimed bound for both distances and in particular excludes all nontrivial central words.

For $j=1,2$ take $X=A^j$, $Y=BXB^{-1}$. The variable $s=\Ree X$ equals $x$ or $2x^2-1$, so it has an absolutely continuous law, by change of variables on the two monotone branches in the second case. Conditional on $X$, the imaginary direction of $Y$ is uniform whenever $|s|<1$. Therefore $t=\Ree(XY)$ is conditionally uniform on $[2s^2-1,1]$. The pair $(s,t)$ has an absolutely continuous two-dimensional law. Apply \pfref{thm:sparse} with $d=2$ to the second family in \eqref{eq:defect}. This gives $1+2/3=5/3$. All these pairs are free and hence dense by Lemma~\ref{lem:subgroup} below. Intersecting the three full-measure events is legitimate.

In particular the rate exponent in \eqref{eq:B} is $4/7$ for the original pair and $3/5$ for either conjugate pair. The radii in \eqref{eq:tensor-rate} can be taken to be $\exp(-C m^{7/4})$ and $\exp(-C m^{5/3})$, respectively. Passing to the two-parameter family has reduced the number of trace variables by one. It has not improved the individual-word exponent of the original generators.

\begin{proposition}[A fixed nonidentity target]\label{prop:target}
For each prescribed $Q\in\SO\setminus\{I\}$, almost surely there exists $C_{A,B,Q}$ such that for every nonempty reduced word $w$,
\[
             \norm{R_{w(A,B)}-Q}_F\ge e^{-C_{A,B,Q}|w|}
             \qquad(|w|\ge1).
\]
\end{proposition}
\begin{proof}
Let $q$ lift $Q$, so $|\Imm q|>0$. Simultaneous conjugation by an independent Haar element preserves the law of the pair. For any fixed word value, conditional on that value, the extra conjugation makes its imaginary direction uniform if the value is noncentral. By \eqref{eq:quat}, a Frobenius distance at most $r$ forces one of the two lifts to be within chordal distance $r/2$ of $q$. For small $r$ this excludes central values and restricts the direction to two spherical caps of radius $O(r/|\Imm q|)$. The probability is $O_Q(r^2)$ uniformly in the word. Sum over the at most $4\cdot3^{n-1}$ words of length $n$, with $r=e^{-Dn}$ and $2D>\log3$. Borel--Cantelli gives the bound for all large lengths. For each fixed word exact equality has probability zero by letting $r\downarrow0$. Absorb the finite initial list into the constant. The full-measure set depends on $Q$.
\end{proof}

\section{Escape from subgroup neighbourhoods}\label{sec:escape}

Breuillard \cite[Corollaries~1.9 and~1.10]{Breu} extracts weakly separated words at a given scale in a non-virtually-solvable linear group and bounds a return proportion for reduced words. We use a fixed pair of short words, an explicit exponent and an operator comparison. The conclusion concerns all times of the walk with cancellations and all cosets of proper closed subgroups.

\begin{lemma}\label{lem:subgroup}
For every proper closed subgroup $H<G$, either its image in $\SO$ preserves an unoriented axis or $|H|\le120$. For $q_*=120!$ we have $[h_1^{q_*},h_2^{q_*}]=e$ for all $h_1,h_2\in H$. In particular, a nonabelian free pair in $G$ generates a dense subgroup.
\end{lemma}
\begin{proof}
A closed subgroup is a Lie subgroup \cite{Hall}. Its Lie algebra is closed under the cross product in $\R^3$, so a nonzero proper one is a line. The line is invariant under the adjoint action of $H$. A subgroup of full dimension is open and hence equal to $G$. In dimension zero compactness gives finiteness.

Suppose the finite image has order $N>1$. Group the poles of nonidentity rotations into orbits with stabilizer sizes $n_1,\ldots,n_j\ge2$. Each nonidentity rotation fixes two poles. Counting incidences gives
\[
           \sum_{i=1}^j(1-1/n_i)=2-2/N .
\]
Thus $j=2$ or $3$. For $j=2$ both sizes are $N$. For $j=3$, order the sizes increasingly. Their reciprocal sum exceeds one, so they are $(2,2,k)$ or $(2,3,k)$ with $3\le k\le5$ in the second case. For $(2,2,k)$ we have $N=2k$ and there is a two-point orbit. The difference of its two points spans an invariant line. For $(2,3,k)$ we have $N\le60$, which gives $|H|\le120$ by the double cover. Order one is immediate. If there is an invariant axis, all squares lift rotations fixing its orientation and lie in a single torus. This proves the identity in both cases. The free group on two generators does not satisfy this identity.
\end{proof}

\subsection{A short-time bound for a fixed pair}
Put $X=A^2$, $Y=BA^2B^{-1}$ and let $\nu$ be uniform on $X^{\pm1},Y^{\pm1}$. In this section assume only $\Sep(a)$ for $(X,Y)$. Write $(gH)_s=\{z:d(z,gH)\le s\}$. For a sufficiently small fixed $\epsilon>0$ and all small $r$, we claim
\begin{equation}\label{eq:tube}
 \sup_{g,H}\nu^{*2\ell}((gH)_{2r})\le C e^{-c\ell}
                \qquad(1\le\ell\le\epsilon L^{1/a}).
\end{equation}

Fix $g,H$. If any reduced word of length at most $2\ell$ lies in the tube, choose one such $w_0$. For any two others $w_1,w_2$ put $v_i=w_0^{-1}w_i$. Their values are within $4r$ of $H$ and their lengths are at most $4\ell$. Bi-invariance and Lemma~\ref{lem:subgroup} give
\[
 d([v_1^{q_*},v_2^{q_*}](X,Y),e)\le16q_*r,\qquad
 |[v_1^{q_*},v_2^{q_*}]|\le16q_*\ell .
\]
Choose $\epsilon$ so that $C_{\rm sep}(16q_*\epsilon)^a\le1/2$ in \eqref{eq:sep}. Since $16q_*r<\sqrt r$ for small $r$, the abstract commutator is trivial.

A nontrivial free group element translates along a unique axis of its Cayley tree. Indeed, cyclic reduction gives the axis by infinite repetition, and a vertex off it moves by the translation length plus twice its distance to the axis. Nonzero powers have the same axis. If one difference is nontrivial, its power commutes with the powers of all other differences. They preserve the same axis and the nontrivial ones act on it by translations. Restriction to this line is faithful since the vertex action is free. The differences therefore lie in a cyclic subgroup and at most $8\ell+1$ can have length at most $4\ell$. This bound also holds when there is just one word.

Finally, orient the four-regular tree towards an end. The operator summing over the three children has norm at most $\sqrt3$ on $\ell^2$, by Cauchy--Schwarz and uniqueness of the parent. Its sum with its adjoint is the adjacency operator. Hence each point probability at time $2\ell$ is at most $(\sqrt3/2)^{2\ell}$. Multiplication by $8\ell+1$ proves \eqref{eq:tube}.

\subsection{Transfer by an energy comparison}

\begin{lemma}\label{lem:transfer}
Let $T,S$ be self-adjoint contractions with $I-S\le K(I-T^{2k})$, $K\ge1$, $k\ge1$ an integer. Let $\mathcal B$ be a set of unit vectors with $T\mathcal B$ contained in its closed convex hull. Suppose $|\ip{S^{2\ell}h_1}{h_2}|\le u$ for all $h_1,h_2\in\mathcal B$, for a fixed integer $\ell\ge1$. Then for $n\ge1$ and $h\in\mathcal B$,
\begin{equation}\label{eq:transfer}
 \norm{T^n h}^2\le
 \max\left\{e^{-n/(2Kk)},\ u^{1/(1+4Kk\ell/n)}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Set $b=\norm{T^n h}^2$. Assume $b>e^{-n/(2Kk)}$ and put $v=T^nh/\sqrt b$. The spectral measure of $T^2$ at $h$ is a probability on $[0,1]$. Jensen's inequality for the power $1+k/n$ gives
\[
  \ip{T^{2k}v}v=\frac{\ip{(T^2)^{n+k}h}h}b\ge b^{k/n},\qquad
  \ip{Sv}v\ge1-K(1-b^{k/n})\ge1-\frac{Kk}{n}\log(1/b).
\]
The last lower bound exceeds $1/2$. Convexity of $x^{2\ell}$ on $[-1,1]$ and $\log(1-x)\ge-2x$ on $[0,1/2]$ imply
\[
         b^{4Kk\ell/n}\le\ip{S^{2\ell}v}v\le b^{-1}u .
\]
For the upper bound use $T^n h\in\overline{\operatorname{conv}}\mathcal B$ twice. This proves \eqref{eq:transfer} without any commutation hypothesis on $T$ and $S$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{H}]
Let $\mu$ be the original nonlazy measure. Each of the four letters in $\nu$ can be written as a word of length exactly four in $\mu$, inserting a cancelling pair for $A^{\pm2}$. Consequently $\mu^{*4}\ge\nu/64$. On $L^2(G/H)$ with invariant probability let $T=\pi(\mu)$ and $S=\pi(\nu)$ for the left action. Symmetry of the remaining positive measure gives
\[
                           I-S\le64(I-T^4).
\]
Use the quotient distance. Let $\mathcal B$ consist of the normalized indicators $h_y$ of the radius-$r$ balls about all $y\in G/H$. It is invariant under translation. For the inner product of a translate of $h_y$ with $h_z$ to be nonzero, the translating element must send $y$ within $2r$ of $z$. For $y=a_0H$, $z=b_0H$, this puts the element within $2r$ of $b_0Ha_0^{-1}$, a coset of the conjugate subgroup $a_0 H a_0^{-1}$. Thus \eqref{eq:tube} supplies $u=Ce^{-c\ell}$ in Lemma~\ref{lem:transfer}.

Take $K=64$, $k=2$ and $\ell=\lfloor\min(n,\epsilon L^{1/a})\rfloor$. The denominator in the exponent in \eqref{eq:transfer} is at most $513$. Increasing constants for bounded $L$ yields
\[
             \norm{T^nh_y}^2\le C'\exp[-c'\min(n,L^{1/a})].
\]
Write $V(s)$ for the volume of a radius-$s$ ball in $G/H$. The projection from $G$ maps balls onto balls. Project a covering of a $2r$-ball in $G$ by a bounded number of $r$-balls. Homogeneity and the doubling property of the round sphere give $V(2r)\le C V(r)$ independently of $H$. If $d(W_n y,z)\le r$, the translated $r$-ball is contained in the $2r$-ball about $z$. Pairing with its normalized indicator gives
\[
           \PP\{d(W_n y,z)\le r\}\sqrt{V(r)/V(2r)}
                         \le\norm{T^nh_y}.
\]
Taking $y=H$, $z=gH$ proves the assertion with exponent $1/a$. Section~\ref{sec:words} gives $a=5/3$ almost surely. The same estimate on $\SO$ follows by taking inverse images of subgroups and using the local comparison of distances.
\end{proof}

\section{A single moving observation and the gap}\label{sec:scope}

There is a second way to use the tent in \pfref{C}. Instead of comparing the full Green sum to the free one, compare it to its own partial sum. This changes which property is detected. For $D_0>0$ put $r_n=e^{-D_0n}$, $h_n=h_{f_{r_n}}$ for large $n$, and
\begin{equation}\label{eq:remainder}
 \mathcal E_n(D_0)=\frac1{\tau(h_n)}-\sum_{k=0}^{n-1}\ip{P^kh_n}{h_n}
                        =\sum_{k\ge n}\ip{P^kh_n}{h_n}.
\end{equation}
\begin{theorem}[A finite-horizon test]\label{thm:remainder}
For every dense pair the following three properties are equivalent.
\begin{enumerate}
\item $\gamma>0$.
\item For some $D_0,c,C>0$, $\mathcal E_n(D_0)\le Ce^{-cn}$ for all sufficiently large $n$.
\item For some $D_0,c,C>0$, $\ip{P^nh_n}{h_n}\le Ce^{-cn}$ for all sufficiently large $n$.
\end{enumerate}
In (2) and (3), one may equivalently require the bound for every $D_0>0$, with constants allowed to depend on $D_0$. For almost every pair and each $D_0>0$ we obtain
\begin{equation}\label{eq:stretched}
                    0\le\mathcal E_n(D_0)\le C e^{-c n^{3/5}} .
\end{equation}
\end{theorem}

The identity-return criterion of Peng \cite[Corollary~4.1]{Peng} already gives the main implication from (3). We give a quantitative version of the argument on $\sph^2$. The only external gap criterion used below is that of Benoist and de Saxc\'e \cite[Definition~2.2 and Theorem~2.3]{BdS}.

\begin{proposition}[From one ball to all cosets]\label{prop:oneball}
Let $\lambda$ be a symmetric probability measure on $G$ with support generating a dense subgroup. There are $C_*,C,c>0$ such that for every $n\ge1$ and all sufficiently small $r$,
\begin{equation}\label{eq:oneball}
 \sup_{g,H}\lambda^{*2n}((gH)_r)\le
 C e^{-cn}+C\left[\lambda^{*2n}(B_{C_*r})\right]^{1/14}.
\end{equation}
The supremum is over all cosets of proper closed subgroups.
\end{proposition}
\begin{proof}
Let $g$ act by the adjoint rotation on $\sph^2$ with its uniform probability. By Lemma~\ref{lem:subgroup} each such coset lies in a union of at most $120$ sets of the form $\{g:gx=y\}$ with $x,y\in\sph^2$. Indeed an unoriented axis gives two choices, and for a finite set one can fix $x$ and list its images. The action is uniformly Lipschitz in $g$. It suffices to bound the probability that a point $x$ is sent within distance $s=C_1r$ of $y$.

Let $U_g$ be pullback by $g^{-1}$ and $Q=\int U_g\,d\lambda(g)$. Write $h_x$ for the unit indicator of a cap of radius $2s$ about $x$. If $d(gx,y)\le s$, the intersection of the two caps contains a cap of radius $s$. Thus $\ip{U_g h_x}{h_y}$ is bounded below by a positive constant, by doubling. Consequently
\[
  \lambda^{*2n}\{g:d(gx,y)\le s\}\le C\ip{Q^n h_x}{Q^n h_y}
      \le C\sup_z\norm{Q^n h_z}^2 .
\]
Fix $x$ and put $b=\norm{Q^n h_x}^2$. If $b\le e^{-\epsilon n}$ we have the first bound, where $\epsilon>0$ will be fixed below. Otherwise the nonnegative unit vector $f=Q^n h_x/\sqrt b$ satisfies
\[
  \mathfrak e=\ip{(I-Q^2)f}f
     =\tfrac12\int\norm{U_gf-f}^2\,d\lambda^{*2}(g)
     \le 1-b^{1/n}\le\frac{\log(1/b)}n<\epsilon ,
\]
by the moment argument of Lemma~\ref{lem:transfer}.

For small enough fixed $\epsilon$ the matrix $M=\int xx^{\mathsf T} f(x)^2\,dx$ satisfies $\tr M^2\le1/2$. Indeed, if the energy tended to zero, every limit of these positive matrices of trace one would be invariant under conjugation by the support of $\lambda^{*2}$. To see this, the integral of the norm of the conjugation difference is at most $\int 2\norm{U_g f-f}\,d\lambda^{*2}(g)\le 2\sqrt{2\mathfrak e}$. Pass to the matrix limit and use continuity. The closed subgroup generated by products of two steps has index at most two, by symmetry and density. Connectedness makes it all of $G$. The only possible limit is $I/3$.

Put $E=\{(x,y):|x\times y|\ge1/2\}$, $F=\one_E(f\otimes f)$ and $\sigma=\norm F^2$. Since the mean of $|x\times y|^2$ under $f^2\,dx\otimes f^2\,dy$ is $1-\tr M^2\ge1/2$, we have $\sigma\ge1/3$. The indicator commutes with the diagonal action. Set
\[
   \mathcal Q=\int U_g\otimes U_g\,d\lambda^{*2}(g),\qquad \Phi=F/\sqrt\sigma .
\]
This operator is the square of a self-adjoint contraction. For unit $u,v$ the squared distance between their tensor squares is at most $2\norm{u-v}^2$. Therefore $\ip{(I-\mathcal Q)\Phi}\Phi\le 2\mathfrak e/\sigma\le6\mathfrak e$. Taking $\epsilon\le1/12$ and using Jensen's inequality gives
\begin{equation}\label{eq:tensorlower}
                \ip{\mathcal Q^n\Phi}\Phi\ge(1-6\mathfrak e)^n\ge b^{12}.
\end{equation}

For the upper bound write $F$ as $b^{-1}$ times an average of $\one_E(h_u\otimes h_v)$ over pairs of cap centres. A nonzero term has $|u\times v|\ge1/3$ for small $s$. In a pairing of two such terms after a diagonal translation the group element must send $u,v$ within $4s$ of the respective target centres. This restricts it to at most two balls of radius $C_2s$ in $G$. Indeed, two admissible rotations differ on $u,v$ by at most $8s$, and on $u\times v$ by at most $16s$. The frame $(u,v,u\times v)$ has uniformly bounded inverse. Hence the rotations differ by $O(s)$ in matrix norm, and \eqref{eq:quat} gives the assertion about their lifts.

Each pairing has modulus at most one. For $\rho=\lambda^{*2n}$ we have $\sup_z\rho(B_t(z))\le C\rho(B_{5t})$ at small $t$. To see this, let $\psi_z$ be the normalized indicator of the $2t$-ball about $z$ in $G$. On $L^2(G)$ the positive operator $R=\int L_g\,d\rho(g)$ commutes with right translations. By the same intersection argument and Cauchy--Schwarz,
\[
  \rho(B_t(z))\le C\ip{R\psi_e}{\psi_z}
  \le C\sqrt{\ip{R\psi_e}{\psi_e}\ip{R\psi_z}{\psi_z}}
  = C\ip{R\psi_e}{\psi_e}\le C\rho(B_{5t}).
\]
Combining this with \eqref{eq:tensorlower} gives
\[
 b^{12}\le\ip{\mathcal Q^n\Phi}\Phi
 \le \frac{2}{\sigma b^2}\sup_z\rho(B_{C_2s}(z))
 \le C b^{-2}\lambda^{*2n}(B_{C_*r}).
\]
This bounds $b^{14}$ and proves \eqref{eq:oneball}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:remainder}]
If $\gamma>0$, then $\mathcal E_n(D_0)\le(1-\gamma)^n/\gamma$ for every $D_0$. Positivity of $P$ gives (2) $\Rightarrow$ (3). For the converse use the lazy law $\lambda$ of $P$ and write $b_r=\int f_r\,dm$. The overlap estimate in Section~\ref{sec:sep} gives
\[
 \tfrac12\lambda^{*n}(B_{\kappa r_n})\le\ip{P^n f_{r_n}}{f_{r_n}}
    =b_{r_n}^2+(1-b_{r_n}^2)\ip{P^nh_n}{h_n}
    \le Cr_n^3+\ip{P^nh_n}{h_n}.
\]
Apply (3) at $2n$. For $D_1>2D_0$ and all large $n$ we have $C_*e^{-D_1n}<\kappa r_{2n}$. Equation \eqref{eq:oneball} now gives exponential decay at radius $e^{-D_1n}$ at all even times for every coset. At time $2n+1$ condition on the last step and use the even bound for a translated coset. The criterion of \cite[Theorem~2.3]{BdS} gives the gap.

Finally use the spectral measure and Cauchy--Schwarz to obtain
\[
  \mathcal E_n(D_0)\le a_{2n}(h_n)^{1/2}M_2(h_n)^{1/2}.
\]
For almost every pair $M_2(h_n)$ is bounded by \pfref{B} and \pfref{H}. The uncentred overlap is bounded by one and vanishes beyond distance $2r_n$. Thus $a_{2n}(h_n)\le 2\lambda^{*2n}(B_{3r_n})$ for large $n$. The number of nonlazy steps in $2n$ trials has law $\operatorname{Bin}(2n,1/2)$. Its probability of falling below $n/2$ is at most $2^{n/2}(3/4)^{2n}$ by the exponential moment at $-\log2$. For the other step counts use \eqref{eq:H} with the trivial subgroup. This proves \eqref{eq:stretched}.
\end{proof}

\subsection{What would suffice for the conjecture}
The cost interpretation gives a precise distinction. In \pfref{C} the reference value $1/3$ comes from the free group. Here the reference in \eqref{eq:remainder} is computed from the actual walk up to time $n-1$, including any relations. The second test does not require freeness. If the short pair in Section~\ref{sec:escape} satisfied $\Sep(1)$, the same argument there would give the exponential rate for the original walk. At present, putting $r=e^{-Dn^{5/3}}$ in \eqref{eq:H} gives exponential decay at a smaller radius. Enlarging the radius to $e^{-Dn}$ costs the exponent in time.

There is also a fixed-ball formulation involving no word estimates. For any fixed $r$ the almost-sure gap conjecture is equivalent to
\begin{equation}\label{eq:mean}
               \lim_{K\to\infty}\int_{G^2}\Theta_r(K)\,dm(A)\,dm(B)>0.
\end{equation}
Indeed, for sufficiently large $K$, $0\le\Theta_r(K)\le1$ and these functions decrease to $\Theta(r)$. For measurability on all pairs define $\tau(h)$ by \eqref{eq:threshold}. It is the infimum of $\ip{Du}u/|\ip{u}h|^2$ over nonorthogonal $u$, hence upper semicontinuous in the pair by strong continuity. An arbitrary infimum over a nonempty fixed class preserves upper semicontinuity. By dominated convergence, \pfref{A} and almost-sure density, positivity in \eqref{eq:mean} is equivalent to positive measure of the gap event. Apply the zero--one law \cite[Theorem~1.1]{PS} and \eqref{eq:absolute}. A positive minimum at each finite budget gives no uniform lower bound for \eqref{eq:mean}. Neither \eqref{eq:mean} nor the exponential improvement of \eqref{eq:stretched} is proved here.

\section{The arithmetic cost of three-time observations}\label{sec:price}

Return to the observables of Section~\ref{sec:tensor}. We ask how cheaply the whole array can be represented at a prescribed precision. An approximation must meet a Euclidean tolerance and a divisibility constraint. We first give a comparison with arithmetic tensor geometry, then prove a three-site bound directly and compute the optimal cost for integral approximants.

\subsection{The planar cost bound and its hypotheses}
We use $\log_2$ for binary logarithms and $\log$ for natural logarithms. Place the three indices at three distinct points $S$ in the plane, with diameter $D_S$ and half-perimeter $\Delta_S$ of the convex hull, taking the length for a segment. A wire of dimension $u$ between $x,y$ is $\sum_{l=1}^u e_l\otimes e_l$ at these two sites, with trivial factors elsewhere. Its cost is $|x-y|\log_2 u$. Costs add for tensor products of wires. A restriction applies a separate complex linear map at each site to all the factors located there. Denote the maximal product cost among $s$ summands by $W$.

\begin{proposition}[Using the two-error inequality]\label{prop:wire}
Assume the planar spectral functional bound of \cite[Theorem~1.1]{ATG}. For $\mathcal T=\mathcal T(r_m)$ let $Z$ be a sum of $s\ge1$ restrictions of wire products. Suppose entrywise $Z\in2^{-b_0}\Z$, $G_0\in 2^{q_0}\Z$, where $b_0\ge0,q_0\ge1$ are integers. Put
\[
 e_m^*=\frac{\norm{\mathcal D_d-\mathcal T}_F+\norm{\mathcal T-Z-G_0}_F}{\sqrt d},
 \qquad \rho=\log_2(1+3e_m^*)+\frac{b_0}{b_0+q_0}.
\]
If $\rho<1$, then
\begin{equation}\label{eq:wire}
 W\ge \Delta_S m-\Delta_S\log_2s
               -\frac{3m D_S\rho+\Delta_S\log_2 3}{1-\rho}.
\end{equation}
\end{proposition}
\begin{proof}
Apply the cited theorem to the exact target $Y=\mathcal D_d$, grouping the $m$ binary factors at each point, so $Y=\mathcal D_2^{\otimes m}$. Use $L_0=(\mathcal D_d-\mathcal T)+(\mathcal T-Z-G_0)$. Although the observed tensor need not have dyadic entries, $L_0=Y-Z-G_0$ does. The error parameter of \cite[(1.1)]{ATG} is at most $\rho$. The number of entries is $d^3$, including zeros. The common value of the logarithmic functionals at $Y$ is $\Delta_S m$. For each such functional its value on $Z$ is at most $W+\Delta_S\log_2s$. Indeed, take the direct sum of the $s$ restricted tensors with disjoint blocks at each site, and map each site's blocks to the common output by addition. Monotonicity under restriction and additivity before taking logarithms give the bound. Taking the supremum preserves it. Rearranging the cited inequality proves \eqref{eq:wire}.
\end{proof}

If $\norm{\mathcal T-Z-G_0}_F=o(\sqrt d)$, $b_0/q_0\to0$, and $\log_2s=o(m)$, then \eqref{eq:frob}, \eqref{eq:tensor-rate} or \eqref{eq:packing} with $a_*=dr^3\to0$ and $t_r\to1$ yields $W\ge \Delta_Sm-o(m)$. For the unit equilateral triangle $\Delta_S=3/2$. This application depends on the cited preprint and its precision model. Below we analyze the same question at three prescribed sites directly. None of the cost estimates concerns unrestricted numerical simulation of the chain.

\subsection{An independent three-site estimate}\label{sub:dyad}
We prove a bound adapted to three sites. It uses only matrices of minors, and allows any number of summands. It does not use the spectral functional inequality. For a tensor $Z$ on three spaces let $\operatorname{sr}(Z)$ denote the least number of terms in a decomposition over $\C$ in which each term is a vector at one site times a two-site tensor. The distinguished site can change from term to term.

The method is related to the determinant argument in \cite[Theorem~2.1]{ATG} and the sign contraction in \cite[Lemma~2.1]{Zhan}. A slice singling out the contracted site can give a full-rank matrix at a single sign vector. We instead consider principal minors at many sign vectors simultaneously, and take another determinant of that array.

\begin{lemma}\label{lem:minors}
Let $p\to\infty$ through integers and $D=D_p\to\infty$. Let $A=A_p,L_0=L_p$ be positive integers, $\lambda=\lambda_p>0$, and $X,Y$ real tensors of format $D\times D\times D$, also depending on $p$. Suppose entrywise
\[
 A\lambda\in\Z,\qquad AY\in\Z,\qquad AX\in L_0\Z,\qquad
 \frac{\norm{\lambda\mathcal D_D-Y-X}_F}{\lambda\sqrt D}\to0 .
\]
If $\operatorname{sr}(Y)=o(D)$, then
\begin{equation}\label{eq:walshdet}
      \liminf_p\frac{\log L_p}p
                \le\limsup_p\frac{\log(A_p\lambda_p)}p .
\end{equation}
\end{lemma}
\begin{proof}
Set $E=\lambda\mathcal D_D-Y-X$ and $\alpha=\norm E_F/(\lambda\sqrt D)$. Fix $0<\eta<1/2$. Choose a small $\kappa\in(0,1/2)$ depending only on $\eta$ as specified below. Write
\[
 k=\lfloor\kappa D\rfloor,\quad h=\lfloor\eta k/4\rfloor,\quad
 u=\lfloor(1-\eta)k\rfloor,\qquad R=\binom Dk .
\]
Contract the first index at $\xi\in\{-1,1\}^D$, writing $Y(\xi)$ for the resulting matrix. With rows indexed by $k$-subsets $I$ and columns by signs $\xi$, form the polynomial matrix
\[
 F_{I,\xi}(t,y)=\det\big[(Y(\xi)+tE(\xi)+yX(\xi))_{I,I}\big].
\]
Let $V$ be the sum of its coefficient matrices of bidegrees $(i,j)$ with $i\le h$ and $j\le u$. We claim $\operatorname{rank}V=o(R)$. Write $r_*=\operatorname{sr}(Y)$ and $Y(\xi)=A_1(\xi)+A_2(\xi)$. Slices singling out the first site give $A_1$, whose entries lie in the span of at most $r_*$ fixed linear forms in $\xi$. The other slices give $A_2$, of rank at most $r_*$ at every $\xi$. In the multilinear expansion by columns, more than $r_*$ columns from $A_2$ give zero. In every surviving term at most $m'=r_*+h+u$ columns come from $A_2,E,X$. The rows are spanned by products of monomials of degree at most $k$ in the fixed forms and monomials of degree at most $m'$ in all $D$ coordinates. Hence
\begin{equation}\label{eq:smallrank}
       \operatorname{rank}V\le
               \binom{k+r_*}{r_*}\binom{D+m'}{m'}=o(R).
\end{equation}
Indeed the first factor has logarithm $o(k)$ as $r_*=o(k)$. Eventually $m'\le(1-\eta/2)k$, so the second has logarithm at most $(1-\eta/2)k\log(D/k)+O(k)$, with an absolute constant, by $\binom nl\le(en/l)^l$. Since $R\ge(D/k)^k$, taking $\kappa$ small enough proves the claim.

At $(1,1)$ the entries after division by $\lambda^k$ are the Walsh functions $\prod_{\ell\in I}\xi_\ell$. Retain the columns on which $\norm{E(\xi)}_F\le\lambda\sqrt{\alpha D}$. At least a fraction $1-\alpha$ remain, since the mean square is $\norm E_F^2=\alpha^2\lambda^2 D$. If $\alpha=0$ all remain. On these columns let $U$ be the sum of the coefficients of $t^i$ for $i\le h$ in $F(t,1)$. For $|t|=2$, the contracted matrix is $\lambda\operatorname{diag}(\xi)+(t-1)E(\xi)$. Applying the arithmetic--geometric mean inequality to the squared singular values of its submatrix gives
\[
  \lambda^{-k}|F_{I,\xi}(t,1)|\le (1+3\sqrt{\alpha D/k})^k=2^{o(k)} .
\]
Cauchy's estimate makes the omitted sum at $t=1$ after division by $\lambda^k$ at most $2^{-h+o(k)}=o(1)$ per entry. Thus $|U_{I,\xi}|\le2\lambda^k$ eventually. Write $H$ for the retained Walsh matrix. Its full rows before deletion are orthogonal of squared length $2^D$, so $\norm H_{\rm op}^2\le2^D$. Projecting its columns onto the range of $U$ gives
\[
 (1-\alpha)2^DR\le\norm H_F^2
       \le 2^D\operatorname{rank}U+\norm{H-\lambda^{-k}U}_F^2
       \le 2^D\operatorname{rank}U+o(2^D R).
\]

Choose a nonsingular minor of $U$ of order $l\ge R/2$. Multiply its entries by $A^k$. In the splitting $U=V+(U-V)$ on the retained columns both parts become integral, and each scaled entry of the second part is divisible by $L_0^{u+1}$. Indeed each term in that part uses at least $u+1$ columns from $X$, and $AE$ is integral. This splitting uses the original coefficients, independently of any complex slice decomposition. By \eqref{eq:smallrank}, at least $l-o(l)$ columns must come from the second part in any nonzero term of the determinant. If $J$ denotes the nonzero integer determinant after scaling, divisibility and Hadamard's inequality give
\[
 (1-o(1))(u+1)\log L_0\le \frac{\log|J|}{l}
                            \le k\log(A\lambda)+\log 2+\tfrac12\log l .
\]
Divide by $kp$, use $\log l\le D\log2=O_\kappa(k)$, take limits and then let $\eta\downarrow0$. This gives \eqref{eq:walshdet}.
\end{proof}

\begin{theorem}[A finite arithmetic slice rank bound]\label{thm:walsh}
Let $d\ge2$, $a\ge1$ and $M\ge2$ be integers. For real tensors $Z,G_0$ of format $d\times d\times d$ suppose
\begin{equation}\label{eq:twolimits}
  aZ\in\Z,\qquad G_0\in M\Z\ \text{entrywise},\qquad
  T=Z+G_0,\qquad \alpha=\norm{\mathcal D_d-T}_F/\sqrt d<1 .
\end{equation}
Put $m_1=\norm T_F^2/d$, $\beta=\min_{s\in\R}\norm{\mathcal D_d-sT}_F^2/d$ and $\log^+ x=\max(0,\log x)$. Then
\begin{equation}\label{eq:arank}
 \frac{\operatorname{sr}(Z)}d\ge
 \frac{(1-\beta)\log M-\tfrac12\log^+(m_1+\beta)}{\log(aM)}
 \ge \frac{(1-\alpha^2)\log M-\log(1+\alpha)}{\log(aM)} .
\end{equation}
Slices in all three directions may be mixed, over the complex numbers. No coprimality assumption is needed.
\end{theorem}
\begin{proof}
Fix the data and let the power $p$ tend to infinity. Put $D=d^p$, $D_1=\mathcal D_d$, $c=\ip{T}{D_1}/d$ using the real Frobenius inner product. Write
\[
  D_1=s_0T+F,\qquad s_0=c/m_1,\qquad F\perp T,\qquad
       \norm F_F^2/d=\beta=1-c^2/m_1\le\alpha^2 .
\]
Choose $\ell>\tfrac12\log^+(m_1+\beta)$ and integers $\lambda_p=\lceil e^{p\ell}\rceil$. For $\beta<\tau<1$ put $u=\lfloor\tau p\rfloor$. For $I\subseteq\{1,\ldots,p\}$ let $V_I$ have tensor factor $F$ at positions in $I$ and $T$ at all others, and define $W_I$ similarly with $D_1$ in place of $F$. Equal sites are grouped. In
\[
              \lambda_p\mathcal D_D
                  =\sum_I \lambda_p s_0^{p-|I|} V_I
\]
discarding $|I|>u$ gives squared error divided by $\lambda_p^2D$ equal to the binomial tail with parameters $p,\beta$, which tends to zero by the law of large numbers. We used orthogonality and $s_0^2m_1=1-\beta$.

Next approximate that truncated sum by an integer linear combination $B_p=\sum_{|I|\le u}n_I W_I$. The identity
\[
             W_I=V_I+\sum_{J\subsetneq I}s_0^{|I|-|J|}V_J
\]
permits descending induction on $|I|$. Choose $n_I$ to round the still missing coefficient of $V_I$ to the nearest integer. Subsequent choices do not affect that coefficient. This argument uses formal coefficients also when $F=0$. Each residual coefficient has modulus at most $1/2$, so the additional squared error is at most
\[
       \tfrac14\sum_I\norm{V_I}_F^2
             =\tfrac14D(m_1+\beta)^p=o(\lambda_p^2D).
\]
Thus $\norm{\lambda_p\mathcal D_D-B_p}_F=o(\lambda_p\sqrt D)$. The rounding is performed in the triangular order above so that norms of the residual terms add in squares.

Let $\delta_*=1-\operatorname{sr}(Z)/d$. If $\delta_*\le\beta$ the first inequality in \eqref{eq:arank} follows at once. Otherwise take $\beta<\tau<\sigma<\delta_*$ and put $v=\lfloor\sigma p\rfloor$. Expand each remaining $T$ in $B_p$ as $Z+G_0$. Write $B_p=Y_p+X_p$, putting in $Y_p$ all terms having at most $v$ factors other than $Z$. Since all $n_I$ are integral, $a^pY_p$ is integral. A term with $i$ factors $D_1$ and $j$ factors $G_0$ becomes divisible by $a^{i+j}M^j$ upon multiplication by $a^p$. In $X_p$ we have $i+j\ge v+1$ and $i\le u$, so
\[
           a^p X_p\in L_p\Z\quad\text{entrywise},\qquad
                  L_p=a^{v+1}M^{v-u+1}.
\]

We claim $\operatorname{sr}(Y_p)=o(D)$. This uses the support counting argument of Blasiak et al.\ \cite[Theorem~4.10]{BCC}. Let $r_i$ count slices singling out site $i$ in a minimal decomposition of $Z$. At each site choose a basis putting their single-site vectors in the first $r_i$ coordinates. Every support triple of $Z$ then hits at least one of the three designated sets. Every support triple of $Y_p$ in the product bases has at least $p-v$ hits, counted across sites and positions. Consequently at some site $i$ the number of hits is at least
\[
             p\big(r_i/d+(\delta_*-\sigma)/3\big).
\]
At that site the fraction of all $D$ coordinate strings meeting this threshold tends to zero by the binomial law of large numbers. Assign each nonzero coefficient to one qualifying site and take one slice for each qualifying string there. This gives $o(D)$ slices. The basis change is used only for the complex slice count. Divisibility is checked in the original basis.

Lemma~\ref{lem:minors} with $A_p=a^p$ gives $\sigma\log a+(\sigma-\tau)\log M\le\log a+\ell$. Let $\sigma\uparrow\delta_*$, $\tau\downarrow\beta$ and $\ell\downarrow\tfrac12\log^+(m_1+\beta)$. This proves the first bound. For the second set $s=1+\alpha-c$, so $0\le s\le2\alpha$, $m_1=(1+\alpha)^2-2s$ and $\beta=s(2\alpha-s)/m_1$. Since $2m_1-(2\alpha-s)\ge 2(1-\alpha)^2$, we have $\beta\le2s$ and $m_1+\beta\le(1+\alpha)^2$.
\end{proof}

\begin{corollary}\label{cor:walsh}
Use wires between the three prescribed sites. For $Z$ as in \pfref{thm:walsh}, if $Z$ is a sum of $s\ge1$ restrictions with costs $W_\nu$ and $W=\max_\nu W_\nu$, then
\[
           s\,2^{W/\Delta_S}\ge
             \sum_\nu 2^{W_\nu/\Delta_S}\ge\operatorname{sr}(Z).
\]
In particular as $\alpha\to0$, $\log a/\log(aM)\to0$, uniformly in $s$,
\begin{equation}\label{eq:walsh}
      W\ge\Delta_S\log_2(d/s)
                  -O_S\big(\alpha^2+\log a/\log(aM)\big).
\end{equation}
\end{corollary}
\begin{proof}
A single product has slice rank at most each product of the dimensions of wires incident to a given site. These are bounds on the dimensions before applying the maps. Weight the logarithms of the three bounds by $(\Delta_S-\ell_i)/\Delta_S$, where $\ell_i$ is the edge length opposite site $i$. These are nonnegative weights of sum one, and their average is the product cost divided by $\Delta_S$. Now use subadditivity. For $a\ge2$ apply \eqref{eq:arank} and $\log(1+\alpha)\le\alpha$. For $a=1$ the integral tensor $\mathcal D_d-Z-G_0$ has at most $d\alpha^2$ nonzero entries. Deleting the first label of each bad entry at all three sites gives an exact congruence of size at least $d(1-\alpha^2)$. For at least two surviving labels apply \eqref{eq:arank} with zero error to this restriction. For one label the scalar is nonzero by congruence. Taking logarithms proves \eqref{eq:walsh}.
\end{proof}

\lead{Sharpness along sequences}
Put $a=2^{b_0}$ and $M=2^{q_0}$. For $\alpha<1$ and $b_0+q_0\to\infty$ the bound reads
\[
             \frac{\operatorname{sr}(Z)}d\ge
             (1-\alpha^2)\frac{q_0}{b_0+q_0}-o(1).
\]
The leading term is attainable along sequences for any limiting error in $[0,1)$ and precision ratio in $[0,1]$. We use cyclic matrices as in the two-error matrix constructions \cite{PullM,Pull,Gao}. Take $n=2^m$, $1\le t<n$, $g\ge1$ integral, and set
\[
   Re_i=2^{-g} e_{i+1}\quad(i<n),\qquad Re_n=2^{(n-1)g}e_1,\qquad
   p_t(X)=\prod_{j:\,\text{bit}_j(t)=1}(1+X^{2^j}).
\]
The bit indices start at zero. The polynomial has degree $t$, coefficients zero or one and divides $X^n-1$. Since $R$ is cyclic and $R^n=I$, $p_t(R)$ has rank $n-t$. Use $Z_{ijk}=p_t(R)_{ij}\one_{\{j=k\}}$ on the first $n$ labels, zero elsewhere, with $d\ge n$. Thus $\operatorname{sr}(Z)\le n-t$ by the first unfolding. Take $b_0=tg$, $q_0=(n-t)g$. In $R^l$ for $1\le l\le t$, entries crossing the end of the cycle have value $2^{(n-l)g}$, cancellable by $G_0$. The other nonzero entries have value $2^{-lg}$ and the supports for different powers are disjoint. Hence
\[
              1-n/d\ \le\alpha^2\le 1-n/d+(4^g-1)^{-1}.
\]
Send $m,g$ to infinity, choosing the limits of $n/d$ and $1-t/n$. This matches the stated main term even though the lower bound allows all three directions. The assertion concerns selected sequences, without exact optimization for prescribed finite parameters.

\subsection{Integral approximants and the number of summands}

We now give a converse construction and a finite estimate with explicit dependence on the allowed error. For a real $d$ by $d$ by $d$ tensor $\mathcal R$, put $\varepsilon=\norm{\mathcal R-\mathcal D_d}_F/\sqrt d$. Here $q$ is reused as a positive integer. For $s,q\ge1$ integers and $u\ge0$, let $W_{s,q}(\mathcal R,u)$ be the infimum of the largest product cost among sums $Z$ of at most $s$ wire-product restrictions on $S$ satisfying
\begin{equation}\label{eq:intmodel}
 Z\in\Z^{d\times d\times d},\quad
 G_0\in 2^q\Z^{d\times d\times d},\quad
                 \norm{\mathcal R-Z-G_0}_F\le u\sqrt d
\end{equation}
for some $G_0$. The integrality condition is on the sum. The local maps may have large coefficients and denominators.

Combine all wires on each edge into a single wire of dimension $a_e$ (one on an empty edge). Let $a\le b\le c$ be the sorted dimensions, keeping costs paired with the original edges of lengths $\ell_e$. Define
\begin{equation}\label{eq:capacity}
 F(a,b,c)=ab-\left\lfloor\frac{(a+b-c)_+^2}{4}\right\rfloor,\qquad
 C_S(h)=\min_{F(a,b,c)\ge h}\sum_e\ell_e\log_2 a_e ,
\end{equation}
where all dimensions are positive integers. Feasible triples exist and bounded cost permits only finitely many dimension triples. This also guarantees attainment of the infimum in \eqref{eq:intmodel} whenever feasible, irrespective of compactness of the local maps.

\begin{theorem}\label{thm:cost}
Let $\varepsilon\le u<1-\varepsilon$ and set
\[
  d_-=\lceil d(1-(u+\varepsilon)^2)\rceil,\qquad
  d_+=\lceil d(1-(u-\varepsilon)^2)\rceil .
\]
For all integers $s,q\ge1$,
\begin{equation}\label{eq:finitecost}
 C_S(\lceil d_-/s\rceil)\le W_{s,q}(\mathcal R,u)
                               \le C_S(\lceil d_+/s\rceil).
\end{equation}
In particular the cost for $\mathcal D_d$ at tolerance $u<1$ is $C_S(\lceil d(1-u^2)/s\rceil)$. Also, whenever $\max_{i,j,k}|\mathcal R_{ijk}-(\mathcal D_d)_{ijk}|<1/2$, with no further restriction on $\varepsilon$,
\begin{equation}\label{eq:sharpwire}
           W_{s,q}(\mathcal R,\varepsilon)= C_S(\lceil d/s\rceil).
\end{equation}
All these statements remain valid with any fixed integer modulus $M\ge2$ in place of $2^q$.
\end{theorem}
\begin{proof}
A three-site wire product is, up to reordering indices, the matrix multiplication tensor with dimensions $a,b,c$. The geometric rank $\mathrm{GR}(T)$ over $\C$ is the codimension of the zero set of $T(X,Y,\cdot)$ in the product of the first two dual spaces. By Kopparty, Moshkovitz and Zuiddam \cite[Lemmas~7, 9 and Theorem~17]{KMZ} it does not increase under restriction, is subadditive under sums and equals $F(a,b,c)$ for this product.

If $T$ is integral of format $n\times n\times n$ and $T\equiv\mathcal D_n$ modulo a prime $p$, then $\mathrm{GR}(T)=n$ over $\C$. Indeed put $f_i(X)=T(X,X,e_i)$. These forms reduce to $X_i^2$ modulo $p$. The map
\[
               (g_1,\ldots,g_n)\longmapsto\sum_i g_i f_i
\]
from $n$ copies of the forms of degree $n-1$ to the forms of degree $n+1$ is surjective modulo $p$, since every monomial of degree $n+1$ is divisible by some $X_i^2$. A full row minor is therefore nonzero over $\C$. Thus the $f_i$ have no common nonzero zero. The bilinear zero cone meets the diagonal only at the origin. Cutting it by the $n$ linear equations of the diagonal drops dimension by at most $n$, since every component passes through the origin. Its dimension is at most $n$, and is exactly $n$ since it contains $\{0\}\times\C^n$.

Since $\mathcal D_d-Z-G_0$ is integral, it has at most $d(u+\varepsilon)^2$ nonzero entries. For each such entry delete its first index from the common list of indices at all three sites. At least $d_-$ indices remain. Restriction to any $d_-$ of them gives an exact congruence $\mathcal D_{d_-}=Z'+G'$ with $G'$ divisible by $M$. Neither cost nor number of summands has increased.

Choose a prime divisor of $M$. Applying the preceding argument to the sum $Z'$ alone gives $d_-=\mathrm{GR}(Z')\le\sum_\nu F(a_\nu,b_\nu,c_\nu)$. Some summand must have $F\ge\lceil d_-/s\rceil$. This proves the lower bound without reducing any complex local map modulo a prime.

For the construction, keep $d_+$ diagonal labels. The neglected part has norm $\sqrt{d-d_+}\le(u-\varepsilon)\sqrt d$. Partition the kept labels into at most $s$ blocks of size at most $h=\lceil d_+/s\rceil$. Choose dimensions attaining $C_S(h)$. We specialize the matrix multiplication degeneration behind Strassen's border subrank bound \cite{Str,KMZ} at the integer $M$. Label the three edges by $0\le x<a$, $0\le y<b$, $0\le z<c$ and write $t=\lfloor(a+b+c-3)/2\rfloor$. Exactly $F(a,b,c)$ triples satisfy $x+y+z=t$. If $c\ge a+b-1$ every $(x,y)$ extends. Otherwise put $m'=a+b-c$. The inequalities $t-c+1\le x+y\le t$ cut off two corners of the rectangle, of leg lengths $u_1=\lfloor(m'-1)/2\rfloor$ and $u_2=\lfloor m'/2\rfloor$. Both are at most $a$, and the total removed is $\sum_i u_i(u_i+1)/2=\lfloor (m')^2/4\rfloor$.

In each block assign distinct such triples to the labels. Each local pair of an assigned triple determines its label uniquely. Send the corresponding basis vectors at $(x,y),(y,z),(z,x)$ to the assigned coordinate vectors with respective multipliers, writing $z'=z-t$,
\[
          M^{x^2+2xy},\qquad M^{y^2+2yz'},\qquad M^{(z')^2+2z'x}.
\]
Send unused pairs to zero. Each surviving term, including those mixing labels, has coefficient $M^{(x+y+z-t)^2}$. Exponent zero forces the assigned triple by uniqueness of the completion of a pair. This gives exactly the retained diagonal. All remaining terms are integral multiples of $M$. Sum over blocks and cancel the multiples by $G_0$. The triangle inequality proves the required upper bound.

For the diagonal target the two bounds coincide. Under the entrywise hypothesis in \eqref{eq:sharpwire}, $\mathcal D_d$ is the unique nearest integral tensor to $\mathcal R$ in Frobenius norm. Hence at $u=\varepsilon$ we must have $Z+G_0=\mathcal D_d$, and we can use the exact diagonal result.
\end{proof}

\begin{corollary}[Dependence on the shape of the triangle]\label{cor:shape}
Put $\gamma_e=\ell_e/\Delta_S$ and $p_e=1-\gamma_e$. With $0\log_2 0=0$ define
\[
  \sigma_S=\Delta_S\bigg(\sum_e\gamma_e\log_2\gamma_e
                                   -\sum_e p_e\log_2 p_e\bigg).
\]
As the integer $h\to\infty$,
\begin{equation}\label{eq:shapecost}
             C_S(h)=\Delta_S\log_2 h+\sigma_S+O_S(h^{-1/2}) .
\end{equation}
For collinear sites $C_S(h)=\Delta_S\log_2 h$ exactly.
\end{corollary}
\begin{proof}
Replace $F$ by its continuous analogue $J=ab-(a+b-c)_+^2/4$ on sorted positive real dimensions. It is homogeneous of degree two, symmetric after sorting, and nondecreasing in each variable. Indeed in the strict triangle region its derivative in $a$ is $(b+c-a)/2$ and for $c\ge a+b$ one has $J=ab$. For integers $J\le F\le J+1/4$. The cost is $\Delta_S$ times the average, with weights $p_e$, of the logarithms of the pair products excluding edge $e$. All these products are at least $F$ for integer dimensions. In the collinear case give the longest edge dimension one and both shorter edges dimension $h$. This attains the lower bound.

Now $p_e>0$ for every edge. Minimize the continuous cost on $J=1$. All pair products are at least one, so bounded cost bounds them above, giving compact sublevels. A minimizer cannot have $c>a+b$, as decreasing $c$ helps. At equality, decreasing $c$ by $t$ loses just $t^2/4$ in $J$ and lowers the cost to first order, even after rescaling all dimensions to restore $J=1$. Thus the minimum is interior to the triangle region. Write $a=y+z,b=x+z,c=x+y$, so $J=xy+yz+zx=1$. Index weights by their dimensions, with ties labelled separately. The multiplier equations for the cost in natural logarithms, using homogeneity to fix the multiplier, give
\[
         ax=\gamma_a,\qquad by=\gamma_b,\qquad cz=\gamma_c .
\]
Thus $yz=p_a,zx=p_b,xy=p_c$, giving $a=\gamma_a\sqrt{p_a/(p_b p_c)}$ and its cyclic analogues. Substitution yields minimum $\sigma_S$ in binary units. Scaling gives a lower bound $\Delta_S\log_2(h-1/4)+\sigma_S$ for integer capacity at least $h$. Conversely scale the minimizing triple by $\sqrt h$ and round each coordinate up. Monotonicity preserves feasibility and rounding adds $O_S(h^{-1/2})$.
\end{proof}

For each of the three correlation families used in \pfref{G} the entrywise error tends to zero, by the construction preceding \eqref{eq:frob}, the entry estimates leading to \eqref{eq:tensor-rate}, or the slice estimate \eqref{eq:packing} with $a_*\to0$ and $t_r\to1$. This fact would not follow from relative Frobenius convergence alone. Hence \eqref{eq:sharpwire} applies to $\mathcal R=\mathcal T$ for all large dimensions. In particular on a unit equilateral triangle, as $d/s\to\infty$,
\[
 W_{s,q}(\mathcal T,\varepsilon)=
    \tfrac32\log_2(d/s)+\tfrac32\log_2(4/3)+O(\sqrt{s/d})
\]
uniformly in $q$. Together with \pfref{thm:walsh} and the triangle inequality this finishes \pfref{G}. The potentially large divisible correction is essential to the interpretation. These costs concern the allowed approximants and do not determine the rank of the unmodified correlation tensor.

\section{Capacity bounds and finite precision}\label{sec:balance}

The finite estimate \eqref{eq:arank} permits a large relative error. For higher precision, when the target is close to the diagonal even before normalization, we will remove the term involving $\beta$ and obtain an integer bound.

\subsection{An untruncated bound for balanced tensors}

Say that a complex $d\times d\times d$ tensor $T$ admits balancing if the Euclidean closure of its orbit under invertible local maps contains a tensor whose three unfoldings have orthonormal rows. Write $\lambda(T)$ for the operator norm of the first unfolding, the target matrix space having its Frobenius norm.

\begin{lemma}\label{lem:minorimage}
Let $T$ of format $D\times D\times D$ admit balancing. For $1\le k\le D/64$ the dimension of the complex span of the $k$-rowed minors of $T(x)$, as polynomials in $x$, is at least $(c_0 D/k)^k$ for an absolute $c_0>0$.
\end{lemma}
\begin{proof}
This dimension is the rank of the coefficient matrix. It is constant along the orbit by Cauchy--Binet and invertible substitution, and cannot increase in a limit. Thus assume all unfoldings have orthonormal rows. Write $T(x)=\sum_{i=1}^D x_i A_i$. Then
\[
  \tr(A_i^* A_j)=\delta_{ij},\qquad
   \sum_i A_i A_i^*=\sum_i A_i^* A_i=I.
\]
Take independent uniform unit complex numbers $x_i$. Then $\norm{T(x)}_F^2=D$. Expanding the trace and pairing the two conjugated indices with the other two gives
\[
 \E\tr[(T(x)^*T(x))^2]=
       \tr\left[\left(\sum_i A_i^*A_i\right)^2\right]+
       \tr\left[\left(\sum_i A_iA_i^*\right)^2\right]-
       \sum_i\tr[(A_i^*A_i)^2]\le2D .
\]
Restrict to the event on which the trace on the left before averaging is at most $4D$. This event has probability at least $1/2$. Let $w(x)$ be the vector of all $k$-rowed minors. Its squared norm is the elementary symmetric polynomial of degree $k$ in the squared singular values of $T(x)$. After discarding any $j<k$ such values their sum is at least $D-\sqrt{4Dj}\ge D/2$. Summing products over ordered distinct indices and dividing by $k!$ gives $\norm{w(x)}^2\ge(D/(2k))^k$ on the event.

Let $x,y$ be independent under this conditioning. By Cauchy--Binet the coefficient of $t^k$ in $\det(I+tA)$ for $A=T(x)^*T(y)$ has modulus $|\ip{w(x)}{w(y)}|$. We have $\tr A=\sum_i\overline{x_i}y_i$ and $\norm A_F^2\le4D$ by Cauchy--Schwarz. Also
\[
           |\det(I+tA)|^2
             \le\exp\big(2\Ree(t\tr A)+|t|^2\norm A_F^2\big)
\]
by applying $1+s\le e^s$ to the eigenvalues of $(I+tA)^*(I+tA)$ written as $1+s$. Without conditioning, the exponential moment of $2\Ree(t\tr A)$ is at most $e^{D|t|^2}$, since the one-coordinate integral is $\sum_{j\ge0}|t|^{2j}/(j!)^2$. Conditioning costs at most a factor four. Integrating on $|t|^2=k/D$ and keeping one squared coefficient gives
\[
             \E|\ip{w(x)}{w(y)}|^2\le 4(e^5D/k)^k .
\]
For $C=\E w(x)w(x)^*$ this is $\tr(C^2)$, whereas $\tr C\ge(D/(2k))^k$. Thus $\operatorname{rank}C\ge(\tr C)^2/\tr(C^2)\ge(c_0 D/k)^k$. All the vectors are in the column space of the coefficient matrix. This proves the lemma.
\end{proof}

Use a square-root normalization of capacity,
\[
  \mathfrak c(T)=\inf_{g\in\mathrm{SL}(d,\C)^3}\frac{\norm{gT}_F}{\sqrt d}.
\]
The three matrices act on the three tensor factors. Thus $\mathfrak c(T)=0$ exactly on the null cone $\mathcal N$, the set of tensors whose special linear orbit closure contains zero. See \cite{BGO} for tensor scaling and the null cone. If $\mathfrak c(T)>0$, a subsequence of a minimizing sequence converges to a nonzero minimizer in the closure. Differentiating the squared norm along any traceless local Hermitian generator shows that every unfolding times its adjoint is scalar. Their traces agree, so common scalar normalization gives a balanced limit.

\begin{lemma}\label{lem:capapprox}
Fix $\mathfrak c(T)>0$ and $H>\mathfrak c(T)$. For $D=d^p$ there is a decomposition
\[
  T^{\otimes p}=V_p+W_p,\qquad
       \lambda(V_p)\le H^p,\quad \lambda(W_p)\le C^p,\quad
                               \operatorname{sr}(W_p)=o(D)
\]
with $C\ge H$ independent of $p$.
\end{lemma}
\begin{proof}
Choose $S=gT$ with $h=\norm S_F/\sqrt d<H$ and then $\epsilon>0$ with $he^{4\epsilon}<H$. In the first unfolding of $S^{\otimes p}$ the sum of squared singular values is $D h^{2p}$. Thus at most $D e^{-2\epsilon p}$ singular values exceed $(he^\epsilon)^p$. Discard these modes. The discarded tensor has slice rank $o(D)$ and the retained one has first unfolding norm at most $(he^\epsilon)^p$.

To undo $g$, consider each $p$-fold power of a local inverse. Only $o(D)$ of its singular values exceed $e^{\epsilon p}$. Indeed their logarithms are sums of $p$ terms sampled from a finite list with mean zero, since the determinant is one. Apply the law of large numbers to the uniform counting measure. Truncate these three inverses at the indicated level by setting the exceptional singular values to zero. Apply the three truncated maps to the retained tensor to form $V_p$. The three norms multiply in the upper bound for $\lambda$, giving $\lambda(V_p)\le H^p$. Undoing all truncations costs $o(D)$ slices. The first discarded tensor keeps this bound under local maps, and a term containing an exceptional local map has image of dimension $o(D)$ at that site. Finally $\lambda(T^{\otimes p})=\lambda(T)^p$ gives the bound on $\lambda(W_p)$.
\end{proof}

\begin{theorem}[Capacity and arithmetic slice rank]\label{thm:balanced}
Suppose $d\ge2$, $a\ge1,M\ge2$ are integers, $aZ$ is integral, $G_0$ is entrywise divisible by $M$, and $T=Z+G_0$ has $\mathfrak c(T)>0$. Then
\begin{equation}\label{eq:balanced}
           \frac{\operatorname{sr}(Z)}{d}\ge
                 \frac{\log M-\log\mathfrak c(T)}{\log(aM)} .
\end{equation}
In particular every integral $T$ outside the null cone satisfies $\mathfrak c(T)\ge1$.
\end{theorem}
\begin{proof}
Let $D=d^p$, $0<\eta<1/2$ and $k=\lfloor\kappa D\rfloor$ with sufficiently small fixed $\kappa>0$ depending on $\eta$. Put $u=\lfloor(1-\eta)k\rfloor$. For a tensor $B$ of side $D$ write $F(B)$ for the coefficient matrix of all $k$-rowed minors of $B(x)$ in the variables $x$. This is homogeneous of degree $k$ in $B$. The rank $l$ of $F(T^{\otimes p})$ satisfies
\[
                   (c_0D/k)^k\le l\le\binom Dk^2
\]
by Lemma~\ref{lem:minorimage}, since tensor powers of balanced limits are balanced limits. We use the following consequence of the monomial count in \eqref{eq:smallrank} twice. If $\operatorname{sr}(Y)=o(D)$, the sum of the coefficients through degree $u$ in $F(Y+zX)$ has rank $o(l)$. Indeed the count with $h=0$ applies to arbitrary row and column sets. Its logarithmic upper bound is $(1-\eta/2)k\log(D/k)+O(k)+o(k)$, less than $k\log(c_0 D/k)-k$ for $\kappa$ small and $p$ large.

\lead{Lower bound for an integral determinant}
Choose a nonzero $l$-rowed minor $J$ of $a^{pk}F(T^{\otimes p})$. Its entries are integral. Put $\delta_*=1-\operatorname{sr}(Z)/d$. If $\delta_*>0$ fix $0<\sigma<\delta_*$ and expand $T^{\otimes p}$. In $Y_p$ collect terms with at most $\lfloor\sigma p\rfloor$ copies of $G_0$, and put the rest in $X_p$. The same support count as in \pfref{thm:walsh} gives $\operatorname{sr}(Y_p)=o(D)$. As before $a^p Y_p$ is integral and $a^p X_p$ is divisible by $(aM)^{\lfloor\sigma p\rfloor+1}$. In $a^{pk}F(Y_p+zX_p)$ the coefficients through degree $u$ sum to an integral matrix of rank $o(l)$ and all later coefficients are divisible by $(aM)^{(\lfloor\sigma p\rfloor+1)(u+1)}$. Expand $J$ by columns at $z=1$. At least $l-o(l)$ columns in each nonzero term come from the latter part. Consequently
\[
           \liminf_p\frac{\log|J|}{pkl}\ge
                    \sigma(1-\eta)\log(aM).
\]
If $\delta_*=0$ the same assertion with $\sigma=0$ follows from integrality alone.

\lead{An independent upper bound}
Fix $H>\mathfrak c(T)$ and use Lemma~\ref{lem:capapprox}. In $F(V_p+zW_p)$ the sum of coefficients of degrees at least $k-u$ has rank $o(l)$, by the same count applied in reverse order. Thus in expanding $J$ we need at most $o(l)$ columns from this part. We need no integrality in this second splitting.

For $|z|=(H/C)^p$ and $|x_i|=1$, the contracted matrix has Frobenius norm at most $2H^p\sqrt D$. Each of its $k$-rowed minors is bounded by $(2H^p\sqrt{D/k})^k$. Extract the coefficients in $x$ by Fourier integration and apply Cauchy's estimate in $z$. After scaling by $a^{pk}$, entries of the sum of degrees $<k-u$ are bounded by
\[
          (k+1)(2\sqrt{D/k})^k(aH)^{pk}(C/H)^{p(k-u)}.
\]
For the other sum one can use the same bound replacing $k-u$ by $k$. There are at most $2^l$ column choices. Hadamard's inequality, $\log l=O_\kappa(k)$ and the bound on the number of exceptional columns give
\[
          \limsup_p\frac{\log|J|}{pkl}
                         \le\log(aH)+\eta\log(C/H) .
\]
Let $\eta\downarrow0$, then take $\sigma$ up to $\delta_*$ when positive, and $H$ down to $\mathfrak c(T)$. The constant $C$ in Lemma~\ref{lem:capapprox} was chosen independently of $\eta$. We obtain $\delta_*\log(aM)\le\log(a\mathfrak c(T))$, which proves \eqref{eq:balanced}. For the last assertion take $Z=T$, $G_0=0$ and $a=1$.
\end{proof}

\subsection{Winding numbers and the three-direction question}

The next step is analytic. We show that invertibility on a torus, with prescribed determinant winding numbers, can rule out instability in \emph{every} choice of bases. We use complex bilinear contraction $T(x)=\sum x_iT_i$.

\begin{lemma}\label{lem:inner}
Impose $m$ homogeneous complex linear equations on finitely many Taylor coefficients at zero of $d$ holomorphic functions. The equations can be satisfied by finite Blaschke products $f_1,\ldots,f_d$ of total degree at most $m$. Constants of modulus one have degree zero.
\end{lemma}
\begin{proof}
Take a polynomial $P$ of degree at most $m$ with coefficient vector on the unit sphere $S^{2m+1}$. On each of the disjoint closed disks $c_i+\overline{\mathbb D}$, $c_i=3i$ for integer $i$, take the inner factor of $P(c_i+z)$ with the outer factor positive at zero. Its degree counts roots in the open disk with multiplicity. Disjointness gives the bound on their sum.

We verify continuity even for roots on the circle or a drop in degree. For a nonzero factor $az+b$ use
\[
        B_{a,b}(z)=\frac{az+b}{H+\overline b\,a z/H},
                  \qquad H=\max(|a|,|b|).
\]
For $|a|\le |b|$ this is the constant $b/|b|$ after cancellation. For $|a|>|b|$ it has one zero in the disk and modulus one on the circle. It depends continuously on $(a,b)\ne(0,0)$ uniformly on compact subsets of the open disk. Multiplying the factor by a nonzero scalar multiplies $B_{a,b}$ by its phase.

Factor $P$ as a phase times $m$ such linear factors, including constants, divided by the norm of the resulting coefficient vector. The factors may each be taken on the unit sphere of coefficient pairs. This defines a continuous surjection from $S^1\times(S^3)^m$ to the coefficient sphere, hence a quotient map. For each disk multiply the $B_{a,b+c_i a}$ and the phase. These products are independent of the factorization by uniqueness of the roots and the phase rule. Thus they descend continuously to the coefficient sphere in the topology of uniform convergence on compact subsets. Their Taylor coefficients are continuous there, and changing $P$ to $-P$ negates each product.

Evaluating the equations gives a continuous odd map $S^{2m+1}\to\C^m$. For $m>0$ restrict to an equator $S^{2m}$ and apply Borsuk--Ulam \cite[Corollary~2B.7]{Hatcher}. The case $m=0$ is immediate.
\end{proof}

\begin{theorem}\label{thm:wind}
Suppose $\det T(x)$ is nonzero for $|x_i|=1$ and winds once around zero along each positive coordinate circle of this torus. Then $T\notin\mathcal N$. In particular this holds if
\[
                      \norm{T-\mathcal D_d}_F<1/\sqrt d .
\]
\end{theorem}
\begin{proof}
Otherwise there exist unitary $U,V,W$ such that $\widehat T=(U\otimes V\otimes W)T$ is supported on triples satisfying
\[
 A_i+B_j+C_k>0,\qquad A_i,B_j,C_k\in\Z,\qquad
                   \sum_i A_i=\sum_j B_j=\sum_k C_k=0 .
\]
Indeed take singular value decompositions of special linear maps driving $T$ to zero. Pass to a subsequence so that the three right unitary factors converge to $U,V,W$. For each nonzero coordinate in these bases the product of the three corresponding singular values tends to zero. Use negative logarithms at a common late index, approximate by rational numbers in the three zero-sum subspaces and clear denominators.

Set $a_i=A_i-\min A$, $m=\sum_i a_i=-d\min A$. Apply Lemma~\ref{lem:inner} to the $m$ conditions
\[
  [z^l]\xi_i=0\quad(0\le l<a_i),\qquad \xi=U^{-\mathsf T} f .
\]
Then $\widehat T(\xi)=VT(f)W^{\mathsf T}$. In the determinant on the left any surviving product chooses an index $i_j$ in each row and a permutation $\pi$ for the columns. Its vanishing order at zero is at least
\[
    \sum_j a_{i_j}=m+\sum_j(A_{i_j}+B_j+C_{\pi(j)})>m .
\]
The first indices may repeat. Yet along the unit circle the determinant of $T(f)$ has winding number $\sum_i\deg f_i\le m$, since the coordinate circles generate the first homology of the torus. After cancellation each $f_i$ is holomorphic near the closed disk. This contradicts the argument principle.

For the final assertion, $\mathcal D_d(x)=\operatorname{diag}(x)$ is unitary on the torus, and $\norm{(T-\mathcal D_d)(x)}_{\rm op}\le\sqrt d\,\norm{T-\mathcal D_d}_F$. The straight line homotopy stays invertible.
\end{proof}

\begin{lemma}\label{lem:endpointwind}
For $d\ge3$ the conclusion $T\notin\mathcal N$ holds also at $\norm{T-\mathcal D_d}_F=1/\sqrt d$.
\end{lemma}
\begin{proof}
Write $E=\mathcal D_d-T$ and suppose $T\in\mathcal N$. At each site some torus contraction of $T$ must be singular. Otherwise the homotopy in the preceding proof still works there, since it is invertible up to the open endpoint by the strict bound. At the first site choose such an $x$ and a unit vector $v$ with $T(x)v=0$. Then
\[
  1=\norm{E(x)v}\le\norm{E(x)}_F\le\sqrt d\,\norm E_F=1 .
\]
Equality gives $E(x)=\operatorname{diag}(x)vv^*$ and $E_{ijk}=\overline{x_i}E(x)_{jk}/d$. Thus $E$ has rank one. Applying the same equality at the third site forces all $|v_k|=1/\sqrt d$. The diagonal unitary multipliers $x_i$, $\overline{x_j}\sqrt d\,\overline{v_j}$, $\sqrt d\,v_k$ preserve $\mathcal D_d$ and send $E$ to $d^{-2}\one^{\otimes3}$. Now apply the unitary discrete Fourier transform of $\Z/d\Z$ at all three sites. The resulting tensor equals $1/\sqrt d$ on
\[
       \{(i,j,k):i+j+k=0\text{ in }\Z/d\Z\}
                           \setminus\{(0,0,0)\},
\]
and zero elsewhere. For $d>3$ scale all nonzero labels by one common positive number and all zero labels by another, making the squared entries respectively
\[
                 \frac1{d-1},\qquad \frac{d-3}{(d-1)(d-2)}
\]
on triples with one zero and with none. The second value determines the first scaling by its sixth power and then the first value determines the other scaling. Row supports in each unfolding are disjoint. The zero row has $d-1$ entries of the first kind, and each other row has two of the first and $d-2$ of the second, so all rows have norm one. For $d=3$ send the second value to zero while keeping the first at $1/2$.

This balanced limit is impossible for a tensor in $\mathcal N$. Indeed the weight description above is an equivalence by exponential scaling, so $\mathcal N$ is closed by finiteness of the possible supports and compactness of the unitary groups. It is invariant under invertible local maps. For a balanced tensor the total weight summed against squared entries in any local unitary bases is zero, excluding a strictly positive support.
\end{proof}

\begin{theorem}[Rounding with mixed directions]\label{cor:round}
Under \eqref{eq:twolimits} set $a=2^b$, $M=2^q$ for positive integers $b,q$ and $g=\gcd(b,q)$. Then
\begin{equation}\label{eq:pull}
 \alpha=\frac{\norm{\mathcal D_d-T}_F}{\sqrt d}
    \le\min\{1/d,\,2^{g/d}-1\}
 \quad\Longrightarrow\quad
      \operatorname{sr}_{\C}(Z)\ge\left\lceil\frac{dq}{b+q}\right\rceil .
\end{equation}
For $d\ge3$ one may replace $1/d$ by $\max\{1/d,1/\sqrt{13d}\}$.
\end{theorem}
\begin{proof}
The bound $\alpha\le2^{g/d}-1$ is strict here. Otherwise $u=2^{g/d}-1\in(0,1)$ has rational square because $T$ is rational. If rational, $1+u$ is a rational algebraic integer strictly between one and two. If irrational, conjugation gives $(1-u)^d=(1+u)^d$, also impossible.

For $d\ge3$ use \pfref{thm:wind} and Lemma~\ref{lem:endpointwind}, or \pfref{thm:radius} below for the additional range. Since $0<\mathfrak c(T)\le\norm T_F/\sqrt d\le1+\alpha$, \eqref{eq:balanced} gives
\[
  (b+q)\operatorname{sr}_{\C}(Z)
                    \ge d(q-\log_2(1+\alpha))>dq-g .
\]
Both the left side and $dq$ are multiples of $g$. For $d=2$ only a decomposition of length $r<d$ needs consideration. Contract an unused site with independent random signs. The expected squared Frobenius error from the corresponding signed diagonal is $d\alpha^2$, so for one choice it is at most $d\alpha^2<1$. Thus the contracted matrix $T'$ is invertible with $|\det T'|\le(1+\alpha)^d$. Since the contracted $Z$ has rank at most $r$, expansion by columns gives $(aM)^{d-r}\le|\det(aT')|$, yielding the same inequality.
\end{proof}

Pullagurla \cite[Theorem~9, (13) and Section~5, third question]{Pull} asks whether the two-direction conclusion persists for three directions. In our notation the stated window for three sites is $\alpha<\min\{1/d,(2^{g/d}-1)/\sqrt d\}$. Equation~\eqref{eq:pull} answers this question, including both endpoints and allowing a larger second upper bound.

\lead{Consequence for observations}
In both \eqref{eq:frob} and \eqref{eq:tensor-rate} the relative error is in fact $o(1/d)$, since $4e^{-2}<1$, $4/9<1$ and $4q^{32}<1$ for the tree bound $q$ used there. Thus for either family, if
\[
             \frac{\norm{\mathcal T-Z-G_0}_F}{\sqrt d}
                          \le\frac{\log 2-\epsilon}{d}
        \qquad(0<\epsilon<\log 2),
\]
the same rounded lower bound holds for every sufficiently large $d$, uniformly in $b,q\ge1$. Indeed $2^{g/d}-1\ge(\log 2)/d$. In particular the maximum cost of $s$ wire products is at least $\Delta_S\log_2(\lceil dq/(b+q)\rceil/s)$ by Corollary~\ref{cor:walsh}.

\section{Simultaneous comparison and observations of higher order}\label{sec:higher}
\subsection{Several moduli and higher order tensors}\label{sub:adelic}

For rational tensors the simultaneous comparison is the uniform-marginal case of the height inequality of Yan and Gan \cite[Proposition~2.1 and Theorem~5.1]{YG}. We spell out the normalization below. We give two proofs that work over number fields. For three sites we use just the preceding minors. A geometric slope theorem of Chen and Yuan \cite[Theorem~6.2]{CY} gives a shorter route and allows more sites. Thus the capacity comparison below also follows from their theorem. The analytic passage from proximity to the diagonal to semistability, and the bound \eqref{eq:arank} without semistability, are separate steps.

This is related to the use of one archimedean bound for several finite places in \cite[Theorem~1.3]{Adel}. That theorem uses a geometric functional and probability laws of local functionals for placed tensors. Here we use local basis changes, weights on indices and the infimum of the Frobenius norm over determinant-one local maps, divided by $\sqrt d$, under a semistability hypothesis. For the invariant-theoretic interpretation of heights see \cite{Mac}.

Let $K$ be a number field and $T$ an order-$h$ tensor in $(\mathcal O_K^d)^{\otimes h}$ with $d\ge2$ and $h\ge3$. For every complex embedding $\iota$ suppose $T^\iota$ is semistable, meaning that $\mathfrak c_h(T^\iota)>0$, with $h$ special linear factors in the definition of $\mathfrak c$. Fix finitely many finite places $v$, with integer valuation $\nu_v$, residue cardinality $N_v$ and $\nu_v(0)=+\infty$. Normalize $\nu_v(\pi_v)=1$ for a uniformizer $\pi_v$. At each $v$ take $T'=(\bigotimes_{j=1}^h U_{j,v})T$ with $U_{j,v}\in{\rm GL}_d(\mathcal O_{K_v})$. For this array choose nonnegative integer weights $b_{v,j,i}$ and $w_v$ satisfying
\begin{equation}\label{eq:place}
      \nu_v(T'_{i_1\ldots i_h})+\sum_{j=1}^h b_{v,j,i_j}\ge w_v,
       \qquad t_v=w_v-\frac1d\sum_{j,i} b_{v,j,i}.
\end{equation}

\begin{theorem}\label{thm:adelic}
With the above notation,
\begin{equation}\label{eq:adbound}
            \sum_v t_v\log N_v\le
                        \sum_{\iota:K\hookrightarrow\C}
                                     \log\mathfrak c_h(T^\iota).
\end{equation}
Both members scale by the extension degree under base change with the weights multiplied by the local ramification indices. The diagonal tensor gives equality for zero weights.
\end{theorem}
\begin{proof}[Direct proof for $h=3$]
Drop terms with $t_v\le0$. Use $D=d^p,k,l,u$ and the coefficient matrix of \pfref{thm:balanced}. Its rank is unchanged under a field embedding. Choose one nonzero $l$-rowed minor $J$ of $F(T^{\otimes p})$ over $K$ in the original bases. It is an algebraic integer. For each $\iota$ the upper bound in that proof applies to $\iota J$ with $a=1$. Fix $H_\iota>\mathfrak c_3(T^\iota)$ there.

At a chosen place use the bases of \eqref{eq:place}. Set $\bar b_j=d^{-1}\sum_i b_{v,j,i}$ and fix $0<\epsilon<t_v$. In any site $j$ only $o(D)$ strings of length $p$ have total weight above $p(\bar b_j+\epsilon/3)$. Retain in $Y$ the coordinates meeting any such string, and put the rest in $X$. Then $Y$ has slice rank $o(D)$ over the completion and every coefficient of $X$ has valuation at least $p(t_v-\epsilon)$. These statements persist on changing back, and both tensors remain integral at $v$.

The monomial count is algebraic over the local field. The lower bound argument for the same $J$ gives
\[
             \liminf_p\frac{\nu_v(J)}{pkl}
                     \ge(1-\eta)(t_v-\epsilon).
\]
Use $\sum_v\nu_v(J)\log N_v\le\sum_\iota\log|\iota J|$ over the chosen places. Divide by $pkl$, take limits first in $p$, then let $\eta,\epsilon$ tend to zero and the $H_\iota$ decrease to the capacities.
\end{proof}

\begin{proof}[Proof for any $h$ using the geometric slope inequality]
The base change assertion follows from $\sum_{u|v}e_{u/v}f_{u/v}=[K':K]$ for each finite place $v$. We may therefore adjoin $\sqrt{-1}$ so there are no real places. In sums over all places we count both members of conjugate pairs and at a finite place use $\log|x|_v=-\nu_v(x)\log N_v$. This writes the product formula with no additional weights. For normalized slopes give each such summand mass $1/[K:\Q]$.

Write $E_j=K^d$. Regard $T$ as a map $E_1^*\to\bigotimes_{j>1}E_j$ with image $V$. Its rank is $d$, since otherwise a determinant-one scaling on the first factor alone drives it to zero. Write $z(T)$ for the wedge of its $d$ columns. This vector is semistable for the product of the special linear groups at the remaining sites. Indeed, if those groups could drive its norm to zero at a complex embedding, the product of the $d$ singular values of the matrix would tend to zero. For each matrix a determinant-one transformation on the first site makes all singular values equal to their geometric mean. This contradicts semistability of $T^\iota$. The equivalence with the invariant-polynomial criterion over the algebraic closure is recalled in \cite[Section~6, before Theorem~6.2]{CY}.

At each place choose invertible local maps $A_{j,v}$, the identity at almost all finite places and conjugate at conjugate embeddings. For $j>1$ give $E_j$ the norms obtained by applying $A_{j,v}$ and then taking the Euclidean or finite-place supremum norm. The induced norm on the determinant of $V$ is the Euclidean or supremum norm of the exterior coordinates in the transformed bases. At finite places this follows by diagonal reduction over the valuation ring. These are Hermitian adelic bundles over a number field with the induced norms on $V$. Put $A_v=\bigotimes_j A_{j,v}$. The inequality $\widehat\mu(V)\le\sum_{j>1}\widehat\mu(E_j)$ of \cite[Theorem~6.2]{CY} gives
\begin{equation}\label{eq:slope}
      \sum_v\log\norm{z(A_vT)}_v
                     \ge\sum_v\sum_j\log|\det A_{j,v}|_v .
\end{equation}
In fact all these bundles have rank $d$. Multiplication by $-d[K:\Q]$ changes slopes to sums of log determinant norms. The first map multiplies the wedge by $\det A_{1,v}$, which adds the same term to both sides.

At a selected finite place take the basis change from \eqref{eq:place} followed by diagonal multiplication by the uniformizer to the listed powers. Then $\log\norm{z(A_vT)}_v\le-dw_v\log N_v$ by expansion of minors. At all other finite places use the identity and integrality. At infinity use determinant-one maps and
\[
           \norm{z(A_vT)}_v\le(\norm{A_vT}_F/\sqrt d)^d
\]
by the arithmetic--geometric mean inequality. Take infima at infinity in \eqref{eq:slope}. Conjugate embeddings have equal infima. This proves \eqref{eq:adbound}. For the diagonal tensor every local special linear change leaves its norm at least $\sqrt d$. To see this, write each map as a unitary times the exponential of a traceless Hermitian matrix and vary all exponents along a common ray. The squared norm is convex with derivative zero at the origin. This checks equality.
\end{proof}

\lead{Comparison with the common-marginal inequality}
For $T$ over $\Q$ take all targets $p_j=(1/d,\ldots,1/d)$ in \cite{YG}. In their notation the archimedean cost is
\[
             \Gamma_\infty(T,p)=-\log\big(\sqrt d\,\mathfrak c_h(T)\big).
\]
Indeed their scaling problem \cite[formula (2.1)]{YG} maximizes the sum of log absolute determinants divided by $d$ with transformed Frobenius norm at most one. Factor out the determinants for one inequality and normalize a minimizing sequence of special linear maps for the other. The unitary factors are allowed by singular value decomposition. At a prime $\ell$, writing $v_\ell(\ell)=1$, their formula in the proof of Corollary~6.1 tests
\[
       \min_i v_\ell\big(((\bigotimes_j A_j)T)_i\big)
           -\frac1d\sum_j v_\ell(\det A_j)\le\Gamma_\ell(T,p).
\]
Taking the bases and diagonal powers in \eqref{eq:place} gives at least $t_v/e_v$, where $e_v=\nu_v(\ell)$. For certificates over an extension average these lower bounds at $\ell$ with weights $e_v f_v/[K:\Q]$, $f_v$ the residue degree. The entropy term $-\tfrac12\log d$ in \cite[Theorem~5.1]{YG} cancels the normalization above. This proves \eqref{eq:adbound} for rational integer tensors, including the comparison used for the next corollary. We use \eqref{eq:adbound} as a tool and make no priority claim for the height inequality.

\begin{corollary}\label{cor:sim}
Let $T\in(\Z^d)^{\otimes h}$ be semistable, with $h\ge3$, $d\ge2$. For pairwise coprime integers $L_\nu\ge2$ let $B_\nu$ be any integral tensors congruent to $T$ modulo $L_\nu$. Put $r_\nu=\operatorname{sr}_{\C}(B_\nu)$ with all $h$ slice directions allowed. Then
\begin{equation}\label{eq:sim}
              \sum_\nu(1-r_\nu/d)\log L_\nu
                        \le\log\mathfrak c_h(T).
\end{equation}
When $L_\nu$ is prime one may instead take $r_\nu$ to be the slice rank of the reduction over the algebraic closure of its residue field.
\end{corollary}
\begin{proof}
It suffices to treat a finite list. Slice decompositions over $\C$ exist over a common number field by the weak Nullstellensatz applied to their coefficient equations. At $v$ above a prime dividing $L_\nu$, take bases adapted to the spans of the single-site vectors. This can be done over the valuation ring, since the intersection of each span with the standard lattice is saturated and hence a direct summand. In the adapted coordinates every entry of $B_\nu$ outside the corresponding slices vanishes. Put $w_v=\nu_v(L_\nu)$ and give every selected coordinate weight $w_v$, all others zero. This satisfies \eqref{eq:place} for $T$ and $t_v\ge(1-r_\nu/d)w_v$.

For reduction modulo a prime $p$, the decomposition uses a finite field $\mathbb F_{p^f}$. Enlarge $K$ by adjoining roots of unity of order $p^f-1$, so each residue field above $p$ contains $\mathbb F_{p^f}$. Take adapted bases there and lift the basis matrices to matrices invertible over the valuation ring. In case of ramification one needs divisibility by $p$ itself. At a place above $p$ do this lifting already in the unramified subextension of the local field with the required residue field. Then entries vanishing after reduction are divisible by $p$, even after extension. Now apply \eqref{eq:adbound} and $\sum_{v|L_\nu}\nu_v(L_\nu)\log N_v=[K:\Q]\log L_\nu$.
\end{proof}

In particular \eqref{eq:balanced} holds at every order $h\ge3$ outside the null cone. Apply \eqref{eq:sim} to $aT$, $aZ$ and $L_1=aM$, using $\mathfrak c_h(aT)=a\mathfrak c_h(T)$. For different moduli the decompositions in \eqref{eq:sim} may use different directions.

\begin{corollary}[All slice directions]\label{cor:allh}
For $h\ge4$ let $T=Z+G_0$ have order $h$, $2^b Z\in(\Z^d)^{\otimes h}$ and $G_0\in 2^q(\Z^d)^{\otimes h}$, where $b,q\ge1$ are integers. Write $\mathcal D_{d,h}=\sum_i e_i^{\otimes h}$ for $d\ge2$ and $g=\gcd(b,q)$. Then
\[
  \frac{\norm{\mathcal D_{d,h}-T}_F}{\sqrt d}
       \le\min\{u_{d,h},\,2^{g/d}-1\}
       \quad\Longrightarrow\quad
      \operatorname{sr}_{\C}(Z)\ge\left\lceil\frac{dq}{b+q}\right\rceil .
\]
\end{corollary}
\begin{proof}
By the preceding corollary and the rounding argument of \pfref{cor:round} we need only prove semistability. For $\norm{\mathcal D_{d,h}-T}_F\le(\sqrt2-1)/\sqrt h$ this follows from Proposition~\ref{prop:allradius}. We treat the other window. Put $E=\mathcal D_{d,h}-T$. Contract the first $h-2$ indices with $h-2$ independent torus variables. The contraction of $\mathcal D_{d,h}$ is diagonal unitary. If $d^{(h-2)/2}\norm E_F<1$ the same homotopy as in \pfref{thm:wind} works. Indeed a null-cone support would have integral weights of zero sum at each site. Apply Lemma~\ref{lem:inner} separately at each contracted site with its own weight list, using the same disk variable. If $m$ is the total number of imposed conditions, each nonzero determinant product has vanishing order strictly larger than $m$, since the last two site weights each sum to zero. The diagonal winding is the sum of all the degrees, at most $m$. This contradiction works for any choice of the contracted sites.

At equality assume instability. For each choice of sites some contraction is singular. Equality in the contraction bound, as in Lemma~\ref{lem:endpointwind}, forces $E$ to be a product tensor, flat in every contracted site, with a rank-one matrix at the remaining pair. Varying the choice shows that all factors are flat. Write $E_{i_1\ldots i_h}=d^{1-h}\prod_j u_{j,i_j}$ with all $|u_{j,i}|=1$. At a singular contraction in the first $h-2$ sites equality forces the contracting vectors to be the conjugate phases up to constants. Cancel these constants. After dividing the contracted $T$ on the left by its diagonal unitary target, singularity gives
\[
                        1=d^{-1}\sum_i\prod_j u_{j,i}.
\]
Hence every product in the sum is one. Diagonal phases preserving the target send $E$ to $d^{1-h}\one^{\otimes h}$. Fourier transformation gives constant nonzero entries on the tuples of sum zero in $\Z/d\Z$ except the origin, and zero elsewhere.

This support carries a probability with uniform one-site marginals. Randomly permute the sites and choose a random number $k$ of nonzero labels with mean $h(1-1/d)$. For even $h$ mix $k=2,h$, filling the nonzero positions with pairs $(x,-x)$ for uniform nonzero $x$. For odd $h$ and $d=2$ mix $2,h-1$ instead. For odd $h$ and $d\ge3$ mix $2,h$, using for $k=h$ one triple uniform on nonzero labels with sum zero, and pairs for the rest. The triple has uniform nonzero marginals since each nonzero first entry has exactly $d-2$ completions. All the indicated means lie in the stated intervals.

The expected log multiplier under this probability is zero for every positive diagonal special linear scaling. Thus at least one entry keeps its original size or increases. Minimize the norm over the closure of this diagonal orbit. The minimum is positive, and differentiation gives equal row norms in each unfolding. Distinct rows have disjoint support by the sum constraint. This gives a balanced limit, contradicting instability as before.
\end{proof}

\subsection{A stable rank bound without semistability}\label{sub:stableheight}

The nonuniform targets of Yan and Gan have a further application. Neither the original tensor nor its reductions need be semistable. The result strengthens \eqref{eq:arank} and works in every order. The proof of \pfref{thm:walsh} is independent of the height theorem.

In a product basis a fractional cover of a tensor $X$ consists of numbers $x_{j,i}\ge0$ such that $\sum_jx_{j,i_j}\ge1$ at every nonzero entry. Denote the minimum of $\sum_{j,i}x_{j,i}$ over covers and product bases by $s(X)$, over the algebraic closure of the ground field. This is Derksen's $G$-stable rank with unit weights \cite[Corollary~4.2 and Theorems~2.5, 4.4]{Der}. Over perfect fields this value is invariant under field extensions. We use $s(0)=0$. There are finitely many possible supports and one can use rational optimal weights. A basis adapted to a slice decomposition gives a cover with weights zero and one, so $s(X)\le\operatorname{sr}(X)$. Every nonzero tensor has $s(X)\ge1$.

\begin{theorem}[Loss of stable rank at several moduli]\label{thm:stableheight}
Let $X$ be a nonzero integer tensor of order $h\ge2$ of arbitrary side lengths. For pairwise coprime integers $L_\nu\ge2$ take integer tensors $Y_\nu\equiv X\bmod L_\nu$ and put $r_\nu=s(Y_\nu)$ in characteristic zero. At a prime modulus one may use $r_\nu=s(X\bmod L_\nu)$ in the residue characteristic instead. For each $0<\sigma\le s(X)$ put $u=\sigma-\lfloor\sigma\rfloor$. With $0\log0=0$,
\begin{equation}\label{eq:stableheight}
       \sum_\nu(\sigma-r_\nu)_+\log L_\nu
            \le \frac{\sigma}{2}\log\frac{\norm X_F^2}{\sigma}
                     +\frac{u}{2}\log u .
\end{equation}
\end{theorem}
\begin{proof}
Since $s(X)$ is at most every side length, on each site take the decreasing probability vector $p_j$ with $\lfloor\sigma\rfloor$ entries $1/\sigma$, one more entry $u/\sigma$ if $u>0$, and zeros elsewhere. For $\sigma<1$ this gives one unit mass. A probability vector is majorized by $p_j$ precisely when each atom is at most $1/\sigma$, as seen by summing its largest coordinates. All targets have entropy
\[
                    H(p_j)=\log\sigma-(u/\sigma)\log u .
\]

In every unitary product basis the dual of the cover linear program gives weights of total mass at least $\sigma$ on the support of $X$, with each single-site coordinate receiving mass at most one. After normalization this is an admissible probability law for the marginal constraints. The same law remains admissible in a neighbourhood of this basis since its finite support persists. Its cost $\frac12\sum P(i)\log(P(i)/|X_i'|^2)$ in the new coordinates $X'$ is locally bounded. By compactness of the product of the unitary groups, the archimedean cost $\Gamma_\infty(X,p)$, a supremum of infima, is finite. Relative entropy with respect to the law $|X_i'|^2/\norm X_F^2$ gives the lower bound
\[
                        \Gamma_\infty(X,p)\ge-\log\norm X_F .
\]

At $\ell\mid L_\nu$ choose a product basis over the valuation ring such that all entries of $X$ of valuation less than $v_\ell(L_\nu)$ have a fractional cover at cost $r_\nu$. Here is the construction. In characteristic zero realize a minimizing support for $Y_\nu$ over a number field, by the weak Nullstellensatz with basis determinants inverted. At each site order basis vectors by decreasing cover weight and keep the flag of their successive spans. After passage to a finite local extension intersect the flag with the standard lattice. These intersections are saturated and admit a common adapted lattice basis, since the successive quotients are free over a discrete valuation ring. An old vector with index $i$ expands only into new vectors with indices at most $i$. Thus the same weights cover $Y_\nu$ in the new basis. The basis change is integral in both directions, so an uncovered entry of $X$ is divisible by $L_\nu$. For a residue-field cover at a prime modulus use the unramified lift as in Corollary~\ref{cor:sim}.

Under any admissible probability law the covered entries have mass at most $\E\sum_j x_{j,i_j}\le r_\nu/\sigma$. Thus the expected valuation in this basis is at least $(1-r_\nu/\sigma)_+v_\ell(L_\nu)$. The local cost $\Gamma_\ell(X,p)$, the supremum over integral product bases of the minimum expected valuation, satisfies the same bound. At other primes use nonnegativity. The common-marginal inequality \cite[Theorem~5.1]{YG} yields
\[
  -\log\norm X_F+\sum_\nu (1-r_\nu/\sigma)_+\log L_\nu
         \le \Gamma_\infty(X,p)+\sum_\ell\Gamma_\ell(X,p)\log\ell
         \le-\tfrac12 H(p_1).
\]
Multiplication by $\sigma$ proves \eqref{eq:stableheight}. Infinite lists follow by finite partial sums.
\end{proof}

\begin{corollary}[Approximation of a balanced target]\label{cor:stableapprox}
Let $H$ have order $h\ge2$ and side lengths $d$, with orthonormal rows in every unfolding. Let $a\ge1,M\ge2$ be integers, $aZ$ integral, $G_0$ entrywise in $M\Z$, and $T=Z+G_0$. Suppose $\alpha=\norm{H-T}_F/\sqrt d<1$. Put $m_1=\norm T_F^2/d$, $\kappa=|\ip H T|^2/(d\norm T_F^2)$ and $u=\kappa d-\lfloor\kappa d\rfloor$. Then
\begin{align}
  \frac{\operatorname{sr}_{\C}(Z)}d\log(aM)\ \ge\
    \frac{s(Z)}d\log(aM)
     &\ge\kappa\log M-\frac{\kappa}{2}\log\frac{m_1}{\kappa}
                                   -\frac{u\log u}{2d}\label{eq:stabapp}\\
     &\ge(1-\alpha^2)\log M-\log(1+\alpha).\notag
\end{align}
\end{corollary}
\begin{proof}
We claim $s(T)\ge\kappa d$. In a minimizing basis, order by decreasing weights and apply Gram--Schmidt in this order at each site. As in the flag argument, the same cover remains valid. In these orthonormal bases, on the support $S$ of $T$, Cauchy--Schwarz gives
\[
       \kappa d\le\sum_{i\in S}|H_i|^2
       \le\sum_i |H_i|^2\sum_j x_{j,i_j}=\sum_{j,l}x_{j,l}=s(T).
\]
The equality uses the row norms, unchanged by local unitaries. Apply \eqref{eq:stableheight} to $X=aT$, $Y=aZ$, $L=aM$, $\sigma=\kappa d$. Rearrangement gives \eqref{eq:stabapp}. Finally $1-\kappa\le\alpha^2$ by orthogonal projection,
\[
       \kappa\log(m_1/\kappa)\le\log(m_1+1-\kappa)
                        \le 2\log(1+\alpha).
\]
The first inequality is concavity. For the second use $m_1\le(1+\alpha)^2$ together with $1-\kappa\le(1+\alpha)^2-m_1$ as at the end of the proof of \pfref{thm:walsh}, replacing $c$ there by $\Ree\ip H T/d$ and using $|\ip H T|\ge\Ree\ip H T$.
\end{proof}

The argument for \eqref{eq:balanced} also applies to fractional covers. In the proof of Corollary~\ref{cor:sim} use the adapted flags above. Enlarge the field by adjoining $L_\nu^{1/m}$ with $m$ a common denominator of the weights. Then $w_v=\nu_v(L_\nu)$ is divisible by $m$. Use $b_{v,j,i}=w_v x_{j,i}$ in \eqref{eq:place} to obtain \eqref{eq:sim} with $r_\nu$ replaced by stable rank. For a prime use the unramified basis before adjoining roots.

\subsection{Ordered observations at more than three times}\label{sub:higher}

We now realize the higher order targets above by the same rotation average. At four times even centred observations can give a product of two pair correlations when the middle gap tends to infinity. To remove such terms put $\Pi u=\int u\,dm$, $D_n=P^n-\Pi$ and $b_h=\int f^h\,dm$. With all $n_j\ge1$ put
\[
 \begin{split}
 C_{\boldsymbol i}(\boldsymbol n)
   &=b_h^{-1}\int H_{i_1}D_{n_1}\big(H_{i_2}D_{n_2}
                (\,\cdots D_{n_{h-1}}H_{i_h})\big)\,dm,\\
 \mathcal T^{(h)}_{\boldsymbol i}
   &=\lambda^{1-h}\sum_{\boldsymbol n} C_{\boldsymbol i}(\boldsymbol n).
 \end{split}
\]
Expanding at the gaps gives the interval-partition formula for the Boolean cumulant divided by $b_h$. Each chosen $\Pi$ cuts one gap and contributes a minus sign. Each block gives a joint moment by the Markov property. See \cite[Section~4.6]{Leh} for the inversion on interval partitions. At $h=3$ each proper cut produces a singleton, so $\mathcal T^{(3)}=\mathcal T$ exactly.

\begin{theorem}\label{thm:higher}
For every dense pair and fixed $h\ge3$ the series is absolutely convergent. For fixed centres
\[
 \lim_{r\downarrow0}\mathcal T^{(h)}_{\boldsymbol i}
           =\prod_{j=1}^{h-1}
                      \frac{U_+(g_{i_{j+1}}g_{i_j}^{-1})}{\lambda}.
\]
Write $t_{h,r}$ for any diagonal entry. Fix an integer $h_0\ge3$ and $\epsilon>0$. For $d=2^m$, $r=d^{-(h_0+1+\epsilon)/6}$ one can take a common family of disjoint balls with word centres of length $O(m^2)$ so that for $3\le h\le h_0$
\begin{equation}\label{eq:htensor}
   \frac{\norm{\mathcal T^{(h)}/t_{h,r}-\mathcal D_{d,h}}_F}{\sqrt d}
                              =o(d^{-(h-1)/2}).
\end{equation}
Under $\Sep(a)$ one can omit division by $t_{h,r}$, taking word length $h_0m$ and radius $\exp(-C m^a)$.
\end{theorem}
\begin{proof}
Replace $f_i$ by $\phi_i=r^{3/2}f_i$ throughout numerator and denominator. Then $r^{3h/2}b_h\asymp_h r^3$. Both $\phi_i$ and its centred version have $L^1$ norm $O(r^3)$, bounded supremum norm and Lipschitz constant $O(1/r)$. All inner expressions starting at a multiplication have these bounds with constants depending on $h$, since $P^n$ contracts the supremum norm and the Lipschitz seminorm.

Take a largest gap $n$. By \pfref{thm:transport} set $\rho=C e^{-c\sqrt n}$ so that from any starting point the position after $n$ steps couples to Haar within $\rho$. Applying $D_n$ to the next expression gives a supremum bound $O_h(\rho/r)$ by Lipschitz continuity. A second bound is $O_h(r^3+\rho^3)$, since the expression is bounded by $C_h(\one_{B_r(g_i)}+r^3)$ and the ball probability is $O((r+\rho)^3)$. Splitting at $r=\rho^{1/4}$, and using the first factor in $L^1$, gives
\begin{equation}\label{eq:htail}
                 |C_{\boldsymbol i}(\boldsymbol n)|
                       \le C_h e^{-c_h\sqrt{\max_j n_j}} .
\end{equation}
This is summable uniformly in centres and radii. For fixed gaps, replacing the centred functions by $\phi_i$ in the expansion and keeping only the term without cuts incurs $O_h(r^3)$ after normalization. Indeed each removed mean gives $O(r^3)$ and each nonempty remaining block gives $O_h(r^3)$ by stationarity. Every discarded term has at least two such factors. For small $r$ the uncentred observations overlap only when successive increments send each centre exactly to the next. In that case the common radial profile integrates to the denominator. The increments are independent and their laws symmetric. Dominated convergence proves the limit. Right translation makes $t_{h,r}$ independent of the centre, so $t_{h,r}\to1$.

\lead{A common family}
Use the very same centres as in \pfref{thm:pack}. We claim that for every fixed $h\ge3$ they satisfy
\begin{equation}\label{eq:htrow}
 \max_{j,k}
   \left(\sum_{\substack{i_j=k\\\boldsymbol i\ne(k,\ldots,k)}}
     |\mathcal T^{(h)}_{\boldsymbol i}|^2\right)^{1/2}
                      \le C_h a_*\Lambda .
\end{equation}
Keep the cutoffs $T\le N$ in that proof and take $N_h=\lceil A_h N\rceil$ with $A_h$ sufficiently large. At times above $N_h$ the transport distance is at most $r^{3h+4}$ by \eqref{eq:mixupper} and \eqref{eq:relative}. Applying the Lipschitz bound at a largest gap as above gives $O_h(r^{3h+3})$ per summand if that gap exceeds $N_h$. Its geometric mean with \eqref{eq:htail} sums to $O_h(r^{(3h+3)/2})$ per entry. A section with one fixed label has at most $d^{h-1}$ entries. Its tail has norm $O_h(r^3)$ since $d\le r^{-3}$.

Let $B_{ik}=K_{ik}((h-1)N_h)$ with the symmetric overlap kernel of \pfref{thm:pack}. Its row and column $\ell^2$ norms are uniformly bounded, and those off the diagonal are $O_h(a_*\Lambda)$. Indeed through time $T$ use \eqref{eq:packingrow} even in $\ell^1$ off the diagonal. From $T+1$ to $N$, at each time $n$ the row sum of the overlap probabilities is bounded, since any point is in at most a bounded number of the doubled balls by disjointness and volume comparison. The row $\ell^2$ norm is thus $O((p_n^{\rm loc})^{1/2})$. Use \eqref{eq:middle} and sum. After $N$ use \eqref{eq:uniformball}, at total cost $O_h(\sqrt d\,N r^3)=O_h(a_*\Lambda)$ as in the proof of \eqref{eq:packing}. The diagonal sum is bounded by the same ball estimates.

Expand with all gaps at most $N_h$. The absolute sum of uncentred terms without cuts is bounded entrywise by $C_h\prod_{j<h}B_{i_ji_{j+1}}$. The first visit provides the $r^3$ cancelled by the denominator. Every further visit requires its increment to bring the two centres within $2r$, and increments in disjoint gaps are independent. In each nonconstant tuple mark one adjacent change of label. From both ends sum the squares of the products towards the fixed index, using the off-diagonal row or column bound at the marked step. This gives \eqref{eq:htrow} for these terms.

In a correction term let $u$ labels be replaced by means, and let $v$ nonempty blocks remain after cuts and these deletions. Set $l=u+v\ge2$. Each nonempty block costs $O_h(r^3)$ at its first visit and each deleted label costs $O(r^3)$. There are $h-l$ transitions between retained labels inside blocks. Each combines a disjoint group of original gaps. After their combined lengths are specified, at most $N_h^{l-1}$ choices of the original gaps remain, since one in each group is determined by the others. Sum over the combined lengths using $B$ on each transition. With one index fixed, each free block costs $O_h(\sqrt d)$ in $\ell^2$, by the same summation from the ends, and each free deleted label costs $\sqrt d$. The block or deleted label containing the fixed index costs $O_h(1)$. Including the denominator gives a section norm at most
\[
           C_h(\sqrt d\,N_h r^3)^{l-1}\lesssim_h a_*\Lambda ,
\]
as $a_*\Lambda\lesssim a_* U^2$ is bounded. There are finitely many patterns for fixed $h$. This proves \eqref{eq:htrow}. Summing the squared estimate over the fixed label and dividing by $d$ proves \eqref{eq:htensor} at the stated radii, since $a_*=d^{-(h_0-1+\epsilon)/2}$ and $\Lambda=O((1+\log d)^2)$.

\lead{Shorter words under separation}
Use $g_i=u_i^{h_0}$ for all positive words $u_i$ of length $m$ and put $N=\lceil A m\rceil$. Distinct centres have word distance at least $2(h_0-1)m+2$. Choose $A$ large, then $C$ large in the radius so that distinct reduced words of length at most $2N+2h_0m$ are farther than $4r$ from one another. Up to gap $N$ the uncentred calculation is now exact, apart from truncating the tree sums. The relative contribution of centering and cuts is at most $C_h d^{(h-1)/2}N^{h-1}r^3$.

For a largest gap $n>N$, every ball of radius $r$ has probability at most $q_{\rm tr}^N$ at time $N$ from any start by separation and \eqref{eq:tree}, where $q_{\rm tr}=(2+\sqrt3)/4$. The same holds at time $n$ by conditioning. Hence the largest-gap argument gives a second bound $C_h(q_{\rm tr}^N+r^3)$ for the summand. Take its geometric mean with \eqref{eq:htail} and sum. The tail is $O_h(q_{\rm tr}^{N/2}+r^{3/2})$ per entry. The truncated tree products have truncation error $O_h(q_{\rm tr}^N)$, and each off-diagonal limiting product is $O_h(3^{-2(h_0-1)m})$. These errors are $o(d^{-(h-1)})$ per entry with the indicated choices, proving the claim.
\end{proof}

\lead{Uniform precision for the observations}
To finish \pfref{I} take $Y_h=\mathcal T^{(h)}/t_{h,r}$ in \eqref{eq:htensor}. In fact it suffices to have $\eta_h=\norm{Y_h-\mathcal D_{d,h}}_F/\sqrt d=o(1/d)$, uniformly for $3\le h\le h_0$. By \eqref{eq:htrow} one may therefore also take
\[
                        r^3=d^{-2}(\log d)^{-2-\epsilon}
                                \qquad(\epsilon>0).
\]
Fix $0<\xi<(\sqrt2-1)/\sqrt{h_0}$ and put $x=\min\{g\log(2)/d,\xi/\sqrt d\}$ with $g=\gcd(b,q)$. If $T=Z+G_0$ satisfies $\norm{Y_h-T}_F/\sqrt d\le x$, then $\norm{T-\mathcal D_{d,h}}_F\le\sqrt d(x+\eta_h)<(\sqrt2-1)/\sqrt{h_0}$ for all sufficiently large $d$. Thus $T$ is semistable by Proposition~\ref{prop:allradius}. Since the diagonal of $Y_h$ is exactly one, its residual is orthogonal to the target, so
\[
     \mathfrak c_h(T)\le\frac{\norm T_F}{\sqrt d}
       \le\sqrt{1+\eta_h^2}+x\le1+\tfrac12\eta_h^2+x
                           <e^{g\log(2)/d}=2^{g/d}.
\]
The strict inequality uses $\eta_h^2=o(d^{-2})$ and the quadratic term of the exponential. The rounding argument of \pfref{cor:round} now applies in every order. The tolerance $x$ is at least $(\log 2)/d$ for large $d$, uniformly in $b,q\ge1$. For the diagonal tensor itself the larger radius in \pfref{I} at three sites follows by using Proposition~\ref{prop:allradius} in the same rounding proof.

\subsection{Reading word separation from one order}

\begin{corollary}\label{cor:hsep}
For every fixed $h\ge3$, centres with $\norm{\mathcal T^{(h)}-\mathcal D_{d,h}}_F/\sqrt d\to0$ exist if and only if $dr^3\to0$. Moreover condition (2) of \pfref{thm:tensorsep} can be replaced by the existence of centres such that
\[
  \frac{\norm{(\lambda/2)^{h-1}\mathcal T^{(h)}
                          -\mathcal D_{d,h}}_F}{\sqrt d}
                         =O(\exp(-c L^{1/a}))
\]
for some $c>0$. The centres for sufficiency may be chosen independently of the fixed order.
\end{corollary}
\begin{proof}
Set $J=\lceil A_h(1+L)^2\rceil$ with $A_h$ sufficiently large. Per entry the total error from truncating all gaps at $J$, discarding cuts and removing centering is $O_h(\zeta_h)$, where $\zeta_h=r^3(1+L)^{2h-2}$. Indeed \eqref{eq:htail} controls the tail by $O_h(r^3)$, and each correction at fixed gaps is $O_h(r^3)$ as before. Write
\[
      S=\sum_{s=1}^J P^s=\lambda_J I+W,\qquad
      \lambda_J=\sum_{s=1}^J p_s^\Gamma,\quad R=Wf,\quad X=\ip Rf .
\]
Here $W$ has a nonnegative symmetric kernel. Equations \eqref{eq:env}, \eqref{eq:exact}, \eqref{eq:uniformball} and \eqref{eq:packtail} give $\lambda-\lambda_J=O_h(r^3)$, $\norm{Sf}_\infty\lesssim_h r^{-3/2}$ and $X=M_1(h_{f_r})-G_1^\Gamma+O_h(\zeta_h)$. For the last estimate use $J\ge N$ and positivity for the centred tail and note that $J b^2=O_h(\zeta_h)$.

On the diagonal the uncentred integral is a chain with $h$ copies of $f$ and $h-1$ operators $S$. The term using only $\lambda_J I$ gives $\lambda_J^{h-1}b_h$. Bound the other terms above by marking one $W$ and replacing the remaining edges by $S$. Integrating from both ends gives at most $(h-1)\norm{Sf}_\infty^{h-2}X$. Keeping $W$ only on the two outer edges gives the lower bound $\lambda_J^{h-3}\int f^{h-2}R^2\,dm$. With $u=r^{3/2}f$, $v=r^{3/2}R$, $d\sigma=r^{-3}\one_{B_r}\,dm$ and $p=\max(2,h-2)$ one has $X=\int uv\,d\sigma$ and $u^{h-2}v^2\gtrsim_h(uv)^p$ by uniform boundedness. H\"older's inequality and $\sigma(G)\asymp1$ now give
\[
  c_h|M_1(h_{f_r})-G_1^\Gamma|^p-C_h\zeta_h
   \le t_{h,r}-1\le C_h|M_1(h_{f_r})-G_1^\Gamma|+C_h\zeta_h.
\]
Thus the free normalization forces $\lambda=2$ if its error tends to zero, hence freeness. Its diagonal has the required rate exactly when the tent has that rate, which characterizes $\Sep(a)$ by Theorems~\ref{B} and~\ref{C}.

Off the diagonal, if $d(wg_i,g_k)\le r/4$ and $i\ne k$, keep visits to $w$ in the first gap and a single holding step in each other gap. The inner-ball bound gives
\[
              \mathcal T^{(h)}_{ik\cdots k}
               \ge c_h\sum_{s=1}^J p_s^\Gamma(w)-C_h\zeta_h .
\]
With fixed $M$ in the volume argument of \pfref{thm:many}, this forces $dr^3\to0$ for convergence. With growing $M$ in \eqref{eq:multi} it forces the required volume rate, since the same sum of fourth powers applies and $\zeta_h=o(M^{-2})$ in that range. Conversely use \eqref{eq:htrow}, $t_{h,r}\to1$ and the diagonal estimate. This proves both assertions.
\end{proof}

\appendix
\section{A dimension independent distance from the null cone}\label{sec:radius}

For large $d$ the following separate argument improves the unnormalized radius in \pfref{thm:wind}. It uses orthogonality at a nearest point of the null cone and a positive kernel. We write $D_0=\mathcal D_d$.

\begin{theorem}\label{thm:radius}
For every $d\ge2$,
\begin{equation}\label{eq:radius}
                     \dist_F(D_0,\mathcal N)>1/\sqrt{13}.
\end{equation}
\end{theorem}
\begin{proof}
\lead{A nearest point}
In the weight description in \pfref{thm:wind}, perturb the three weight lists within the trace constraints so that no sum $x_{ijk}=a_i+b_j+c_k$ is zero. This preserves all required strict inequalities. There are finitely many sign patterns and the unitary groups are compact.

A nearest point $P$ to $D_0$ in $\mathcal N$ is therefore the positive weight projection of $D_0$ in suitable bases. Put $E=D_0-P$, $\delta=\norm E_F^2$ and suppose $\delta\le1/13$. Use $U_j$ for unfolding a tensor $U$ along site $j$. Since $\mathcal N$ is invariant under invertible local maps, variation at $P$ in all complex local directions gives
\begin{equation}\label{eq:normal}
        E_jP_j^*=0,\qquad E_j(D_0)_j^*=E_j E_j^*=:H_j,\qquad
                         \tr H_j=\delta .
\end{equation}

\lead{A positive kernel}
Let $X$ be the sum of the three local Hermitian operators giving the weights, and set $y=XD_0$, $R=P-E$. In every basis $(D_0)_j(D_0)_j^*=I$. Thus $\ip{D_0}{XD_0}=0$, and since $P\ne0$ we have $\mu=\ip P{XP}=-\ip E{XE}>0$. In particular $\delta>0$. Scale $X$ so that $\norm y_F=1$. Then
\begin{equation}\label{eq:pkern}
 K_j=\tfrac12(y_jR_j^*+R_jy_j^*)\succeq0,\qquad\tr K_j=2\mu .
\end{equation}
The trace is immediate. In the weight bases fix two rows $i,i'$ of the unfolding and combine the other indices into $l$. The multiplier of $(D_0)_{il}\overline{(D_0)_{i'l}}$ in the sum for this entry of $K_j$ can be changed from
\[
 \frac{x_{il}\operatorname{sgn}x_{i'l}+x_{i'l}\operatorname{sgn}x_{il}}{2}
   \quad\longmapsto\quad
 \one_{\{x_{il}x_{i'l}>0\}}\min(|x_{il}|,|x_{i'l}|).
\]
Their difference is $|x_{il}-x_{i'l}|/2$ times the product of the two signs. The absolute difference is independent of $l$, and $R_jR_j^*=I$ by \eqref{eq:normal}, so the replacement leaves the sum unchanged. For each $l$ the new kernel is a Gram matrix of interval indicators on two disjoint half-lines, one for each sign. Diagonal conjugation and summation preserve positivity.

\lead{Removing the infinitesimal stabilizer}
Return to the standard bases of $D_0$. Write $X=\sum_j X_j^{(j)}$ with superscript denoting the site of action. Retain all off-diagonal entries of the $X_j$ but replace their diagonal entries at each position by the common average, obtaining $Y_j$. Put $Y=\sum_jY_j^{(j)}$, $V=Y^2D_0$, $s=\sum_i|y_{iii}|^2$. Then $YD_0=y$ and
\[
  \sum_j\norm{Y_j}_F^2=1-2s/3,\qquad
   -\mu=\ip E{YD_0}=\sum_j\tr(H_jY_j)
\]
by inspection and \eqref{eq:normal}. Put $L=\sum_j\lambda_{\max}(Y_j)$ and $M'=-\sum_j\lambda_{\min}(Y_j)$. Both are nonnegative by tracelessness, $\mu\le\delta M'$ and
\[
    LM'\le(L+M')^2/4\le\tfrac32\sum_j\norm{Y_j}_F^2=\tfrac32-s .
\]
Pairing \eqref{eq:pkern} with $Y_j$ and summing yields
\begin{equation}\label{eq:hess}
 1-2\Ree\ip E V=\sum_j\tr(Y_jK_j)\le2\mu L\le(3-2s)\delta.
\end{equation}

\lead{Coordinates with a repeated index}
Regard the tensor space as real with the real part of its inner product. Write $\pi_*$ for restriction to the coordinates with three distinct indices, extended by zero. On the other coordinates let $\pi_B$ be orthogonal projection onto the subspace where every $U_j(D_0)_j^*$ is Hermitian. Explicitly one takes the Hermitian parts of these three matrices, counting their common diagonal only once. Thus $E=\pi_BE+\pi_*E$ by \eqref{eq:normal}. Put $t=\norm{\pi_B E}_F$ and $J=\Ree\ip{\pi_BE}{\pi_BV}$. Twice differentiating the identities for the three unfoldings of $e^{i\theta Y}D_0$ with orthonormal rows gives
\[
           \tfrac12\big(V_j(D_0)_j^*+(D_0)_j V_j^*\big)=y_jy_j^* .
\]
In particular $h_i=(H_j)_{ii}$ and $u_i=(y_j y_j^*)_{ii}$ are independent of $j$. Since $\tr(y_jy_j^*)=1$, $\norm{\pi_B V}_F^2\le\sum_j\tr[(y_jy_j^*)^2]\le3$. We use two estimates,
\begin{equation}\label{eq:jpair}
  J\le\sqrt3\,t,\qquad
  J=\sum_j\tr(H_j y_jy_j^*)-2\sum_i h_i u_i
            \le\delta\big(\tfrac32-\tfrac s2+\sqrt{3s}\big).
\end{equation}
The first follows by Cauchy--Schwarz. In the second, the subtraction corrects the triple count of the diagonal. To prove the bound, let $B_j$ be the entrywise absolute value of the off-diagonal part of $Y_j$. Put
\[
 b_i=\sqrt{h_i/\delta},\qquad r_i=|y_{iii}|,\qquad
       a_i^2=\sum_j\sum_{l\ne i}(B_j)_{li}^2,\quad a_i\ge0 .
\]
Then $u_i=r_i^2+a_i^2$, $\sum b_i^2=1$ and $\sum a_i^2=1-s$. Positivity of $H_j$ bounds $\tr(H_j y_j y_j^*)/\delta$ by $\norm{|y_j|^* b}^2$, with entrywise absolute values. In the columns indexed by $(i,i)$ across the three unfoldings the sum of the three squared contractions is at most
\[
                   (\sqrt3\, b_i r_i+\sqrt{1-b_i^2}\,a_i)^2
\]
by the triangle inequality and Cauchy--Schwarz. A column with distinct indices has at most two nonzero entries. Using $(x+y)^2\le2x^2+2y^2$, each entry with repeated index $i$ and exceptional index $l$ occurs twice in these columns, both times in row $i$. They therefore contribute at most $4\sum_i b_i^2 a_i^2$ in total. Subtracting the repeated diagonal gives
\[
 J/\delta\le\sum_i\left(b_i^2 r_i^2+(1+b_i^2)a_i^2+
                2\sqrt3\,b_i\sqrt{1-b_i^2}\,r_i a_i\right).
\]
The $B_j$ are symmetric and $b_i^2+b_l^2\le1$ for $i\ne l$, whence $\sum_i b_i^2a_i^2\le(1-s)/2$. Bound the mixed term by $\sqrt{3s(1-s)}$ and use $\sum b_i^2r_i^2\le s$. This proves \eqref{eq:jpair}.

\lead{Coordinates with distinct indices}
We claim
\begin{equation}\label{eq:distinct}
                 \norm{\pi_*V}_F\le (19/20)(1-s) .
\end{equation}
For an unordered edge $e=\{a,b\}$ write $B_{je}=(B_j)_{ab}$, $m_j=\sum_e B_{je}^2$, $w=\sum_jm_j=(1-s)/2$. We may take $w>0$. Define
\[
 P_0=\sum_{j<k}\sum_{|e\cap f|=1} B_{je}^2 B_{kf}^2,\qquad
 R_0=\sum_{j<k}\sum_e B_{je}^2 B_{ke}^2,\qquad U_0=\sum_jm_j^2.
\]
Only the three products $Y_j^{(j)}Y_k^{(k)}D_0$, $j<k$, contribute to $\pi_* V/2$. For a fixed pair the repeated label of the original diagonal is the meeting point of two distinct edges. Thus the sum of the squared norms of the three projected products is $P_0$. The absolute cross terms in their squared sum are at most
\[
   4\sum_{(i,j,k)\ \mathrm{cyc}}\sum_{a<b}
       (B_i^2)_{ab}(B_j)_{ab}(B_k)_{ab}\le4\sqrt{2U_0R_0}.
\]
Indeed the two products with common factor $i$ share the edge $\{a,b\}$ in the other two factors, with two orientations. Summing over the remaining label gives $(B_i^2)_{ab}$ by matrix multiplication. Use $\sum_{a<b}(B_i^2)_{ab}^2\le\norm{B_i}_F^4/2=2m_i^2$.

Divide $P_0,R_0,U_0$ by $w^2$ to obtain $p,r,v$ respectively. Then $v\ge1/3$, $p+r\le(1-v)/2$, and
\[
     \frac{\norm{\pi_*V}_F^2}{4w^2}\le\min(3p,p+4\sqrt{2vr})\le9/10 .
\]
The first alternative uses the squared triangle inequality. If $p>3/10$, then $vr\le v((1-v)/2-p)\le(1/3)(1/3-p)$. The resulting upper bound $p+4\sqrt{(2/3)(1/3-p)}$ decreases on this interval, starting below $9/10$. This proves \eqref{eq:distinct}.

\lead{The contradiction}
Put $x=(19/20)\sqrt{\delta-t^2}$. By \eqref{eq:hess}, \eqref{eq:jpair} and \eqref{eq:distinct}, completing a square in $\sqrt s$ gives
\[
\begin{aligned}
 \tfrac12
 &\le x(1-s)+\min\{\sqrt3\,t,\tfrac32\delta\}
                 +\delta(\sqrt{3s}-s/2)+(\tfrac32-s)\delta\\
 &\le x+\min\{\sqrt3\,t,\tfrac32\delta\}
               +\tfrac32\delta+\frac{3\delta^2}{4(x+3\delta/2)} .
\end{aligned}
\]
Here $\sqrt{3s}-s/2\ge0$. The sum of the two terms depending on $x$ has derivative in $[2/3,1]$ in $x$. The right side as a function of $t$ is largest at $t_0=\sqrt3\,\delta/2$, since $|dx/dt|<\sqrt3$ up to $t_0$ and the expression decreases thereafter. Write $x_0=(19/20)\sqrt{\delta-3\delta^2/4}$. It follows that
\[
 \tfrac12\le x_0+3\delta+\frac{3\delta^2}{4(x_0+3\delta/2)}
      \le\frac{253}{520}+\frac{30}{2509}<\tfrac12 .
\]
The middle inequality substitutes $\delta=1/13$, using that $x_0$ increases and $x_0/\delta$ decreases. This contradiction proves the result.
\end{proof}

\subsection{A bound for every order}

\begin{proposition}\label{prop:allradius}
Write $\mathcal N_h$ for the null cone in $(\C^d)^{\otimes h}$. For $d\ge2$ and $h\ge3$,
\[
       \dist_F(\mathcal D_{d,h},\mathcal N_h)>
                           \frac{\sqrt2-1}{\sqrt h}.
\]
\end{proposition}
\begin{proof}
Set $D_0=\mathcal D_{d,h}$ and take a nearest point $P$ as before. If $P=0$ the assertion follows immediately. Equations \eqref{eq:normal} and \eqref{eq:pkern} hold verbatim for all $h$ sites. Indeed the sign projection uses a sum of $h$ weight lists, and the difference of the weights at two rows of one unfolding remains independent of the other indices. This is the only property of the number of indices used for the positive kernel.

Again normalize $y=XD_0$ to have norm one and replace each local diagonal by the average of all $h$ diagonals. Then $YD_0=y$. The off-diagonal coordinates obtained by changing one index of a constant tuple are distinct for $h\ge3$. Consequently, if $s$ is the squared norm of the diagonal part of $y$,
\[
  \sum_j\norm{Y_j}_F^2=1-s+s/h,\qquad
  4LM'\le(L+M')^2\le2h\sum_j\norm{Y_j}_F^2,\qquad \mu\le\delta M'.
\]
The middle inequality uses the squared spectral diameter bound $2\norm{Y_j}_F^2$ followed by Cauchy--Schwarz. Pair \eqref{eq:pkern} with $Y_j$ as in \eqref{eq:hess}. This gives
\[
  1-2\Ree\ip E{Y y}\le 2\mu L\le h\delta .
\]
Since each $Y_j$ is traceless and Hermitian, $\norm{Y_j}_{\rm op}^2\le(1-1/d)\norm{Y_j}_F^2$ by applying Cauchy--Schwarz to the remaining eigenvalues. Hence $\norm{Yy}_F\le\sum_j\norm{Y_j}_{\rm op}<\sqrt h$. We obtain $1<2\sqrt{h\delta}+h\delta$, proving the claim.
\end{proof}

\section*{Use of artificial intelligence}
The author selected the problem, proposed the operator-theoretic and arithmetic directions, and guided the project. OpenAI Codex developed arguments, searched the literature, drafted both versions, and wrote and tested Lean code for selected parts of the proofs. The accompanying verification notes identify the statements checked and the inputs left as hypotheses. The article as a whole has not been formally verified.

\end{document}